\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\IfFileExists{lmmi5.pfb}{}{%
  \input{omllmm.fd}
  \DeclareFontShape{OML}{lmm}{m}{it}{<-6.5>lmmi6 <6.5-7.5>lmmi7
    <7.5-8.5>lmmi8 <8.5-9.5>lmmi9 <9.5-11>lmmi10 <11->lmmi12}{}%
}

\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\tikzset{liustep/.style={draw,align=center,rounded corners=1.5pt,
font=\footnotesize,text width=.285\linewidth,minimum height=13mm,inner sep=3pt},
result/.style={liustep,thick},flow/.style={-{Stealth[length=1.7mm]},thin}}
\usepackage{xcolor}
\definecolor{citblue}{RGB}{0,62,168}
\definecolor{refred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks,citecolor=citblue,linkcolor=refred,urlcolor=urlgreen]{hyperref}
\hypersetup{
 pdftitle={Liu's Two Supercongruences, Integral Transfers and Defects at Every Height},
 pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c},
 pdfsubject={All-height first defect digits of the delta and zeta branches},
 pdfkeywords={supercongruences, Almkvist--Zudilin numbers, Bernoulli numbers, WZ certificates}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{introtheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\Zp}{\mathbb Z_p}
\newcommand{\Fp}{\mathbb F_p}

\newcommand{\AZ}{A_{\zeta}}

\title[Liu's congruences and higher defects]{Liu's Two Supercongruences, Integral Transfers and Defects at Every Height}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}

\date{December 26, 2026. Revised and extended from Hexagon 2612.08028v1}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}
\raggedbottom
\begin{abstract}
For the sporadic Ap\'ery-like sequences $\delta$ and $\zeta$ we prove
the two fourth-order congruences proposed by Liu at all indices and
all primes $p\ge5$. The proofs use three carry bands for $\delta$
and a two-variable telescoping identity with a boundary term for
$\zeta$. We construct integral transfers from the sums and show that
the increments at $mp^r$, normalized by $p^{3r}$, agree with their
limits modulo $p^{r+4v_p(m)}$. At five we determine the exact deviation
for every pair of heights of $\zeta$ by one exceptional root
for each upper comparison height, including the limit.
Restricted analytic functions of independent towers obey a derivative
formula with an explicit quadratic remainder. For tests on the original
indices of $\zeta$, two independent moments characterize uniform
divisibility by $p^3$, even for weights with arbitrary higher digits.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction and the two sequences}
For $n\ge0$ define the two sporadic Ap\'ery-like sequences
\begin{align*}
 A_\delta(n)&=\sum_{0\le3j\le n}(-1)^j3^{n-3j}
                 \frac{(n+j)!}{(n-3j)!(j!)^4},\\
 A_\zeta(n)&=\sum_{0\le i\le j\le n}
 \binom nj^2\binom ni\binom ji\binom{i+j}n .
\end{align*}
A binomial coefficient with nonnegative upper argument is zero when
its lower argument is negative or exceeds the upper one. These are
the sequences with parameters $(7,3,81)$ and $(9,3,-27)$ in
\cite[\S1.1]{Gorodetsky2023}. Both start with $1,3$. For a prime $p$
write $\Zp$ for the $p$-adic integers, $\Fp=\mathbb Z/p\mathbb Z$,
and $v_p$ for the valuation with $v_p(p)=1$ and $v_p(0)=+\infty$.
We use the Bernoulli polynomials and harmonic numbers defined by
\[
 \frac{te^{xt}}{e^t-1}=\sum_{j\ge0}B_j(x)\frac{t^j}{j!},\qquad
 B_j=B_j(0),\qquad
 H_n^{(s)}=\sum_{u=1}^n u^{-s}\quad(s\ge1),\qquad H_n=H_n^{(1)} .
\]
Thus $B_1=-1/2$ and $H_0^{(s)}=0$. The recurrence
$\sum_{j=0}^d\binom{d+1}{j}B_j=0$ for $d\ge1$ shows inductively
that $B_j\in\Zp$ for $0\le j\le p-2$, since $j+1$ is a unit
through this range.

Liu's conjecture asks for a prime-independent profile in the coefficient
of $p^3B_{p-3}$ for each sequence. The proof is organized so that its logical dependencies are visible.  In the $\delta$ branch, exact factorial factorization gives the three local bands, the congruences of Liu and Mao at $n=1,2,3$ determine the three remaining scalar coordinates, and an exact rational telescoper propagates the resulting profile to every $n$.  In the $\zeta$ branch, the local expansion reduces the defect to two weight-three harmonic values and two triangular residues; a rational two-variable WZ identity then evaluates the resulting universal profile, including its simple-zero boundary face.

Liu stated Conjecture~6.2 in the 2024 preprint \cite{Liu2024}.  Liu and Mao subsequently proved the three root cases $n=1,2,3$ needed in the $\delta$ argument \cite{LiuMao2026}.  Thus the $\delta$ theorem below extends those cases to every $n$; the $\zeta$ theorem is proved independently from its two-dimensional sum.  Section~\ref{sec:uniformIV} then extends the first defect digit to all heights.
We follow the Frobenius approach of Blanco G\'omez
\cite{BlancoSeven,BlancoSporadic,BlancoZeta}. In this revision
the transfer, interpolation and parity arguments needed for the
comparison are derived below from the sums and the published
supercongruences of \cite{AlinquantOsburn,Gorodetsky2019}.
For $\zeta$, Theorem~\ref{thm:constantrowIV} evaluates the row
in \cite[(29)]{BlancoZeta}. Its negative eigencomponent vanishes
in degree three. Corollary~\ref{cor:allparityIV} then compares all
heights, including opposite parities. A transfer argument in the
multiplier gives Theorem~\ref{thm:sharpfive}, and
Corollary~\ref{cor:signedfour} identifies the first nonzero signed
coefficient at five. A second proof in Theorem~\ref{thm:limitIVA}
uses only the first three converging coordinates and the zero
fourth entry of the constant correction row. This separates the
comparison from the subsequent use of parity interpolation.

In the first branch the same three published root congruences are
used at several precisions. The case $n=1$ modulo $p^2$ determines
the first cancellation. The cases $n=1,2$ modulo $p^3$ determine
the next two cancellations. Finally the three values modulo $p^4$
give an invertible system for the remaining coefficients.

The sequences considered here belong to the sporadic Ap\'ery-like families
found by Zagier, Almkvist--Zudilin and Cooper
\cite{Zagier2009,AlmkvistZudilin2006,Cooper2012}; for modern
constant-term representations and related supercongruence methods, see
\cite{Gorodetsky2023,OsburnStraubZudilin2018,Sun2020}.

In \cite[Conjecture~6.2, p.~9]{Liu2024}, the printed congruence
(6.2) does not display a modulus. We use the fourth-order interpretation
modulo $p^4$, consistent with the $p^3$ correction and with the three
special cases for $\delta$ in \cite{LiuMao2026}. The values below are
the eight entries listed by Liu for each sequence.

\begin{quote}
\textbf{Liu's Conjecture 6.2 (restated).}
For $u=A_\delta$ and for $u=A_\zeta$, there should exist a single integer
profile $\mathcal U$, not depending on the prime, such that
\begin{equation}
 u_{np}\equiv u_n+\frac13p^3B_{p-3}\mathcal U_n\pmod{p^4},
 \label{eq:Liu-conjecture}
\end{equation}
simultaneously for $n\ge1$ and primes $p\ge5$.  Its prescribed initial
values are:
\begin{center}
\scriptsize
\begin{tabular}{c|rrrr}
\toprule
$n$&1&2&3&4\\ \midrule
$\mathcal U_{\delta}(n)$&18&432&4698&12672\\
$\mathcal U_{\zeta}(n)$&$-4$&$-288$&$-11124$&$-346368$\\
\midrule
$n$&5&6&7&8\\ \midrule
$\mathcal U_{\delta}(n)$&$-492750$&$-10524816$&$-118670454$&$-732312576$\\
$\mathcal U_{\zeta}(n)$&$-9625500$&$-249508512$&$-6170456124$&$-147509102592$\\
\bottomrule
\end{tabular}
\end{center}
\end{quote}

\begin{introtheorem}[Both branches of Liu's Conjecture 6.2]\label{thm:liu-all-r8}
For every prime $p\ge5$ and every $n\ge1$,
\begin{align*}
 A_\delta(pn)&\equiv A_\delta(n)+\frac{p^3B_{p-3}}6n^3
 \bigl(39A_\delta(n-1)-A_\delta(n)\bigr)\pmod{p^4},\\
 A_\zeta(pn)&\equiv A_\zeta(n)-\frac49p^3B_{p-3}n^3A_\zeta(n)
 \pmod{p^4}.
\end{align*}
The following two integer sequences realize the required profiles:
\[
 U_\delta(n)=\frac{n^3}{2}\bigl(39A_\delta(n-1)-A_\delta(n)\bigr),
 \qquad
 U_\zeta(n)=-\frac43n^3A_\zeta(n).
\]
\end{introtheorem}

The first congruence is Theorem~\ref{d:thm:main}, proved by the
three bands and the telescoping identity in Sections 2--7. The second
is Theorem~\ref{z:thm:main}, proved in Sections 9--13. It remains
to check the arithmetic range of the two profiles.
Indeed, the $j=0$ term in the defining sum for $A_\delta(n)$ is odd and each $j\ge1$
term contains the even factor $\binom{2j}{j}$, since
\[
 \frac{(n+j)!}{(n-3j)!(j!)^4}
 =\binom{n+j}{2j}\binom{2j}{j}
   \frac{(n-j)!}{(n-3j)!(j!)^2},
\]
and the last factor is the integer multinomial
$\binom{n-j}{n-3j,j,j}$.  Thus $A_\delta(n)$ is odd.
For $\zeta$, $A_\zeta(1)=3$. At $n\ge2$, the recurrence
of \cite[\S1.1]{Gorodetsky2023} gives
\[
 n^3 A_\zeta(n)=3(2n-1)(3n^2-3n+1)A_\zeta(n-1)
               +27(n-1)^3 A_\zeta(n-2).
\]
Each summand is divisible by three. Thus $3\mid n^3 A_\zeta(n)$ in all cases.

\subsection*{Comparison at every height}
For either sequence $L$, a prime $p\ge5$, $m\ge1$ and $r\ge1$, let
\[
 H_{L,p,r}(m)=p^{-3r}\big(L(mp^r)-L(mp^{r-1})\big).
\]
Theorem~\ref{thm:limitIVA} proves that these numbers are integral at
$p$, have a limit denoted by $H_{L,p,\infty}(m)$, and satisfy
\[
 H_{L,p,r}(m)\equiv H_{L,p,s}(m)\pmod {p^{\,r+4v_p(m)}}
 \qquad(1\le r<s\le\infty).
\]

\begin{introtheorem}\label{intro:composite}
Fix a prime $p\ge5$ and $d\ge1$. Let $L_i$ be either sequence and $m_i\ge1$. Put
$t_i=v_p(m_i)$, $t=\min_i t_i$ and $x_r=(L_i(m_i p^r))_{i=1}^d$ for
$r\ge0$. Write $x_*$ for the limit of $x_r$.
For any power series $F$ in $d$ variables over $\Zp$ whose coefficients
tend to zero with the total degree,
\[
 \frac{F(x_r)-F(x_{r-1})}{p^{3r}}
 \equiv\sum_{i=1}^d(\partial_i F)(x_*) H_{L_i,p,\infty}(m_i)
 \pmod{p^{r+4t}}\quad(r\ge1).
\]
At a critical point $x_*$ the left side belongs to $p^{3r+6t}\Zp$.
\end{introtheorem}
Theorem~\ref{th:chain} proves this with separate precisions for every
partial derivative. A different question is whether weights inserted
\emph{inside} the double sum preserve its divisibility. For tests on
the coarse cells, Theorem~\ref{th:ivweight} gives the complete boundary
formula. On the fine indices Theorem~\ref{th:fine-residue} identifies
the two obstructions and a projection which removes them.

\subsection*{Relation to earlier work}
The joint preprint \cite{parentA} already states the two scalar formulas,
the comparison of heights and the exceptional valuation law. We give
the underlying integral constructions here, retain the scalar proofs
to fix all normalizations and extend the arguments to analytic
compositions and weighted sums. The fourth-order study \cite{periods}
uses the same $\zeta$ recurrence. It determines a predecessor coefficient
in a two-coordinate state and studies its arithmetic periods and
exceptional seeds. We make no novelty claim for that projection or the
vanishing of the cubic predecessor coefficient. Our use of the constant
row is to compare the two parity classes of normalized \emph{increments}.
Neither an identification with an $L$-value nor a determination of
Iwasawa invariants is required. The inverse problem of reconstructing
a limit from a sparse list of observations is separate.

For related higher Gessel--Lucas congruences and the logarithmic
columns of all fifteen sequences see \cite{HigherGessel}.
Here the digit calculation concerns the normalized difference
between comparison heights. We give the required transfer and
the special estimates at five below.
\subsection*{Proof strategy and dependencies}
Figure~\ref{fig:dependencies} shows which results each proof uses.
The two arguments at height one are independent. The digit distribution
uses their common conclusion. The comparison across heights also
uses the published congruences in the dashed box. The two
constructions appear in Theorem~\ref{th:delta-two} and
Proposition~\ref{prop:zintegral}. For $m\ge1$ the
rescaling in Theorem~\ref{thm:limitIVA} improves the comparison
exponent by $4v_p(m)$. Corollary~\ref{cor:limitfive} determines the
limiting exceptional class at five.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[node distance=6mm and 4mm]
\node[liustep] (z) {$\zeta$ residue sectors\\and boundary flux\\Lemma~\ref{z:lem:local}, Corollary~\ref{z:cor:profile-identity}};
\node[liustep,right=of z] (d) {$\delta$ carry bands\\and root values\\Proposition~\ref{d:prop:structural}, \cite{LiuMao2026}};
\node[liustep,dashed,right=of d] (f) {Congruences modulo\\$p^{3r}$ at height $r$\\\cite{AlinquantOsburn,Gorodetsky2019}};
\node[liustep,below=of z] (t) {Test functions\\Theorem~\ref{th:ivweight},\\\ref{prop:fineiv}, \ref{th:fine-residue}};
\node[result,below=of d] (h) {Both congruences\\at height one\\Theorem~\ref{thm:liu-all-r8}};
\node[liustep,below=of f] (q) {All heights and\\constant row\\Theorems~\ref{thm:uniformIV}, \ref{thm:constantrowIV}};
\node[liustep,below=of t] (n) {Digit distribution\\Corollaries~\ref{cor:digit-support}, \ref{cor:digit-characters}};
\node[result,below=of h] (p) {All parities and\\precision at five\\\ref{cor:allparityIV}, \ref{thm:sharpfive}, \ref{cor:signedfour}};
\node[result,below=of q] (l) {Limits and composition\\\ref{thm:limitIVA}, \ref{cor:limitfive}, \ref{th:chain}};
\draw[flow](z)--(t); \draw[flow](z.south east)--(h.north west);
\draw[flow](d)--(h); \draw[flow](f)--(q); \draw[flow](h)--(q);
\draw[flow](h.south west)--(n.north east);
\draw[flow](q.south west)--(p.north east);
\draw[flow](p)--(l); \draw[flow](q)--(l);
\end{tikzpicture}
\caption{Dependencies among the main results. An arrow from one box to another means that a proof in the second
uses the first. Uses that already follow from a chain of arrows are not
always drawn separately.}\label{fig:dependencies}
\end{figure}
\part{The Almkvist--Zudilin branch \texorpdfstring{$\delta$}{delta}}

\section{The scalar congruence}
The recurrence for $A_\delta$ in \cite[\S1.1]{Gorodetsky2023} has
initial values $A_\delta(0)=1$, $A_\delta(1)=3$ and, for $n\ge1$,
\begin{equation}
 (n+1)^3A_\delta(n+1)
 =(2n+1)(7n^2+7n+3)A_\delta(n)-81n^3A_\delta(n-1).
 \label{d:eq:Adelta-rec}
\end{equation}
Equivalently,
\begin{equation}
 A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}
 \frac{(n+j)!}{(n-3j)!(j!)^4}.
 \label{d:eq:Adelta-sum}
\end{equation}
Amdeberhan and Tauraso proved the congruence modulo $p^3$
\cite{AmdeberhanTauraso2016}. Liu formulated the corresponding fourth-order refinement in Conjecture~6.2 of \cite{Liu2024}.  The following theorem closes its $\delta$ branch.

\begin{theorem}[All-$n$ $\delta$ congruence]
\label{d:thm:main}
For every prime $p\ge5$ and every integer $n\ge1$,
\begin{equation}
 A_\delta(pn)\equiv A_\delta(n)
 +\frac{p^3B_{p-3}}6n^3
 \bigl(39A_\delta(n-1)-A_\delta(n)\bigr)
 \pmod{p^4}.
 \label{d:eq:main}
\end{equation}
Thus Liu's auxiliary sequence has the closed form
\begin{equation}
 U_\delta(n)=\frac{n^3}{2}
 \bigl(39A_\delta(n-1)-A_\delta(n)\bigr).
 \label{d:eq:Udelta}
\end{equation}
\end{theorem}

It is convenient to remove the alternating normalization.  Put
\begin{equation}
 b_n=(-1)^nA_\delta(n)
 =\sum_{0\le3j\le n}\tau_{n,j},
 \qquad
 \tau_{n,j}=(-3)^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4}.
 \label{d:eq:b-tau}
\end{equation}
This is exactly the normalization used by Liu and Mao: their factor
$(-3)^{n-3j}$ is $(-1)^n$ times Liu's factor
$(-1)^j3^{n-3j}$.  Thus no sign conversion is hidden in the use of their
three root congruences below.
Since $p$ is odd, \eqref{d:eq:main} is equivalent to
\begin{equation}
 b_{pn}\equiv b_n-\frac{p^3B_{p-3}}6n^3
 \bigl(b_n+39b_{n-1}\bigr)\pmod{p^4}.
 \label{d:eq:b-main}
\end{equation}

\section{The exact cubic-band factorization}
For an integer $M\ge0$, define the $p$-free factorial block
\[
 N_M=\prod_{\substack{1\le u\le Mp\\p\nmid u}}u.
\]

\begin{lemma}[Uniform $p$-free factorial expansion]
\label{d:lem:Nexp}
For every $M\ge0$,
\begin{equation}
 N_M\equiv((p-1)!)^M
 \left(1-\frac{p^3B_{p-3}}9(M^3-M)\right)\pmod{p^4}.
 \label{d:eq:Nexp}
\end{equation}
Consequently, if $N=m+4j$, then
\begin{equation}
 \frac{N_N}{N_mN_j^4}
 \equiv1-\frac{p^3B_{p-3}}9
 \bigl(N^3-m^3-4j^3\bigr)\pmod{p^4}.
 \label{d:eq:Nratio}
\end{equation}
\end{lemma}

\begin{proof}
Split $N_M$ into the $M$ consecutive blocks
\[
 \prod_{i=1}^{p-1}(up+i)
 =(p-1)!\prod_{i=1}^{p-1}\left(1+\frac{up}{i}\right),
 \qquad 0\le u<M.
\]
Using the classical Wolstenholme--Glaisher congruences
\cite[p.~353]{Lehmer1938} (see also \cite{HelouTerjanian2008}),
\[
 H_{p-1}\equiv-\frac{p^2}{3}B_{p-3}\pmod{p^3},
 \qquad
 H_{p-1}^{(2)}\equiv\frac{2p}{3}B_{p-3}\pmod{p^2},
 \qquad
 H_{p-1}^{(3)}\equiv0\pmod p,
\]
each normalized block is
\begin{align*}
 \prod_{i=1}^{p-1}\left(1+\frac{up}{i}\right)
 &\equiv 1+upH_{p-1}
 +\frac{u^2p^2}{2}\bigl(H_{p-1}^2-H_{p-1}^{(2)}\bigr)\\
 &\quad+\frac{u^3p^3}{6}
 \bigl(H_{p-1}^3-3H_{p-1}H_{p-1}^{(2)}
       +2H_{p-1}^{(3)}\bigr)\pmod{p^4}\\
 &\equiv1-\frac{p^3B_{p-3}}3u(u+1)\pmod{p^4}.
\end{align*}
Now
\[
 \sum_{u=0}^{M-1}u(u+1)=\frac{M^3-M}{3},
\]
which proves \eqref{d:eq:Nexp}.  In the quotient \eqref{d:eq:Nratio}, the linear terms cancel because $N=m+4j$.
\end{proof}

Fix $n,j$ and put
\[
 m=n-3j.
\]
For $1\le r<p$, write
\[
 3r=hp+s,
 \qquad h\in\{0,1,2\},
 \qquad1\le s<p.
\]
For $r>0$ and $0\le3j\le n$, the fine index $k=pj+r$ is admissible
exactly when $m\ge h+1$, since $3k\le pn$ is equivalent to $hp+s\le pm$.
Let $T_{n,j,r}=\tau_{pn,pj+r}$ for admissible indices and zero
otherwise, including the residue $r=0$ in this convention. For
$r>0$ in the admissible range the exact factorization is
\begin{align}
 T_{n,j,r}={}&(-3)^{pm-3r}p^{h+1}
 \frac{(n+j)!}{(m-h-1)!(j!)^4}
 \frac{N_{n+j}}{N_{m-h-1}N_j^4}
 \nonumber\\
 &\times
 \frac{\prod_{u=1}^{r}(p(n+j)+u)}
 {\prod_{u=1}^{p-s}(p(m-h-1)+u)
  \prod_{u=1}^{r}(pj+u)^4}.
 \label{d:eq:exact-factor}
\end{align}
The residual products are $p$-adic units, but the factorial prefactor need
not be a unit.  With $(m)_\ell=m(m-1)\cdots(m-\ell+1)$,
\eqref{d:eq:exact-factor} gives the precise valuation
\begin{equation}
 v_p(T_{n,j,r})=h+1+v_p\bigl((m)_{h+1}\tau_{n,j}\bigr)\ge h+1.
 \label{d:eq:valuation}
\end{equation}
For $0\le m\le h$ we set $T_{n,j,r}=0$. The unnormalized band
formulas below extend by zero there because $(m)_{h+1}=0$;
their normalized ratios are used only at admissible indices.
Equality with $h+1$ in the valuation formula holds exactly when $(m)_{h+1}\tau_{n,j}$ is a
$p$-adic unit.  The band expansions below use only the lower bound.

For $r$ in the $h$th band, put
\begin{equation}
 \kappa_h(r)=\frac{(3r-hp-1)!}{27^r(r!)^3}.
 \label{d:eq:kappa}
\end{equation}
Let
\[
 q=q_p(3)=\frac{3^{p-1}-1}{p},
 \qquad
 \omega_p=\frac{(p-1)!+1}{p}.
\]
The product expansion of \eqref{d:eq:exact-factor} gives the following three formulas.  They are stated explicitly because all later cancellations are visible in them.

\begin{lemma}[Three cubic bands]
\label{d:lem:bands}
Let $m=n-3j$.

For $0<3r<p$, set
\[
 d_r=H_r-H_{3r-1},
 \qquad
 e_r=\frac12\left(d_r^2-H_r^{(2)}-H_{3r-1}^{(2)}\right).
\]
Then
\begin{align}
 T_{n,j,r}\equiv{}&-pm\tau_{n,j}\kappa_0(r)
 \Bigg[1+pm(q+d_r)
 \nonumber\\
 &\quad+p^2\left(\binom{m}{2}q^2+m^2qd_r+m^2e_r
 -(4mj+6j^2)H_r^{(2)}\right)\Bigg]
 \pmod{p^4}.
 \label{d:eq:band0}
\end{align}
For $p<3r<2p$, writing $s=3r-p$,
\begin{align}
 T_{n,j,r}\equiv{}&-p^2m(m-1)\tau_{n,j}\kappa_1(r)
 \nonumber\\
 &\times\left[1+p\left(mq+m(H_r-H_{s-1})+H_{s-1}-\omega_p\right)\right]
 \pmod{p^4}.
 \label{d:eq:band1}
\end{align}
For $2p<3r<3p$,
\begin{equation}
 T_{n,j,r}\equiv-p^3m(m-1)(m-2)\tau_{n,j}\kappa_2(r)
 \pmod{p^4}.
 \label{d:eq:band2}
\end{equation}
Finally, the multiple term $r=0$ is
\begin{align}
 T_{n,j,0}\equiv{}&\tau_{n,j}\Bigg[1+pmq+p^2\binom m2q^2
 \nonumber\\
 &\quad+p^3\left(\binom m3q^3
 -\frac{B_{p-3}}9\bigl((m+4j)^3-m^3-4j^3\bigr)\right)\Bigg]
 \pmod{p^4}.
 \label{d:eq:multiple}
\end{align}
\end{lemma}

\begin{proof}
Equation \eqref{d:eq:exact-factor} is obtained by writing
\[
 (pM+u)!=p^MM!N_M\prod_{i=1}^{u}(pM+i)
\]
in the numerator and both denominators.  Formula \eqref{d:eq:multiple} follows from Lemma~\ref{d:lem:Nexp} and
$3^{(p-1)m}=(1+pq)^m$.

For the nonmultiple bands, the $p^3$ correction in Lemma~\ref{d:lem:Nexp} is already invisible after multiplication by $p^{h+1}$.  Replace the remaining complete blocks by powers of $(p-1)!=-1+p\omega_p$, use
\[
 \frac1{(p-s)!}=\frac{\prod_{u=1}^{s-1}(p-u)}{(p-1)!},
\]
and expand the partial products logarithmically.  The reflection formulas
\[
 H_{p-s}\equiv H_{s-1}+pH_{s-1}^{(2)}\pmod{p^2},
 \qquad
 H_{p-s}^{(2)}\equiv-H_{s-1}^{(2)}\pmod p
\]
then give \eqref{d:eq:band0}--\eqref{d:eq:band2}.  No bound on $n$ or $j$ is used.

Here are the intermediate normalized products, which also fix the precision
in each band.  For any $t<p$ and $x\in\Zp$,
\begin{align*}
 \prod_{u=1}^{t}\left(1+\frac{px}{u}\right)
 &\equiv1+pxH_t+\frac{p^2x^2}{2}(H_t^2-H_t^{(2)})\pmod{p^3},\\
 \prod_{u=1}^{t}\left(1+\frac{px}{u}\right)^{-1}
 &\equiv1-pxH_t+\frac{p^2x^2}{2}(H_t^2+H_t^{(2)})\pmod{p^3}.
\end{align*}
After inserting these identities into \eqref{d:eq:exact-factor} and cancelling
the factorial part against $\tau_{n,j}\kappa_h(r)$, one obtains
\begin{align*}
 \frac{T_{n,j,r}}{-pm\tau_{n,j}\kappa_0(r)}
 &\equiv
 \left(1+pmq+p^2\binom m2q^2\right)\\[-1mm]
 &\quad\times
 \left(1+pmd_r+p^2\{m^2e_r-(4mj+6j^2)H_r^{(2)}\}\right)
 \pmod{p^3},\\
 \frac{T_{n,j,r}}{-p^2m(m-1)\tau_{n,j}\kappa_1(r)}
 &\equiv(1+pmq)\\[-1mm]
 &\quad\times
 \left(1+p\{m(H_r-H_{s-1})+H_{s-1}-\omega_p\}\right)
 \pmod{p^2},\\
 \frac{T_{n,j,r}}{-p^3m(m-1)(m-2)\tau_{n,j}\kappa_2(r)}
 &\equiv1\pmod p.
\end{align*}
Multiplying the displayed factors gives exactly \eqref{d:eq:band0}--\eqref{d:eq:band2}.
\end{proof}

\section{The structural profile at order \texorpdfstring{$p^3$}{p-cubed}}
Define the finite scalars
\begin{align*}
 K&=\sum_{0<3r<p}\kappa_0(r),
 &D&=\sum_{0<3r<p}\kappa_0(r)d_r,\\
 E&=\sum_{0<3r<p}\kappa_0(r)e_r,
 &\eta&=\sum_{0<3r<p}\kappa_0(r)H_r^{(2)},\\
 K_1&=\sum_{p<3r<2p}\kappa_1(r),
 &R_1&=\sum_{p<3r<2p}\kappa_1(r)(H_r-H_{3r-p-1}),\\
 J_1&=\sum_{p<3r<2p}\kappa_1(r)H_{3r-p-1},
 &K_2&=\sum_{2p<3r<3p}\kappa_2(r).
\end{align*}
The coefficient of $p$ in the summed expansion is
$m\tau_{n,j}(q-K)$; the case $n=1$ therefore gives $K\equiv q\pmod p$,
which permits the following precise digit convention.  Put
$\widetilde\alpha=(K-q)/p\in\Zp$ and choose the unique representatives
\[
 \alpha,\beta,D_0,D_1,K_{10},K_{11}\in\{0,1,\ldots,p-1\}
\]
such that, to the indicated precisions,
\[
 K\equiv q+p\alpha+p^2\beta\pmod{p^3},\qquad
 D\equiv D_0+pD_1\pmod{p^2},\qquad
 K_1\equiv K_{10}+pK_{11}\pmod{p^2}.
\]
Here and below, $q$ is the exact integer $(3^{p-1}-1)/p$, not merely its
residue modulo $p$.

Before digit reduction, the exact coefficient of $p^2\tau_{n,j}$ furnished
by the summed band expansion is
\begin{equation}
 \mathcal E_2(m)=\binom m2q^2-m\widetilde\alpha
 -m^2(qK+D)-m(m-1)K_1.
 \label{d:eq:E2-exact}
\end{equation}
At the precision needed for the next layer, the digit decompositions give
\begin{equation}
 \mathcal E_2(m)\equiv C_2(m)
 -p\bigl[m\beta+m^2(q\alpha+D_1)+m(m-1)K_{11}\bigr]\pmod{p^2},
 \label{d:eq:E2-digits}
\end{equation}
where
\begin{equation}
 C_2(m)=\binom m2q^2-m\alpha-m^2(q^2+D_0)-m(m-1)K_{10}.
 \label{d:eq:C2}
\end{equation}
The bracketed terms in \eqref{d:eq:E2-digits} are retained separately in
the full order-$p^3$ collection; the second digit of $C_2(m)$ described
below is therefore an additional carry, not a double count.
The known cases $n=1,2$ modulo $p^3$ force
$C_2(1)\equiv C_2(2)\equiv0\pmod p$, hence
\begin{equation}
 \alpha\equiv-q^2-D_0,
 \qquad
 K_{10}\equiv-D_0-\frac12q^2
 \pmod p.
 \label{d:eq:lower-cancel}
\end{equation}
Indeed, $C_2(1)\equiv0$ gives $\alpha\equiv-q^2-D_0$, and substitution in
$C_2(2)\equiv0$ gives $K_{10}\equiv-D_0-q^2/2$.  For arbitrary $m$ these
two congruences give
\begin{align*}
 C_2(m)&\equiv\binom m2q^2+m(q^2+D_0)-m^2(q^2+D_0)
 +m(m-1)\left(D_0+\frac12q^2\right)\\
 &\equiv0\pmod p.
\end{align*}
The last statement is only a first-digit cancellation.  Its second digit
must be retained at order $p^3$.  Define the well-defined defect residues
\begin{equation}
 \varepsilon_\alpha\equiv
 \frac{\alpha+q^2+D_0}{p},\qquad
 \varepsilon_K\equiv
 \frac{K_{10}+D_0+q^2/2}{p}\pmod p.
 \label{d:eq:second-digit-defects}
\end{equation}
These quotients use the canonical digits just fixed and the exact integer
$q$; in particular, their residues require $q\bmod p^2$, not just
$q\bmod p$.
Then substitution in \eqref{d:eq:C2}, now one digit deeper, gives
\begin{equation}
 \frac{C_2(m)}p\equiv
 -m\varepsilon_\alpha-m(m-1)\varepsilon_K\pmod p.
 \label{d:eq:C2-second-digit}
\end{equation}
Thus the $\Fp$-coefficient of the $p^2$ layer vanishes term by term, while
its second digit contributes a polynomial in $m^2,m$ to the $p^3$ layer.

Collecting the $p^3$ coefficient yields the following structural statement.

\begin{proposition}[Six-moment structural profile]
\label{d:prop:structural}
There exist scalars $\mathfrak a_p,\mathfrak c_p,\mathfrak e_p\in\Fp$ such that, for every $n\ge1$,
\begin{align}
 \frac{b_{pn}-b_n}{p^3}\equiv
 \sum_{0\le3j\le n}\tau_{n,j}\Bigg[{}
 &\mathfrak a_pm^3+
 \left(4\eta-\frac43B_{p-3}\right)m^2j
 +\mathfrak c_pm^2
 \nonumber\\
 &+\left(6\eta-\frac{16}{3}B_{p-3}\right)mj^2
 +\mathfrak e_pm-\frac{20}{3}B_{p-3}j^3
 \Bigg]\pmod p,
 \label{d:eq:structural}
\end{align}
where $m=n-3j$.
\end{proposition}

\begin{proof}
Sum \eqref{d:eq:multiple} and the three band formulas over $r$.  Use
\eqref{d:eq:lower-cancel} in the residue of the coefficient of $p^2$, and
carry its second digit \eqref{d:eq:C2-second-digit} into order $p^3$.  That
carry contains only $m^2,m$.  The only terms coupling both outer variables
$m,j$ at order $p^3$ therefore still come from the last term in
\eqref{d:eq:band0} and from
\[
 -\frac{B_{p-3}}9\bigl((m+4j)^3-m^3-4j^3\bigr)
 =-\frac{B_{p-3}}9(12m^2j+48mj^2+60j^3).
\]
This gives the three displayed cross coefficients.  All remaining finite
sums, including \eqref{d:eq:C2-second-digit}, multiply only $m^3,m^2,m$ and
are absorbed into $\mathfrak a_p,\mathfrak c_p,\mathfrak e_p$.

For the unmixed part, the contribution of the multiple term, the
successive bands, and the two digit corrections is the polynomial
\begin{align*}
 &\binom m3q^3-m\left\{\binom m2q^3+m^2qD_0+m^2E\right\}\\
 &\quad-m(m-1)\{mqK_{10}+mR_1+J_1-\omega_pK_{10}\}
        -m(m-1)(m-2)K_2\\
 &\quad-m\beta-m^2(q\alpha+D_1)-m(m-1)K_{11}
       -m\varepsilon_\alpha-m(m-1)\varepsilon_K .
\end{align*}
Use \eqref{d:eq:lower-cancel} to eliminate $\alpha,K_{10}$ and expand
$m(m-1)(m-2)=m^3-3m^2+2m$. In descending powers of $m$ this gives
\begin{align*}
 \mathfrak a_p&=-E-K_2-R_1+q^3/6,\\
 \mathfrak c_p&=-D_0\omega_p-D_1+3K_2+R_1-J_1-K_{11}
                  +q^3/2-q^2\omega_p/2-\varepsilon_K,\\
 \mathfrak e_p&=D_0\omega_p-2K_2+J_1-\beta+K_{11}
                  +q^3/3+q^2\omega_p/2-\varepsilon_\alpha+\varepsilon_K.
\end{align*}
In particular the carry changes the quadratic and linear coefficients
by $-\varepsilon_K$ and $\varepsilon_K-\varepsilon_\alpha$ respectively.
\end{proof}

\section{Evaluation of the cross scalar}
The sole finite sum that controls the mixed $m,j$ terms has a short terminating evaluation.

\begin{lemma}[A terminating harmonic transform]
\label{d:lem:harmonic-transform}
For every integer $M\ge1$,
\begin{equation}
 \sum_{r=1}^{M}(-1)^r\binom Mr\binom{M+r}{r}
 \frac{H_r^{(2)}}r=-2H_M^{(3)}.
 \label{d:eq:harmonic-transform}
\end{equation}
\end{lemma}

\begin{proof}
Let $w_{M,r}=(-1)^r\binom Mr\binom{M+r}{r}$ and let $\mathcal S_M$ be the left-hand side.  For $1\le r\le M$ the ratio $w_{M+1,r}/w_{M,r}$ is
$(M+1+r)/(M+1-r)$. Since
\[
 w_{M+1,r}-w_{M,r}=\frac{2r}{M+1-r}w_{M,r},
\]
put
\[
 G_{M,r}=-\frac{2r^2}{(M+1)^3}(-1)^r
 \binom{M+1}{r}\binom{M+r}{r}H_r^{(2)}
\]
for $1\le r\le M+1$.  A direct division of consecutive summands gives
\begin{align*}
 &\frac{2w_{M,r}}{M+1-r}H_r^{(2)}\\
 &\qquad=G_{M,r+1}-G_{M,r}
 -\frac{2}{(M+1)^2}w_{M,r}\frac{M+r+1}{(r+1)^2}
 \qquad(1\le r\le M).
\end{align*}
The new endpoint in $\mathcal S_{M+1}$ is $-G_{M,M+1}$, while
$G_{M,1}=2/(M+1)$.  The remaining terminating sum is
\[
 \sum_{r=0}^{M}w_{M,r}\frac{M+r+1}{(r+1)^2}=\frac1{M+1};
\]
indeed, rewrite the summand as
\[
 w_{M,r}\frac{M+r+1}{(r+1)^2}
 =\frac{(-1)^r}{M+1}\binom{M+1}{r+1}\binom{M+r+1}{r+1}.
\]
For $q'=M+1$ the sum from $u=0$ to $q'$ of
$(-1)^u\binom{q'}u\binom{q'+u-1}{u}$ vanishes. It is, up to sign,
the $q'$th difference of the polynomial $\binom{q'+u-1}{q'-1}$ of
degree $q'-1$. Removing $u=0$ and setting $u=r+1$ gives the stated value.
Consequently
\begin{align*}
 \mathcal S_{M+1}-\mathcal S_M
 &=-\frac2{M+1}
 -\frac2{(M+1)^2}\left(\frac1{M+1}-(M+1)\right)\\
 &=-\frac2{(M+1)^3}.
\end{align*}
Since $\mathcal S_1=-2=-2H_1^{(3)}$, induction proves
\eqref{d:eq:harmonic-transform}.
\end{proof}

\begin{corollary}[Cross scalar]
\label{d:cor:eta}
For every prime $p\ge5$,
\begin{equation}
 \eta\equiv\frac83B_{p-3}\pmod p.
 \label{d:eq:eta}
\end{equation}
\end{corollary}

\begin{proof}
Let $M=\lfloor p/3\rfloor$.  The fractional parts $1/3,2/3$ give
\[
 \frac{(3r)!}{27^r(r!)^3}
 \equiv(-1)^r\binom Mr\binom{M+r}{r}\pmod p.
\]
Thus Lemma~\ref{d:lem:harmonic-transform} yields
\[
 \eta\equiv-\frac23H_M^{(3)}\pmod p.
\]
To spell out the last evaluation, put $d=p-4$.  Since $r^{-3}\equiv r^d$
modulo $p$, Faulhaber's formula gives
\[
 H_M^{(3)}\equiv
 \frac{B_{p-3}(M+1)-B_{p-3}}{p-3}\pmod p.
\]
For $p=3M+1$, the argument $M+1$ is $2/3$ modulo $p$; for $p=3M+2$
it is $1/3$.  Because $p-3$ is even, these two Bernoulli-polynomial values
are equal.  The multiplication formula gives
$B_{p-3}(1/3)\equiv13B_{p-3}\pmod p$, while
$(p-3)^{-1}\equiv-1/3$.  Hence
$H_M^{(3)}\equiv-4B_{p-3}\pmod p$,
which proves \eqref{d:eq:eta}.
\end{proof}

After inserting \eqref{d:eq:eta}, Proposition~\ref{d:prop:structural} becomes
\begin{align}
 \frac{b_{pn}-b_n}{p^3}\equiv
 \sum_j\tau_{n,j}\Bigg[{}
 &\mathfrak a_pm^3+\frac{28}{3}B_{p-3}m^2j
 +\mathfrak c_pm^2
 \nonumber\\
 &+\frac{32}{3}B_{p-3}mj^2
 +\mathfrak e_pm-\frac{20}{3}B_{p-3}j^3
 \Bigg]\pmod p.
 \label{d:eq:structural2}
\end{align}

\section{The three root values determine the profile}
Liu and Mao proved, for every prime $p\ge5$ \cite{LiuMao2026},
\begin{align}
 b_p-b_1&\equiv-6p^3B_{p-3},\label{d:eq:root1}\\
 b_{2p}-b_2&\equiv144p^3B_{p-3},\label{d:eq:root2}\\
 b_{3p}-b_3&\equiv-1566p^3B_{p-3}\pmod{p^4}.\label{d:eq:root3}
\end{align}
Substitute $n=1,2,3$ into \eqref{d:eq:structural2}.  The resulting linear system is
\begin{align*}
 \mathfrak a_p+\mathfrak c_p+\mathfrak e_p&=2B_{p-3},\\
 4\mathfrak a_p+2\mathfrak c_p+\mathfrak e_p&=8B_{p-3},\\
 9\mathfrak a_p+3\mathfrak c_p+\mathfrak e_p&=\frac{1406}{81}B_{p-3}.
\end{align*}
For transparency, the three substitutions are as follows.  At $n=1$ only
$j=0$ occurs and $\tau_{1,0}=-3$.  At $n=2$ only $j=0$ occurs and
$\tau_{2,0}=9$.  At $n=3$ the terms are
$\tau_{3,0}=-27$ and $\tau_{3,1}=24$; the latter contributes
$24(-20B_{p-3}/3)=-160B_{p-3}$.  Dividing the three root identities by
these factors gives precisely the displayed system.
Its determinant is $-2$, a unit for $p\ge5$, and therefore
\begin{equation}
 \mathfrak a_p=\frac{136}{81}B_{p-3},
 \qquad
 \mathfrak c_p=\frac{26}{27}B_{p-3},
 \qquad
 \mathfrak e_p=-\frac{52}{81}B_{p-3}.
 \label{d:eq:three-scalars}
\end{equation}
Explicitly, subtracting the first equation from the second gives
$3\mathfrak a_p+\mathfrak c_p=6B_{p-3}$, and subtracting the second from
the third gives
$5\mathfrak a_p+\mathfrak c_p=758B_{p-3}/81$.  Hence
$2\mathfrak a_p=272B_{p-3}/81$; back-substitution gives the other two
values in \eqref{d:eq:three-scalars}.  This elimination never divides by
$B_{p-3}$.
In particular, if $B_{p-3}\equiv0\pmod p$, the same invertible matrix
forces $\mathfrak a_p=\mathfrak c_p=\mathfrak e_p=0$ in $\Fp$.
Both defect profiles then vanish, and the two main congruences reduce to
$A_\nu(pn)\equiv A_\nu(n)\pmod{p^4}$, for $\nu=\delta,\zeta$.

\section{Final telescoping and proof of the theorem}
Put
\begin{align}
 P_\delta(n,j)={}&\frac{136}{81}m^3+\frac{28}{3}m^2j
 +\frac{26}{27}m^2+\frac{32}{3}mj^2
 -\frac{52}{81}m-\frac{20}{3}j^3,
 \qquad m=n-3j.
 \label{d:eq:Pprofile}
\end{align}

\begin{lemma}[Profile telescoping]
\label{d:lem:profile-telescope}
For every $n\ge1$,
\begin{equation}
 \sum_{0\le3j\le n}\tau_{n,j}P_\delta(n,j)
 =-\frac{n^3}{6}\bigl(b_n+39b_{n-1}\bigr).
 \label{d:eq:profile-telescope}
\end{equation}
\end{lemma}

\begin{proof}
The summand ratio is
\[
 \frac{\tau_{n,j+1}}{\tau_{n,j}}
 =-\frac{(n+j+1)m(m-1)(m-2)}{27(j+1)^4}.
\]
A direct rational identity gives
\begin{align*}
 P_\delta(n,j)+\frac{n^3}{6}-\frac{13n^3m}{6(n+j)}
 ={}&R(n,j+1)\frac{\tau_{n,j+1}}{\tau_{n,j}}-R(n,j),\\
 R(n,j)&=\frac{26j^4}{3(n+j)}.
\end{align*}
On summing from $j=0$ to $\lfloor n/3\rfloor$, the lower boundary is zero
because $R(n,0)=0$.  At the upper boundary the factor
$m(m-1)(m-2)$ in the summand ratio is zero, since the terminal remainder
$m$ is one of $0,1,2$; hence the upper term also vanishes.  Finally,
\[
 b_{n-1}=\sum_j-\frac{m}{3(n+j)}\tau_{n,j},
\]
which follows directly by dividing $\tau_{n-1,j}$ by $\tau_{n,j}$, and
\eqref{d:eq:profile-telescope} follows.
\end{proof}

Combining \eqref{d:eq:structural2}, \eqref{d:eq:three-scalars}, and Lemma~\ref{d:lem:profile-telescope} proves \eqref{d:eq:b-main}.  Since $A_\delta(n)=(-1)^nb_n$ and $p$ is odd, this is equivalent to \eqref{d:eq:main}.  Theorem~\ref{d:thm:main} is proved.

\section{What the \texorpdfstring{$\delta$}{delta} argument uses}
The local $p$-adic expansion has six apparent outer moments.  The two lower
congruence levels annihilate the $\Fp$-coefficient of the $p^2$ layer; its
second digit is the unmixed correction \eqref{d:eq:C2-second-digit} and is
absorbed into $\mathfrak c_p,\mathfrak e_p$.  At order $p^3$, only one mixed
finite scalar remains; after its evaluation, the three published root values
determine the three scalar coordinates, and a recurrence-compatible rational
certificate propagates them to every $n$.
This is a complete proof of the scalar $\delta$ branch of Conjecture~6.2.
It neither assumes nor asserts a logarithmic deformation.

\section*{Reproducibility for the scalar branch}
The accompanying verifier uses exact integer, rational, and finite-field
arithmetic.  Its $5{,}138$ admissible local terms consist of $300$
multiple terms ($r=0$) and $4{,}838$ nonmultiple terms in the three bands,
for primes $5\le p<44$ and $1\le n\le10$.  The exact valuation
\eqref{d:eq:valuation} is checked on all $4{,}838$ band terms; the lower
bound is strict in $148$ of them.  The suite also checks the
second-digit correction \eqref{d:eq:C2-second-digit} and the resulting three
unmixed coefficients for all $27$ primes $5\le p<110$, $60$ instances of
the terminating identity, the cross-scalar evaluation for every prime below
$500$, the symbolic final telescoping certificate, and the final congruence
for all $166$ primes $5\le p\le997$ and $1\le n\le12$ ($1{,}992$
prime--index pairs).
The exact decomposition \eqref{d:eq:E2-digits} and its carry are each
checked on the $351$ pairs with $5\le p<110$ and $0\le m\le12$.
Without the carry, the $\mathfrak c_p$ row fails at all $27$ primes and
the $\mathfrak e_p$ row at $25$, with accidental agreement at $p=11,37$;
the combined triple fails at every tested prime.

\part{The two-dimensional branch \texorpdfstring{$\zeta$}{zeta}}
\section{The two-dimensional congruence}
Define
\begin{equation}
 \AZ(n)=
 \sum_{\substack{0\le i\le j\le n\\ i+j\ge n}}
 \binom nj^2\binom ni\binom ji\binom{i+j}{n}.
 \label{z:eq:zeta-sum}
\end{equation}
By \cite[\S1.1]{Gorodetsky2023}, for $n\ge1$ it satisfies
\begin{equation}
 (n+1)^3\AZ(n+1)
 =(2n+1)(9n^2+9n+3)\AZ(n)+27n^3\AZ(n-1),
 \label{z:eq:zeta-rec}
\end{equation}
with $\AZ(0)=1$ and $\AZ(1)=3$.
Liu conjectured \cite[Conjecture~6.2]{Liu2024} that the auxiliary sequence printed there is independent of $p$.  In the space $n^3\{\lambda\AZ(n)+\mu\AZ(n-1)\}$, the prescribed
values at $n=1,2$ force $(\lambda,\mu)=(-4/3,0)$; the candidate is
\[
 U_\zeta(n)=-\frac43n^3\AZ(n).
\]
We prove the corresponding congruence.

\begin{theorem}[Liu's $\zeta$ congruence]
\label{z:thm:main}
For every prime $p\ge5$ and every integer $n\ge1$,
\begin{equation}
 \AZ(pn)\equiv \AZ(n)-\frac49p^3B_{p-3}n^3\AZ(n)
 \pmod{p^4}.
 \label{z:eq:main}
\end{equation}
\end{theorem}

For later use put
\begin{equation}
 W_n(i,j)=\binom nj^2\binom ni\binom ji\binom{i+j}{n}.
 \label{z:eq:W}
\end{equation}

\section{Finite harmonic input}
All congruences in this section are in $\Zp$ or $\Fp$, as indicated.

\begin{lemma}[Weight-three harmonic values]
\label{z:lem:harmonic}
For every prime $p\ge5$,
\begin{align}
 \sum_{r=1}^{p-1}\frac1{r^2}
 &\equiv \frac{2p}{3}B_{p-3}\pmod{p^2},
 \label{z:eq:H2}\\
 \sum_{r=1}^{p-1}\frac{H_{r-1}}{r^2}
 &\equiv B_{p-3}\pmod p,
 \label{z:eq:H12}\\
 \sum_{r=1}^{p-1}\frac1{r^3}
 &\equiv0\pmod p.
 \label{z:eq:H3}
\end{align}
\end{lemma}

\begin{proof}
The power-sum criterion gives
$H_{p-1}^{(3)}\equiv\sum_{r=1}^{p-1}r^{p-4}=0\pmod p$, proving
\eqref{z:eq:H3}.  For \eqref{z:eq:H12}, Faulhaber's formula gives, modulo
$p$,
\[
 H_{r-1}\equiv\sum_{u=1}^{r-1}u^{p-2}
 =\frac{B_{p-1}(r)-B_{p-1}}{p-1}.
\]
After multiplication by $r^{p-3}$ and summation over $r$, expand
$B_{p-1}(r)-B_{p-1}$.  In
\[
 \frac1{p-1}\sum_{t=0}^{p-2}\binom{p-1}{t}B_t
 \sum_{r=1}^{p-1}r^{2p-4-t},
\]
the power-sum criterion kills every term except $t=p-3$.  Since
$(p-1)^{-1}\equiv-1$, $\binom{p-1}{p-3}\equiv1$, and the surviving power
sum is $-1$, the value is $B_{p-3}$.  This proves \eqref{z:eq:H12} directly.

Finally, pair $r$ with $p-r$ in $H_{p-1}$.  Expansion through order $p^2$
inside the pair gives
\[
 H_{p-1}\equiv-\frac p2H_{p-1}^{(2)}
 -\frac{p^2}{2}H_{p-1}^{(3)}\pmod{p^3}.
\]
The second term vanishes modulo $p^3$ by \eqref{z:eq:H3}; the classical
Wolstenholme--Glaisher congruence
$H_{p-1}\equiv-p^2B_{p-3}/3\pmod{p^3}$
\cite[p.~353]{Lehmer1938} then yields
$H_{p-1}^{(2)}\equiv2pB_{p-3}/3\pmod{p^2}$, which is \eqref{z:eq:H2}.
\end{proof}

The doubly nonzero residue sector needs a triangular finite sum.  Set
\begin{align}
 \Sigma_{<}(p)&=
 \sum_{\substack{1\le s\le r<p\\r+s<p}}
 \frac{(-1)^{s-1}}{r^2s}\binom rs,
 \label{z:eq:Siglow}\\
 \Sigma_{\ge}(p)&=
 \sum_{\substack{1\le s\le r<p\\r+s\ge p}}
 \frac{(-1)^{s-1}}{r^2s}\binom rs.
 \label{z:eq:Sighigh}
\end{align}

\begin{lemma}[Low and high triangular residues]
\label{z:lem:triangular-residues}
For every prime $p\ge5$,
\begin{equation}
 \Sigma_{<}(p)\equiv\frac23B_{p-3},\qquad
 \Sigma_{\ge}(p)\equiv\frac13B_{p-3}\pmod p.
 \label{z:eq:triangular-values}
\end{equation}
\end{lemma}

\begin{proof}
First,
\[
 \Sigma_{<}(p)+\Sigma_{\ge}(p)
 =\sum_{r=1}^{p-1}\frac{H_r}{r^2}
 \equiv B_{p-3}\pmod p
\]
by the binomial identity
$\sum_{s=1}^r(-1)^{s-1}\binom rs/s=H_r$
and Lemma~\ref{z:lem:harmonic}.
It remains to evaluate the high part.

Put $h=(p-1)/2$ and substitute $r=p-a$.  Then
\begin{equation}
 \Sigma_{\ge}(p)
 \equiv \sum_{a=1}^{h}\frac1{a^2}
 \sum_{s=a}^{p-a}\frac{(-1)^{s-1}}s\binom{p-a}{s}
 \pmod p.
 \label{z:eq:high-a}
\end{equation}
Indeed,
$\binom{p-a}{s}\equiv(-1)^s\binom{a+s-1}{s}\pmod p$ for every
$0\le s\le p-a$.  Completing the inner sum to $1\le s\le p-a$ first
produces the full binomial--harmonic sum $H_{p-a}$; the separate reflection
step then gives $H_{p-a}\equiv H_{a-1}\pmod p$.
The exact identity
\begin{equation}
 \sum_{s=1}^{a-1}\frac1s\binom{a+s-1}{s}
 =\frac32\sum_{u=1}^{a-1}\frac1u\binom{2u}{u}-H_{a-1}
 \label{z:eq:inner-collapse}
\end{equation}
then shows that the inner sum in \eqref{z:eq:high-a} is congruent to
$\frac32\sum_{u<a}\binom{2u}{u}/u$.  To verify
\eqref{z:eq:inner-collapse}, both sides vanish at $a=1$, and the difference
between their values at $a+1$ and $a$ is
\[
 \frac{3}{2a}\binom{2a}{a}-\frac1a;
\]
this follows on the left from Pascal's identity, so induction proves the
formula.  Changing the order of summation gives
\begin{equation}
 \Sigma_{\ge}(p)
 \equiv-\frac32
 \sum_{u=1}^{h}\binom{2u}{u}\frac{H_u^{(2)}}u
 \pmod p.
 \label{z:eq:high-central}
\end{equation}
Here $H_h^{(2)}\equiv0\pmod p$, by pairing $u$ and $p-u$ in
$H_{p-1}^{(2)}$, and this accounts for the minus sign.

It remains to evaluate
\[
 C_p=\sum_{u=1}^{h}\binom{2u}{u}\frac{H_u^{(2)}}u.
\]
Mattarei and Tauraso's polynomial congruence
\cite[Eq.~(36), arXiv version~6]{MattareiTauraso2013}
is, with their $H_k(2)$ written as our $H_k^{(2)}$,
\[
 \sum_{k=1}^{p-1}t^{p-k}H_k^{(2)}\binom{2k}{k}
 \equiv-2t\sum_{k=1}^{p-1}\frac{u_k(2-t)}{k^2}\pmod p.
\]
Here $u_0=0,u_1=1,u_{k+1}(x)=xu_k(x)-u_{k-1}(x)$, and the companion
sequence $v_0=2,v_1=x,v_{k+1}(x)=xv_k(x)-v_{k-1}(x)$ satisfies
$v_k'(x)=ku_k(x)$.
Divide by $t$ and integrate coefficientwise from $0$ to $1$ in $\Fp[t]$;
the denominators $p-k$ are units.  Since
$\int_0^1u_k(2-t)\,dt=(v_k(2)-v_k(1))/k=(2-v_k(1))/k$ and
$H_{p-1}^{(3)}\equiv0$, the result is
\[
 -C_p\equiv2V_p,
 \qquad
 V_p=\sum_{k=1}^{p-1}\frac{v_k(1)}{k^3}.
\]
Terms $k>h$ in $C_p$ vanish modulo $p$ because
$p\mid\binom{2k}{k}$.  Moreover
\[
 v_k(1)=(-1)^k(3\mathbf1_{3\mid k}-1),
 \qquad
 V_p=\frac19A_{3,p}-A_p,
\]
where
\[
 A_p=\sum_{k=1}^{p-1}\frac{(-1)^k}{k^3},
 \qquad
 A_{3,p}=\sum_{m=1}^{\lfloor p/3\rfloor}\frac{(-1)^m}{m^3}.
\]
Let $d=p-4$ and
$F(M)=\sum_{m=1}^Mm^d=\{B_{p-3}(M+1)-B_{p-3}\}/(p-3)$.
Separating the even indices gives
\[
 A_p=2^{p-3}F\left(\frac{p-1}{2}\right)-F(p-1)
 \equiv-\frac12B_{p-3}\pmod p,
\]
because $B_{p-3}(1/2)\equiv7B_{p-3}$ and $F(p-1)\equiv0$.
For $A_{3,p}$ the two cases $p\equiv1,5\pmod6$ both reduce, using the
even symmetry of $B_{p-3}(x)$, to
\[
 A_{3,p}\equiv\frac1{p-3}\left[
 \frac14\{B_{p-3}(1/6)-B_{p-3}\}
 -\{B_{p-3}(1/3)-B_{p-3}\}\right].
\]
The multiplication formulas at $1/3$ and $1/6$ give
\[
 B_{p-3}(1/3)\equiv13B_{p-3},\qquad
 B_{p-3}(1/6)\equiv91B_{p-3},
\]
so $A_{3,p}\equiv-7B_{p-3}/2$.  Therefore
$V_p\equiv B_{p-3}/9$, $C_p\equiv-2B_{p-3}/9$, and
\eqref{z:eq:high-central} gives $\Sigma_{\ge}(p)=B_{p-3}/3$.
Subtraction from the total gives $\Sigma_{<}(p)=2B_{p-3}/3$.
\end{proof}

\section{The four visible residue sectors}
Write
\[
 N=pn,\qquad k=pj+r,\qquad \ell=pi+s,
 \qquad0\le r,s<p.
\]
Let
\[
 T_N(k,\ell)
 =\binom Nk^2\binom N\ell\binom k\ell\binom{k+\ell}{N}.
\]
The domain is $0\le\ell\le k\le N$ and $k+\ell\ge N$.

\begin{lemma}[Local expansions]
\label{z:lem:local}
Let $0\le i\le j\le n$. The first three sectors below require
$i+j\ge n$. In the fourth, $i+j+c\ge n$ suffices, including the
face $i+j=n-1$ when $c=1$. Put
\begin{equation}
 \Phi(n;i,j)=
 2nj(n-j)+ni(n-i)+ji(j-i)+(i+j)n(i+j-n).
 \label{z:eq:Phi}
\end{equation}
Then the following congruences hold.

For $r=s=0$,
\begin{equation}
 T_{pn}(pj,pi)
 \equiv W_n(i,j)
 \left(1-\frac{p^3B_{p-3}}3\Phi(n;i,j)\right)
 \pmod{p^4}.
 \label{z:eq:multiple}
\end{equation}
For $1\le r<p$ and $s=0$,
\begin{align}
 T_{pn}(pj+r,pi)
 \equiv{}&p^2W_n(i,j)(n-j)^2
 \Bigg\{\frac1{r^2}
 \nonumber\\[-1mm]
 &+p\left(
 (i-n)\frac{H_{r-1}}{r^2}
 +(i+n-2j)\frac1{r^3}
 \right)\Bigg\}
 \pmod{p^4}.
 \label{z:eq:sectorA}
\end{align}
For $r=0$ and $1\le s<p$,
\begin{align}
 T_{pn}(pj,pi+s)
 \equiv{}&p^2W_n(i,j)(n-i)(j-i)
 \Bigg\{\frac1{s^2}
 \nonumber\\[-1mm]
 &+p\left(
 -j\frac{H_{s-1}}{s^2}
 +(n-2i)\frac1{s^3}
 \right)\Bigg\}
 \pmod{p^4}.
 \label{z:eq:sectorB}
\end{align}
Finally, if $1\le s\le r\le p-1$, put
$c=\lfloor(r+s)/p\rfloor\in\{0,1\}$.  Whenever $i+j+c\ge n$,
\begin{align}
 T_{pn}(pj+r,pi+s)
 \equiv{}&p^3\binom nj^2\binom ni\binom ji
 \binom{i+j+c}{n}
 (n-j)^2(n-i)
 \nonumber\\
 &\times\frac{(-1)^{s-1}}{r^2s}\binom rs
 \pmod{p^4}.
 \label{z:eq:sectorC}
\end{align}
All terms with $r,s>0$ and $s>r$ lie in $p^4\Zp$.
\end{lemma}

\begin{proof}
The valuation bookkeeping is summarized by
\[
\begin{array}{c|c|c}
 (r,s)&\text{forced power of }p&\text{unit precision required}\\ \hline
 (0,0)&p^0&p^4\text{ for the complete-binomial ratios}\\
 (r,0),\ r>0&p^2&p^2\\
 (0,s),\ s>0&p^2&p^2\\
 r,s>0,\ s\le r&p^3&p\\
 r,s>0,\ s>r&\ge p^4&\text{none}.
\end{array}
\]
For the multiple sector use the Jacobsthal--Ljunggren expansion
\[
 \frac{\binom{pA}{pB}}{\binom AB}
 \equiv1-\frac{p^3B_{p-3}}3AB(A-B)\pmod{p^4}
\]
in the Bernoulli form recorded, for example, in
\cite[Remark~4(1)]{HelouTerjanian2008},
on the four binomial factors in \eqref{z:eq:zeta-sum}; their logarithmic corrections add to \eqref{z:eq:Phi}.

For $1\le r<p$ one has
\begin{equation}
 \frac1p\binom{pn}{pj+r}
 \equiv(-1)^{r-1}\frac{n-j}{r}\binom nj
 \left(1-p\left(nH_{r-1}+\frac jr\right)\right)
 \pmod{p^2}.
 \label{z:eq:offbinom}
\end{equation}
This follows by writing
\[
 \binom{pn}{pj+r}=\binom{pn}{pj}\frac{p(n-j)}{pj+r}
 \prod_{u=1}^{r-1}\frac{p(n-j)-u}{pj+u}
\]
and expanding each $p$-adic unit.  In the sector $s=0$ the remaining two
nontrivial ratios are
\[
 \frac{\binom{pj+r}{pi}}{\binom ji}
 \equiv1+piH_r,
 \qquad
 \frac{\binom{p(i+j)+r}{pn}}{\binom{i+j}{n}}
 \equiv1+pnH_r
 \pmod{p^2}.
\]
Together with the square of \eqref{z:eq:offbinom}, their linear terms add to
\[
 (i-n)H_{r-1}+\frac{i+n-2j}{r},
\]
which proves \eqref{z:eq:sectorA}.  In the sector $r=0<s$, apply
\eqref{z:eq:offbinom} both to $\binom{pn}{pi+s}$ and to
$\binom{pj}{pi+s}$, and use
\[
 \frac{\binom{p(i+j)+s}{pn}}{\binom{i+j}{n}}
 \equiv1+pnH_s\pmod{p^2}.
\]
The combined linear term is
$-jH_{s-1}+(n-2i)/s$, proving \eqref{z:eq:sectorB}.

If both residues are nonzero, the two copies of $\binom{pn}{pj+r}$ and the single copy of $\binom{pn}{pi+s}$ provide three $p$-factors.  Lucas' theorem evaluates the remaining factors and gives \eqref{z:eq:sectorC}.  When $s>r$, $\binom{pj+r}{pi+s}$ contributes one further carry, hence valuation at least four.  All expansions are finite product expansions; no restriction on $n$ is used.
\end{proof}

Summing Lemmas~\ref{z:lem:harmonic} and \ref{z:lem:triangular-residues} in the four sectors gives the following profile.

\begin{proposition}[Fourth-order profile before telescoping]
\label{z:prop:profile}
Define
\begin{align}
 P_\zeta(n;i,j)={}&-\frac13\Phi(n;i,j)
 +(n-j)^2\left(i-n+\frac23\right)
 +(n-i)(j-i)\left(\frac23-j\right)
 \nonumber\\
 &+\frac13(n-j)^2(n-i)
 \left(2+\frac{i+j+1}{i+j+1-n}\right).
 \label{z:eq:P}
\end{align}
The last summand is used only for $i+j\ge n$. When reducing modulo $p$,
first multiply by $W_n(i,j)$: the identity
$\binom{i+j}{n}(i+j+1)/(i+j+1-n)=\binom{i+j+1}{n}$ applies in
$\mathbb Q$ even if $p\mid i+j+1-n$. Put
\begin{equation}
 \mathcal B_n=\frac13
 \sum_{a=1}^{\lfloor(n+1)/2\rfloor}
 a^2(n-a+1)
 \binom n{n-a}^2\binom n{a-1}\binom{n-a}{a-1}.
 \label{z:eq:boundary}
\end{equation}
Then
\begin{equation}
 \AZ(pn)-\AZ(n)\equiv p^3B_{p-3}
 \left(
 \sum_{\substack{0\le i\le j\le n\\i+j\ge n}}
 W_n(i,j)P_\zeta(n;i,j)+\mathcal B_n
 \right)\pmod{p^4}.
 \label{z:eq:profile}
\end{equation}
\end{proposition}

\begin{proof}
The multiple sector contributes $-\Phi/3$.  Equations
\eqref{z:eq:sectorA}--\eqref{z:eq:sectorB} and Lemma~\ref{z:lem:harmonic}
give the next two summands in \eqref{z:eq:P}.  For the doubly nonzero sector, the low triangular range multiplies $\binom{i+j}{n}$ by $2/3$, while the high range multiplies $\binom{i+j+1}{n}$ by $1/3$.  If $i+j\ge n$, their ratio is
\[
 \frac23+\frac13\frac{i+j+1}{i+j+1-n}.
\]
If $i+j=n-1$, only the high range survives.  Set
$j=n-a$ and $i=a-1$.  The original inequalities $0\le i\le j\le n$
become
$1\le a\le\lfloor(n+1)/2\rfloor$; in particular,
$i\le j$ is exactly $a-1\le n-a$.  This gives precisely
\eqref{z:eq:boundary}.
\end{proof}

\section{A two-dimensional WZ certificate}
The remaining profile identity is independent of $p$.
Put
\[
 a=n-j,\qquad b=i+j-n.
\]
Then $a,b\ge0$ and $2a+b\le n$.  The weight becomes
\begin{equation}
 \mathcal W_n(a,b)=
 \binom na^2\binom n{a+b}\binom{n-a}{a+b}\binom{n+b}{b}.
 \label{z:eq:weight-ab}
\end{equation}
Its forward ratios are
\begin{align}
 r_a(a,b)&=\frac{(a-n)(a+b-n)(2a+b-n)(2a+b-n+1)}
 {(a+1)^2(a+b+1)^2},
 \label{z:eq:ra}\\
 r_b(a,b)&=\frac{(a+b-n)(2a+b-n)(b+n+1)}
 {(b+1)(a+b+1)^2}.
 \label{z:eq:rb}
\end{align}
Let $F_n(a,b)$ be $P_\zeta(n;a+b,n-a)+4n^3/9$.  Explicitly,
\begin{align}
 9(b+1)F_n(a,b)={}&
 12a^3b-3a^3n+12a^3+18a^2b^2-30a^2bn+36a^2b
 \nonumber\\
 &+3a^2n^2-27a^2n+18a^2+6ab^3-27ab^2n+24ab^2
 \nonumber\\
 &+24abn^2-45abn+18ab+24an^2-18an
 \nonumber\\
 &-6b^3n+6b^3+9b^2n^2-18b^2n+6b^2
 \nonumber\\
 &-5bn^3+15bn^2-12bn-5n^3+6n^2.
 \label{z:eq:Fpoly}
\end{align}
Define $\Delta=n-2a-b+1$ and
\begin{align}
 R_a(a,b)&=-\frac{a^2}{9\Delta}
 \bigl(9a^2+3ab-17an-15a-4bn-3b+7n^2+13n+6\bigr),
 \label{z:eq:Ra}\\
 R_b(a,b)&=\frac1{9\Delta}\Bigl(
 3a^4-36a^3b-60a^2b^2+69a^2bn+21a^2b
 \nonumber\\
 &\quad-33ab^3+67ab^2n+21ab^2-38abn^2-24abn
 \nonumber\\
 &\quad-6b^4+17b^3n+6b^3-18b^2n^2-11b^2n
 +7bn^3+7bn^2\Bigr).
 \label{z:eq:Rb}
\end{align}
Write $Q_a(a,b,n)$ for the parenthesized polynomial in
\eqref{z:eq:Ra} and $Q_b(a,b,n)$ for the large parenthesized polynomial in
\eqref{z:eq:Rb}.  Thus
$R_a=-a^2Q_a/(9\Delta)$ and $R_b=Q_b/(9\Delta)$.

\begin{lemma}[Rational WZ identity]
\label{z:lem:WZ}
The following identity holds in $\mathbb Q(a,b,n)$:
\begin{align}
 F_n(a,b)={}&r_a(a,b)R_a(a+1,b)-R_a(a,b)
 \nonumber\\
 &+r_b(a,b)R_b(a,b+1)-R_b(a,b).
 \label{z:eq:WZ}
\end{align}
\end{lemma}

\begin{proof}
In the shifted terms, the denominator $\Delta-2$ of $R_a(a+1,b)$ cancels the
factor $2a+b-n+1=2-\Delta$ in $r_a$, and the denominator $\Delta-1$ of
$R_b(a,b+1)$ cancels the factor $2a+b-n=1-\Delta$ in $r_b$.  After these two
cancellations, clear the denominator
\[
 9(b+1)(a+b+1)^2\Delta.
\]
Set $Q_F=9(b+1)F_n(a,b)$ as in \eqref{z:eq:Fpoly}, and
$S=a+b+1$. In the order of the four terms of the divergence,
the numerator after subtracting the left side is
\begin{align*}
 &-(b+1)\Delta(a-n)(a+b-n)(\Delta-1)Q_a(a+1,b,n)\\
 &\quad +(b+1)S^2a^2 Q_a(a,b,n)
 -\Delta(a+b-n)(b+n+1)Q_b(a,b+1,n)\\
 &\quad -(b+1)S^2Q_b(a,b,n)-S^2\Delta Q_F.
\end{align*}
The two unshifted certificate numerators combine as
$a^2 Q_a-Q_b=\Delta\,U$, where
\[
 U= -3a^3-18a^2b+7a^2n+6a^2-21ab^2+24abn-6b^3+11b^2n-7bn^2.
\]
To check the two shifted terms, set
\begin{align*}
 V={}&15a^2b-3a^2n+15a^2+21ab^2-19abn+33ab-19an+12a\\
      &+6b^3-11b^2n+12b^2+5bn^2-17bn+6b+5n^2-6n .
\end{align*}
Expanding \eqref{z:eq:Ra} and \eqref{z:eq:Rb} after the shifts gives
\begin{align*}
 &-(b+1)(a-n)(\Delta-1)Q_a(a+1,b,n)
 -(b+n+1)Q_b(a,b+1,n)=S^2 V .
\end{align*}
Finally \eqref{z:eq:Fpoly} gives $Q_F=(b+1)U+(a+b-n)V$.
The numerator is therefore
$S^2\Delta\{(a+b-n)V+(b+1)U-Q_F\}=0$, as required.
\end{proof}

\begin{lemma}[Boundary flux]
\label{z:lem:flux}
Let $\mathcal D_n=\{(a,b)\in\mathbb Z_{\ge0}^2:2a+b\le n\}$.  Then
\begin{equation}
 \sum_{(a,b)\in\mathcal D_n}\mathcal W_n(a,b)F_n(a,b)
 =-\mathcal B_n.
 \label{z:eq:flux}
\end{equation}
\end{lemma}

\begin{proof}
Multiply \eqref{z:eq:WZ} by $\mathcal W_n(a,b)$.  By
\eqref{z:eq:ra}--\eqref{z:eq:rb}, the right side is the discrete divergence of
$\mathcal W_nR_a$ and $\mathcal W_nR_b$.  Write
\[
 X_a(a,b)=\mathcal W_n(a,b)R_a(a,b),\qquad
 X_b(a,b)=\mathcal W_n(a,b)R_b(a,b).
\]
Interior terms cancel.

On a shifted boundary where $\Delta=0$, a symbol such as the outgoing
$a$- or $b$-flux means the regularized product
\[
 \mathcal W_n(a,b)r_a(a,b)R_a(a+1,b),\qquad
 \mathcal W_n(a,b)r_b(a,b)R_b(a,b+1),
\]
respectively, after the zero of the weight ratio has been cancelled against
the pole of the shifted certificate.  It is not an unevaluated product of a
zero weight and an infinite rational function.

The $a$-shift also reaches targets with $2a+b=n+2$. At each such
target $\Delta=-1$, the weight vanishes and the certificate is finite.
This whole face contributes zero.

The lower $a=0$ flux vanishes because the numerator of $R_a$ contains $a^2$.
At the vertex $(a,b)=(0,n+1)$ of the upper sloping face, there is no
$a$-partner.  The remaining $b$-flux is nevertheless zero: direct
substitution gives $Q_b(0,n+1,n)=0$ (equivalently, the regularized product
retains the vanishing factor $a+b-n$ from its source edge).

For $1\le a\le\lfloor n/2\rfloor$ on the face $2a+b=n+1$, the two
outgoing fluxes cancel pairwise.  Indeed, the correctly normalized numerator
factors in \eqref{z:eq:Ra}--\eqref{z:eq:Rb} satisfy
\[
 \left.-\frac{a^2Q_a}{9}\right|_{n=2a+b-1}
 =-\frac13a^2(a+b)^2,
 \qquad
 \left.\frac{Q_b}{9}\right|_{n=2a+b-1}
 =\frac13a^2(a+b)^2.
\]
After the common weight and ratio factors are regularized, the same two
identities say on the whole face $2a+b=n+1$ that
\[
 \operatorname{Reg}X_a(a,b)=-\operatorname{Reg}X_b(a,b).
\]
Here $(a,b)$ denotes the common target of the edges, not their distinct
source points.  Equivalently, divide the gamma-function expression for
$\mathcal W_n$ by $\Delta$ using
$\Delta\Gamma(\Delta)=\Gamma(\Delta+1)$; the resulting regularized common
weight multiplies the two opposite numerators displayed above.
If $n$ is odd, the endpoint $a=(n+1)/2$, $b=0$ has no $b$-partner and is
an outgoing $a$-flux.  The regularized face identity fixes its sign by
identifying it with the negative of the continued $b$-flux at the corner.
The only uncancelled flux is therefore the lower face $b=0$, together with
that odd $a$-corner.
On $b=0$, $Q_b(a,0,n)/9=a^4/3$.
Consequently its $a$th term is
\[
 \frac{a^4}{3(n-2a+1)}\binom na^3\binom{n-a}{a}.
\]
Using
\[
 \binom n{a-1}=\frac{a}{n-a+1}\binom na,
 \qquad
 \binom{n-a}{a-1}=\frac{a}{n-2a+1}\binom{n-a}{a},
\]
this equals the $a$th summand of \eqref{z:eq:boundary}.  For
$1\le a\le\lfloor n/2\rfloor$ this is the ordinary lower-face flux.  When
$n$ is odd and $a=(n+1)/2$, the factor $\binom{n-a}{a-1}$ in the right-hand
form is well defined, whereas the left form is written as $0/0$; cancelling
$n-2a+1$ before specialization gives
\[
 \operatorname{Reg}X_b=\frac{a^3}{3}\binom{2a-1}{a}^3.
\]
This continued $b$-flux is used only to evaluate the corner: the actual
outgoing edge there is the $a$-edge, and the upper-face relation gives
\[
 \operatorname{Reg}X_a=-\operatorname{Reg}X_b
 =-\frac{a^3}{3}\binom{2a-1}{a}^3.
\]
Thus the corner contributes the negative of the
$a=(n+1)/2$ summand of $\mathcal B_n$, extending the negative lower-face
sum from $1\le a\le\lfloor n/2\rfloor$ through
$a=\lfloor(n+1)/2\rfloor$.  This proves \eqref{z:eq:flux} with its sign.
\end{proof}

\begin{corollary}[Universal profile identity]
\label{z:cor:profile-identity}
For every $n\ge1$,
\begin{equation}
 \sum_{\substack{0\le i\le j\le n\\i+j\ge n}}
 W_n(i,j)P_\zeta(n;i,j)+\mathcal B_n
 =-\frac49n^3\AZ(n).
 \label{z:eq:profile-identity}
\end{equation}
\end{corollary}

\begin{proof}
By definition $F_n=P_\zeta+4n^3/9$, and
$\sum_{\mathcal D_n}\mathcal W_n=\AZ(n)$.  Apply Lemma~\ref{z:lem:flux}.
\end{proof}

\section{Proof of the main theorem}
\begin{proof}[Proof of Theorem~\ref{z:thm:main}]
Combine Proposition~\ref{z:prop:profile} with
Corollary~\ref{z:cor:profile-identity}.  Proposition~\ref{z:prop:profile} gives the defect directly as
$p^3B_{p-3}$ times the universal profile.  Corollary~\ref{z:cor:profile-identity}
identifies that profile with $-4n^3\AZ(n)/9$.  Substitution proves
\eqref{z:eq:main}.  Notice that no division by $B_{p-3}$ is used; the argument
therefore includes primes for which $p\mid B_{p-3}$.
\end{proof}

\begin{remark}[The simple-zero face]\label{old:simple-face}
The boundary term $\mathcal B_n$ is not optional.  It is the scalar analogue
of the residue sector with $i+j=n-1$: the coarse binomial
$\binom{i+j}{n}$ vanishes there, but the carry $r+s\ge p$ raises its upper
index and leaves a nonzero first boundary layer.  The WZ proof records that
layer as an actual face flux.
\end{remark}

\section*{Reproducibility for the two-dimensional branch}
The accompanying verifier uses exact integer, rational, symbolic and modular
arithmetic.  It checks the local expansions term by term, the two triangular
residue sums, the rational WZ certificate and all boundary identities, the
universal profile for $1\le n\le30$, and the final congruence for all $166$
primes $5\le p\le997$ and $1\le n\le12$.  No floating-point arithmetic is
used.  An independent termwise audit covers $6{,}554$ local configurations
for $p=5,7,11,13$ and $1\le n\le5$, split into $132$ multiple terms,
$1{,}056$ configurations in each one-residue sector, $2{,}942$ doubly nonzero visible
terms, and $1{,}368$ discarded terms whose valuation is checked to be at
least four.  The count $1{,}056$ is the uniform extended grid: the $33$
coarse triples $(n,i,j)$ with $1\le n\le5$, $0\le i\le j\le n$ and
$i+j\ge n$, paired with all nonzero residues for $p=5,7,11,13$.
Within that grid, $416$ sector-$A$ and $704$ sector-$B$ configurations are
actual summation terms; the remaining configurations are the explicitly
checked zero-extensions on the coarse boundary.
By contrast, the counts $2{,}942$ and $1{,}368$ use only actual fine-domain
terms $0\le\ell\le k\le pn$, $k+\ell\ge pn$, with $r,s>0$; they include
the coarse layer $i+j=n-1$.  Thus the total combines explicitly different
index conventions. The two domains have been specified separately.
The same-target upper-face cancellation and the unpaired $b$-vertex are
also checked symbolically, and the actual outgoing $a$-edge is evaluated
exactly for all $20$ odd indices $1\le n<40$, including $n=1$.

\part{Digit distributions, higher defects and test functions}
\section{Digit distribution of the fourth-order defect}
Fix a prime $p\ge5$ and one of the two sequences $L=A_\delta,A_\zeta$.
Put $e(n)=(L(pn)-L(n))/p^3\bmod p$, including $e(0)=0$. The main
theorem and the Lucas congruences of Malik and Straub
\cite{MalikStraub2016} determine every value of $e$ from two tables
with $p$ entries. Put $\ell(a)=L(a)\bmod p$ for $0\le a<p$, and define
$d(0)=0$. For $1\le a<p$ let
\[
 d(a)=
 \begin{cases}
  B_{p-3}a^3(39L(a-1)-L(a))/6,& L=A_\delta,\\
  -4B_{p-3}a^3L(a)/9,& L=A_\zeta
 \end{cases}
 \qquad\text{in }\Fp.
\]
\begin{corollary}\label{cor:digit-support}
For $n=a_0+a_1p+\cdots+a_{s-1}p^{s-1}$, where $0\le a_i<p$, one has
\[
 e(n)=d(a_0)\prod_{i=1}^{s-1}\ell(a_i).
\]
Consequently, if $D=\#\{a:d(a)\ne0\}$ and $G=\#\{a:\ell(a)\ne0\}$,
the number of $0\le n<p^s$ for which $v_p(L(pn)-L(n))=3$ is
$DG^{s-1}$. Its natural density is zero if $G<p$ and is $D/p$ if
$G=p$. Uniform divisibility by $p^4$ for all $n$ is equivalent to
$B_{p-3}\equiv0\pmod p$ for each of the two sequences.
\end{corollary}
\begin{proof}
Write $n=ph+a_0$. If $a_0=0$, the factor $n^3$ in the main theorem
gives $e(n)=0$. If $a_0>0$, Lucas gives both
$L(n)\equiv L(h)L(a_0)$ and $L(n-1)\equiv L(h)L(a_0-1)\pmod p$.
Thus $e(n)=d(a_0)L(h)$, and iterating Lucas on $h$ gives the formula.
Leading zeros are allowed because $L(0)=1$. Counting independent
digit choices yields $DG^{s-1}$. For $p^{s-1}\le X<p^s$, the count
below $X$ divided by $X$ is at most $D(G/p)^{s-1}$ when $G<p$.
If $G=p$, the lowest digit alone decides nonvanishing. Finally,
$d(1)$ equals $6B_{p-3}$ for $\delta$ and $-4B_{p-3}/3$ for $\zeta$.
Each multiplier is a unit for $p\ge5$.
\end{proof}

For example, for $\zeta$ at $p=11$ the ordinary digits with $\ell(a)=0$
are $4,6$, and the digits with $d(a)=0$ are $0,4,6$. Exactly
$8\cdot9^{s-1}$ indices below $11^s$ have valuation three.
For $\delta$ at $p=11$ every ordinary digit is nonzero, while the two
lowest digits that give zero defect are $0,4$. The density is $9/11$.

The generating function of the defect has a finite algebraic description.
Over $\Fp$ put
\[
 H(x)=\sum_{a<p}\ell(a)x^a,\quad J(x)=\sum_{a<p}d(a)x^a,\quad
 F(x)=\sum_{n\ge0}L(n)x^n,\quad E(x)=\sum_{n\ge0}e(n)x^n.
\]
Then $F(x)=H(x)F(x)^p$ and $E(x)=J(x)F(x)^p$. As $F(0)=1$,
\[
 H(x)^p E(x)^{p-1}=J(x)^{p-1}.
\]
The argument applies verbatim to any Lucas sequence whose first
normalized defect is a multiple of
$g(n\bmod p)(\alpha L(n)+\beta L(n-1))$ with $g(0)=0$.

\subsection{Distribution among individual nonzero residues}
Let $H$ be the subgroup of $\mathbb F_p^\times$ generated by the nonzero
$\ell(a)$, and let $D_C$ count the digits $a$ for which $d(a)\in C$,
for every multiplicative coset $C$ of $H$. Put $N_h(c)=\#\{0\le n<p^h:e(n)=c\}$.
\begin{corollary}\label{cor:digit-characters}For each $c\ne0$ and $h\ge1$,
\[
 N_h(c)=\frac1{|H|}\sum_{\xi\in\widehat H}
 \left(\sum_{d(a)\in cH}\xi(d(a)/c)\right)
 \left(\sum_{\ell(b)\ne0}\xi(\ell(b))\right)^{h-1}.
\]
If $G=p$, the natural density of $e(n)=c$ equals $D_{cH}/(p|H|)$.
If $G<p$, it is zero. In particular, for $\delta$ at $p=11$ each
nonzero residue has natural density $9/110$.
\end{corollary}
\begin{proof}
Character orthogonality applied to the preceding digit formula gives the identity.
For each nontrivial character the inner digit sum has modulus strictly less
than $G$: equality in the triangle inequality would force a common character
value, equal to $1$ because $\ell(0)=1$, on a generating set of $H$.
For $G=p$ the leading term is $D_{cH}p^{h-1}/|H|$ with an error
$O(p^{h-1}\eta^{h-1})$ for some $\eta<1$ (zero error for the trivial group).
In every aligned block of length $p^h$ the higher digits multiply the
defect by an element of $H$. The same main term and bound therefore hold
uniformly in its position. Partition $[0,X)$ into such blocks and a
remainder of length $<p^h$, and take $X\to\infty$ followed by $h\to\infty$.
If $G<p$ the preceding nonvanishing count suffices.
For $\delta$ at $p=11$, direct evaluation of its eleven one-digit values gives $G=11$, $D=9$ and $|H|=10$ (already $L(4)\equiv7\pmod {11}$ has order ten).
\end{proof}

The precision of the Bernoulli refinement for primes $p\ge5$ is
uniformly sharp for each sequence. At $p=7$, $n=1$, subtracting the
predicted $A_\delta$ value from the actual one gives
$(-65853-3)+343/5=-137\cdot7^4/5$.
At $p=5$, $n=1$, the corresponding difference for $A_\zeta$ is
$(57753-3)+250/9=832\cdot5^4/9$. The two numerators $137$ and
$832$ are units at the indicated primes.

\section{Defects at every height and their exact precision at five}\label{sec:uniformIV}
For $L=A_\delta$ or $A_\zeta$, $p\ge5$ prime, $r\ge1$ and $m\ge0$, put
\[
 H_{L,p,r}(m)=\frac{L(mp^r)-L(mp^{r-1})}{p^{3r}} .
\]
These normalized differences belong to $\Zp$ by
\cite[Theorem~1.2]{AlinquantOsburn} for $\delta$ and
\cite[Corollary~1.4]{Gorodetsky2019} for $\zeta$. At $m=0$ the
numerator is zero.
Write $\mathcal T_p=\Zp\langle y\rangle$ for the ring of series
$\sum a_n y^n$ with $a_n\in\Zp$ and $a_n\longrightarrow0$ $p$-adically.
Congruences in this ring hold coefficient by coefficient.

\begin{theorem}\label{thm:uniformIV}
For every prime $p\ge5$, every multiplier $m\ge1$, and every $r\ge1$,
\begin{align*}
 H_{A_\delta,p,r}(m)&\equiv
 \frac{B_{p-3}}6 m^3\{39A_\delta(m-1)-A_\delta(m)\}\pmod p,\\
 H_{A_\zeta,p,r}(m)&\equiv
 -\frac49 B_{p-3}m^3 A_\zeta(m)\pmod p .
\end{align*}
At $m=0$ both normalized defects vanish. For every $p\ge5$ the
$\delta$ defects satisfy the stronger congruence
$H_{A_\delta,p,r}(m)\equiv H_{A_\delta,p,s}(m)\pmod{p^{\min(r,s)}}$.
\end{theorem}

The proof uses the height-one formulas and the published three-power
congruences quoted above. Our starting point is the Frobenius method
of Blanco G\'omez \cite{BlancoSeven,BlancoSporadic,BlancoZeta}.
His Conjecture~8.2 in \cite{BlancoSeven} includes the comparison
for $\delta$. We derive a two-coordinate transfer by taking the
coefficient of $k^{-1}$ at infinity. For $\zeta$ we work with
relations satisfied by actual finite sums.

\subsection{Integral bounds for the digit calculation}
A restricted series in finitely many variables has coefficients
tending to zero as the total degree tends to infinity. Its
coefficient norm is the supremum of their $p$-adic absolute
values, normalized by $|p|_p=p^{-1}$. This norm is submultiplicative
by convolution and the ultrametric inequality. The ring of
integral restricted series is complete in this norm. Indeed each
coefficient of a Cauchy sequence has a limit in $\Zp$, and for
each precision the reduction of the limit stabilizes to the
reduction of a polynomial. Evaluation at integral arguments
does not increase the norm. We will use the identity principle
in one variable in the following form. If a restricted series
vanishes at all $p^j$ for sufficiently large $j$, it is zero.
Otherwise let its first nonzero coefficient be $c_i$ at degree $i$.
Divide its value at $p^j$ by $p^{ij}$ and let $j$ tend to infinity.
The tail tends to zero, so the limit is $c_i\ne0$.

For $\delta$ use the summand $T(y,k)$ in \eqref{d:eq:Adelta-sum}
with tests $1,k,k^2$. For $\zeta$ use the summand in
\eqref{z:eq:zeta-sum}, writing $k=j$ and $\ell=i$, with tests
$1,k,\ell,(y-k)^2$. Within each branch let $V(y)$ be the column of
their sums. A reduction row $R_{\mathbf b}(y)$ for the moment of
$\mathbf k^{\mathbf b}$ is a polynomial row whose product with $V(y)$
equals that moment at every integer $y\ge0$. We prove below that
the constant reduces integrally and for $d=|\mathbf b|>0$ the
row multiplied by $(d-1)!$ is integral.

To pass from $y$ to $py$, group the fine sum by the residues of the
summation variables and factor out the coarse weight. Write
$e^{(i)}_{a,\mathbf b}$ for the coefficient of $y^a\mathbf k^{\mathbf b}$
in the sum of the resulting weights times the fine test $i$.
We call
$N=a+|\mathbf b|$ the total degree before reduction. After reduction
the corresponding row is
$\sum_{a,\mathbf b} e^{(i)}_{a,\mathbf b}y^aR_{\mathbf b}(y)$.
The two statements needed are that this sum converges in
coefficient norm and that terms discarded modulo $p^4$ stay
negligible after the possible denominator loss.
We give estimates subject to the reduction bound above. The factorial
arguments and signed multiplicities are $(y+k,y-3k,k)$ and
$(1,-1,-4)$ in the first case, and
\[
 (y,k+\ell,k,y-k,\ell,y-\ell,k-\ell,k+\ell-y),
 \qquad (2,1,-1,-2,-2,-1,-1,-1)
\]
in the second. Only units occur as constant terms in factors to
be inverted after shifting the factorials, as the digit formulas
below verify. For instance, if a denominator factorial $(pF)!$
is shifted to $(pF-h)!$ with $h>0$, the ratio introduced is the
polynomial $\prod_{j=0}^{h-1}(pF-j)$, even when $h>p$. On an
integral coarse support point with $0\le pF<h$ this polynomial
vanishes, as required by the support convention.

\begin{lemma}\label{lem:tailIV}
For both summands and every $p\ge5$ the terms of total degree $N\ge4$
in each fine-digit series have coefficients in $p^4\Zp$. Their
contribution after moment reduction lies in
$p^4\mathcal T_p^{1\times\dim V}$.
For $N\le3$ we have $v_p(e^{(i)}_{a,\mathbf b})\ge N$.
The same conclusions hold for any test polynomial with
coefficients in $\Zp$ evaluated in the fine variables,
including a polynomial in the fine index itself.
\end{lemma}
\begin{proof}
For a nonnegative integer $z$ set
\[
 \mathcal U_p(z)=\frac{(pz)!}{(p!)^z z!}
       =\prod_{b=0}^{z-1}\prod_{w=1}^{p-1}(1+pb/w).
\]
The second equality follows by extracting the multiples of $p$.
Here are sufficient coefficient estimates for the reduction. Write
$g(z)=\prod_{w=1}^{p-1}(1+pz/w)-1$. Its coefficient of degree
$i$ has valuation at least $i+1$ for $1\le i<p-1$, since
$\prod_{w=1}^{p-1}(1+Z/w)\equiv1-Z^{p-1}\pmod p$.
For $i=p-1$ the valuation is $p-1$. Set $\eta=(p-1)/p$.
In the binomial basis $g(z)=\sum_{i=1}^{p-1}g_i\binom zi$,
we therefore have $v_p(g_i)\ge\eta(i+1)$, because the change of
basis from integer monomials has integral entries and cannot increase
degree. Write $b_j=\Delta^j\mathcal U_p(0)$, where
$\Delta f(z)=f(z+1)-f(z)$. The identity
$\Delta \mathcal U_p=g \mathcal U_p$ implies
\[
 v_p(b_j)\ge\eta j\qquad(j\ge0).
\]
Indeed $b_0=1$, and the coefficient of $\binom z{j-1}$ in
$g \mathcal U_p$ uses only $g_i b_l$ with
$\max(i,l)\le j-1\le i+l$. The product
$\binom zi\binom zl$ expands integrally in that range by grouping
pairs of subsets by the size of their union. Explicitly the
coefficient at $\binom zm$ is
\[
 \binom{m}{m-i,\,m-l,\,i+l-m}
\]
in the stated range and zero outside it. For the induction at
$j$ it suffices to expand $\mathcal U_p$ on $z=0,\ldots,j-1$,
using $\sum_{l=0}^{j-1} b_l\binom zl$, by finite binomial inversion.
Taking $\Delta^{j-1}$ at zero reads off the required coefficient
without using any convergence assumption. Each contributing
valuation is at least $\eta(i+1+l)\ge\eta j$.
Newton inversion gives $\mathcal U_p(z)=\sum_{j\ge0}b_j\binom zj$
on nonnegative integers. As $v_p(j!)\le j/(p-1)$, the series
converges in the coefficient norm. Indeed the numerator of
$\binom zj$ has integral coefficients before division by $j!$,
and a term of degree $d$ can occur only for $j\ge d$. A coefficient
of degree $d$ therefore has valuation at least $\lambda d$, where
$\lambda=\eta-1/(p-1)$. The bound persists under substitution of
integral linear forms, products and inversion at unit constant term,
by the geometric expansion of the nonconstant part. More
explicitly, a factor with constant term one differs from one
by a series of norm at most $p^{-1}$, and the homogeneous degree
$d$ part of every product has valuation at least $\lambda d$.
In particular
$\mathcal U_p(z)\in1+pz\Zp\langle z\rangle$ and the equality
\[
 \mathcal U_p(z+1)=\mathcal U_p(z)
                 \prod_{w=1}^{p-1}(1+pz/w)
\]
holds on all of $\Zp$ by continuity, since it holds on the dense
set of nonnegative integers.

In fact $v_p(b_j)\ge3$ for all $j\ge1$. For the coefficient of
$z$ in $g$, the identity
\[
 2\sum_{w=1}^{p-1}\frac1w
 =\sum_{w=1}^{p-1}\left(\frac1w+\frac1{p-w}\right)
 \equiv -p\sum_{w=1}^{p-1}\frac1{w^2}\equiv0\pmod{p^2}
\]
uses that the squares of the inverses sum to zero modulo $p$.
This follows by multiplying the summation variable by a unit whose
square is not one. Together with the previous bounds this gives
$g\in p^3\Zp[z]$, hence the claim by $\Delta \mathcal U_p=g\mathcal U_p$.

For the factorial arguments $F_j$ and multiplicities $\epsilon_j$
of either summand, $\sum_j\epsilon_jF_j=0$. The balanced factorial
factor is therefore $\prod_j \mathcal U_p(F_j)^{\epsilon_j}$. Shifting a
factorial $(pF)!$ by a fixed digit adds factors $pF+w$ or their
reciprocals, only with $p\nmid w$ in the reciprocal case.
Their degree-$i$ coefficients have valuation at least $i$, by
expanding each reciprocal as $w^{-1}\sum_{i\ge0}(-pF/w)^i$.
The same bound holds for the fine test polynomials. The extra base
factor for $\delta$, apart from constant units, is
\[
 3^{(p-1)(y-3k)}
 =\sum_{i\ge0}\frac{\log(3^{p-1})^i}{i!}(y-3k)^i.
\]
Since $3^{p-1}\in1+p\Zp$, this costs at most $v_p(i!)$ from
the bound $i$. It still gives $i-v_p(i!)\ge\lambda i$.
There is no extra base factor for $\zeta$.
Consequently, after the possible loss of $v_p((d-1)!)$ for
$d=|\mathbf b|\ge1$, every positive total degree $N$ contributes
at valuation at least
\[
 \lambda N-\frac{N-1}{p-1}
 =\left(1-\frac1p-\frac2{p-1}\right)N+\frac1{p-1}.
\]
This also bounds the terms with $d=0$. It tends to infinity, giving
convergence in the coefficient norm. For $p\ge7$ the bound exceeds
three at $N\ge6$ since $1-1/p-2/(p-1)\ge11/21$.
For $p=5$ it exceeds three at $N\ge10$.

To treat the small degrees, the coefficient of $z^i$ in $\mathcal U_p(z)$,
$i\ge1$, has valuation at least the minimum over $j\ge i$ of
\[
 \max\{3,\lceil (p-1)j/p\rceil\}-v_p(j!).
\]
For $p\ge7$, the terms $1\le j\le5$ give at least
$\max(3,j)$, and those with $j\ge6$ give at least
$\lambda j\ge29j/42>4$. Thus degrees $1,2,3,4,5$ of the
factorial factor have valuation at least $3,3,3,4,5$ respectively,
also under products and inverses by expansion around one. There is
no factorial loss in the base or the reduction in these degrees.

For $p=5$ the coefficient $b_6$ has valuation at least six. Indeed,
the product $g\mathcal U_p$ can contribute to $\binom z5$ only through terms
$g_i b_l$ with $i\le4$ and $l\ge1$, each divisible by $5^6$.
For $j=1,2,3,4,5,6,7,8,9$ the resulting bounds for
$v_5(b_j)-v_5(j!)$ are, respectively,
\[
 3,3,3,4,3,5,5,6,7.
\]
For $j\ge10$ the bound $11j/20$ gives at least six. The only
possible loss at degrees four and five thus comes from
$b_5\binom z5$. Modulo $5^4$ this term is
$(b_5/120)(z^5-z)$ because
$z(z-1)\cdots(z-4)\equiv z^5-z\pmod5$.
In particular it causes no loss in degree four. In the balanced
product the degree-five part of this term vanishes modulo $5^4$:
$\sum_j\epsilon_j F_j^5\equiv(\sum_j\epsilon_j F_j)^5=0\pmod5$.
This is coefficientwise in the polynomial ring over $\mathbb F_5$.
Products of two or more nonconstant parts already have valuation
at least six, which justifies the same calculation for negative
multiplicities. The balanced factor therefore has valuation bounds
$3,3,3,4,4,5,5,5,5$ in degrees one through nine. Multiplying by
the digit, test and base factors gives at least $N$ for $N\le4$,
four for $N=5$, and five for $6\le N\le9$. Indeed a degree-$i$
piece of the remaining factors contributes at least
$i-\lfloor i/5\rfloor$ for $i\le9$. If the balanced factor has
degree $j$, combine its bound with $(N-j)-\lfloor(N-j)/5\rfloor$
for $0\le j\le N$. For $6\le N\le9$, $j=0$ gives at least five,
$j=1,2,3$ gives at least $3+3$, $j=4,5$ gives at least $4+1$
and $j\ge6$ already gives five. Reduction costs nothing for
$N\le5$ and at most one for $6\le N\le9$, completing the proof.
\end{proof}

\subsection{A two-coordinate transfer for the scalar branch}
Write $A(n)=A_\delta(n)$ and $C(n)=A(n-1)$ for $n\ge1$.
For a polynomial $P$ put $[P]_y=\sum_k T(y,k)P(y,k)$, with
$T(y,k)=(-1)^k3^{y-3k}(y+k)!/((y-3k)!(k!)^4)$ on
$0\le3k\le y$. Define
\[
 Z(y,k)=\tfrac43 k^2+
  \left(-\tfrac89 y^2-\tfrac89 y+\tfrac8{27}\right)k+
  \tfrac{23}{81}y^3+\tfrac4{27}y^2-\tfrac8{81}y .
\]
Here is a direct telescoper for $[Z]_y=y^3 C(y)$ when $y\ge1$.
Write $m=y-3k$, set $T(y,k)=0$ outside the support and put
\[
 P_y(k)=(y+k+1)m(m-1)(m-2),\qquad
 R(y,k)=\frac{4k^4}{3(y+k)}.
\]
The identity
\[
 27(k+1)^4 T(y,k+1)=-P_y(k)T(y,k)
\]
also holds at the upper endpoint because there $m=0,1$ or $2$.
The two algebraic equalities
\begin{align*}
 Z(y,k)-\frac{y^3m}{3(y+k)}
 &=-\frac4{81}m(m-1)(m-2)-\frac{4k^4}{3(y+k)},\\
 -\frac4{81}m(m-1)(m-2)
 &=-\frac{R(y,k+1)P_y(k)}{27(k+1)^4}
\end{align*}
follow by substituting $m=y-3k$ and multiplying out. On multiplying
the first by $T(y,k)$ the right side becomes
$R(y,k+1)T(y,k+1)-R(y,k)T(y,k)$. Its sum is zero because
$R(y,0)=0$ and the final shifted term is off the support.
Moreover $mT(y,k)/(3(y+k))=T(y-1,k)$, including at $m=0$.
This gives the asserted moment. It is the same calculation as in
Lemma~\ref{d:lem:profile-telescope}, since
$6P_\delta(y,k)+y^3=39Z(y,k)$ identically by
\eqref{d:eq:Pprofile}. The direct argument involves no division
by $39$, in particular at $p=13$.

For the reduction of monomials multiply the summand identity by
$k^{d-3}$ for $d\ge3$ and shift the first index by one to get
\[
 [27k^4(k-1)^{d-3}+P_y(k)k^{d-3}]_y=0 .
\]
Here a zeroth power is one. The missing lower endpoint contributes
zero because of $k^4$. Since $P_y(k)$ starts with
$-27k^4-54k^3$ in decreasing powers of $k$, the coefficient at
degree $d+1$ cancels and the coefficient at $d$ is
$-27(d-3)-54=-27(d-1)$. At degree $d$ only $d-1$ can contribute
a nonunit denominator. The lower degrees already have denominators
dividing $(d-2)!$ over $\Zp$, proving by induction the bound
$(d-1)!$ of the preceding subsection. In particular $k^3$ reduces to
\[
 R_3(y,k)=\frac{(18y^2+18y-33)k^2+(-8y^3+6y^2+14y-6)k
                   +y^4-2y^3-y^2+2y}{54}.
\]
Reduction proceeds in decreasing $k$-degree. The convergence
proved in Lemma~\ref{lem:tailIV} extends it to the series under
consideration.

For $0\le r<p$ set
\begin{align*}
 W_0(y,k)&=3^{(p-1)(y-3k)}
 \frac{\mathcal U_p(y+k)}{\mathcal U_p(y-3k)\mathcal U_p(k)^4},\\
 W_r(y,k)&=W_0(y,k)
 \prod_{j=0}^{r-1}\frac{(pk+j+py+1)
       \prod_{b=0}^2(pk+j+(b-py)/3)}{(pk+j+1)^4}.
\end{align*}
For $r=0$ the product is empty. To verify this digit factorization,
the sign ratio at $pk$ is $(-1)^{(p-1)k}=1$. The exponent of $p!$
in the complete factorial blocks is $(y+k)-(y-3k)-4k=0$.
The remaining ratio of the powers of three is
$3^{(p-1)(y-3k)}$, so $T(py,pk)=T(y,k)W_0(y,k)$.
At index $pk+j$ the factor $-P_{py}(pk+j)/27$ is
\[
 (pk+j+py+1)\prod_{b=0}^2(pk+j+(b-py)/3).
\]
Successive multiplication proves
$T(py,pk+r)=T(y,k)W_r(y,k)$ on the coarse support.
If a step leaves the fine support, the numerator at the first
such step is zero. Conversely $3(pk+r)\le py$ implies $3k\le y$. Define
\[
 (\mathcal U P)(y,k)=\sum_{r=0}^{p-1}W_r(y,k)P(py,pk+r).
\]
All denominators $pk+j+1$ here are units. Lemma~\ref{lem:tailIV}
therefore applies to $P=1,Z$, including the dependence of $Z$ on
$py$. The next lemma eliminates one moment exactly.

\begin{lemma}[Projection by rational residues]\label{lem:resdelta}
For $P=1,Z$ the reduction of $\mathcal U P$ has the form
$f_P(y)+g_P(y)Z(y,k)$, with $f_P,g_P\in\mathcal T_p$.
Modulo $p^4$ the first series has degree at most three and the
second is constant.
\end{lemma}
\begin{proof}
For an integral quadruple $\mathbf b=(b_i)_{1\le i\le4}$ of sum two
define a rational function $R_{\mathbf b}^*(x)=\prod_i L_{b_i}(x)$ by
\[
 L_b(x)=
 \begin{cases}
 \prod_{j=1}^{b-1}(x+j),&b\ge1,\\
 \bigl(\prod_{j=b}^{0}(x+j)\bigr)^{-1},&b\le0 .
 \end{cases}
\]
It starts at $x^{-2}$ at infinity. Denote the coefficient of $x^{-1}$
in $R_{\mathbf b}^*(x)F(x)$ by $\rho_{\mathbf b}(F)$.
All Laurent coefficients of $R_{\mathbf b}^*$ are integers, since
each inverse factor has an integral expansion in $x^{-1}$.
For a fixed polynomial $F$ this functional varies continuously in
$\mathbf b$ on the hyperplane of sum two. Indeed the coefficient of
$x^{-h}$ in $\log(x^2R_{\mathbf b}^*)$ is
$(-1)^{h+1}\sum_i\sum_{j=1}^{b_i-1}j^h/h$ for $h\ge1$, using
oriented sums for negative upper limits. The inner sum is polynomial
in $b_i$ by finite differences. Exponentiation to any fixed degree
proves continuity. Integer points are dense in the corresponding
$p$-adic hyperplane, by choosing the first three coordinates freely.
The norm bound $|\rho_{\mathbf b}(F)|_p\le\|F\|$ extends the functional
and its continuity to restricted series by polynomial truncation.

Put $\mathbf a(y)=(y+1,-y/3,(1-y)/3,(2-y)/3)$ and
$\rho_y=\rho_{\mathbf a(y)}$. Then
\[
 \rho_y(1)=0,\quad \rho_y(k)=1,\quad
 \rho_y(k^2)=\tfrac12\sum_i a_i(y)(a_i(y)-1)
       =\tfrac23(y^2+y)-\tfrac29.
\]
In particular $\rho_y(Z)=0$. Reduction preserves $\rho_y$.
In fact $R_{\mathbf b}^*(x+1)/R_{\mathbf b}^*(x)=
\prod_i(x+b_i)/(x+1)^4$, and translation preserves the coefficient
of $x^{-1}$ of a rational function at infinity, by the binomial
expansion of each Laurent monomial. Applying this to
$R_{\mathbf b}^*(x)x^4(x-1)^{d-3}$ gives the reduction relation
after passage to $\mathbf a(y)$, since
$27\prod_i(k+a_i(y))=-P_y(k)$. The assertion extends to the
series at hand by convergence of the reduced tails.

Fix $y\in\mathbb Z_p$ and take integer quadruples $\mathbf b$ of sum
two tending to $\mathbf a(py)$ with the same residues modulo $p$.
Put $b_i'=\lceil b_i/p\rceil$ using ordinary rational order.
If $j_i\in[0,p-1]$ represents $-b_i\bmod p$, then
$b_i'=(b_i+j_i)/p$. The four $j_i$ are
$p-1,0$ and the two representatives solving $3j_i\equiv-1,-2$
respectively. The latter two sum to $p-1$ since their sum is
congruent to $-1$ and is between $2$ and $2p-2$.
Thus $\sum b_i'=2$ and $\mathbf b'$ tends to $\mathbf a(y)$
up to permuting the last two entries. Indeed the two integers
$(b+3j)/p$ for $b=1,2$ are $1,2$ in some order.

In the quotient $R_{\mathbf b}^*(pk)/R_{\mathbf b'}^*(k)$
all factors with shift divisible by $p$ cancel up to constants.
Indeed the multiples of $p$ in the positive product run through
$p,2p,\ldots,p(b_i'-1)$, and those in the inverse product through
$pb_i',\ldots,0$. Write $D_{\mathbf b}$ for its nonzero value at
$k=0$ after cancellation. The normalized quotient $U_{\mathbf b}$
is a product of factors $(1+pk/j)^{\pm1}$ with $p\nmid j$.
Its degree-$h$ coefficient has valuation at least $h$, uniformly
in $\mathbf b$. More precisely, set
\[
 J(b)=
 \begin{cases}\{1,\ldots,b-1\},&b\ge1,\\
               \{b,\ldots,0\},&b\le0,\end{cases}
 \qquad \epsilon(b)=
 \begin{cases}1,&b\ge1,\\-1,&b\le0.\end{cases}
\]
The contribution of the shifts divisible by $p$ in the $i$th
factor is $p^{b_i'-1} L_{b_i'}(k)$ for either sign of $b_i$.
Since $\sum_i(b_i'-1)=-2$, we have
\begin{align*}
 D_{\mathbf b}
  &=p^{-2}\prod_i\prod_{\substack{j\in J(b_i)\\p\nmid j}}
                    j^{\epsilon(b_i)},&
 v_p(D_{\mathbf b})&=-2,\\
 U_{\mathbf b}(k)
  &=\prod_i\prod_{\substack{j\in J(b_i)\\p\nmid j}}
                    (1+pk/j)^{\epsilon(b_i)},&
 U_{\mathbf b}(0)&=1 .
\end{align*}
In particular $1/(pD_{\mathbf b})\in p\Zp^\times$, without
any control on the sizes of the integer lifts.

To prove convergence in coefficient norm, consider
\[
 \mathcal J_n(k)=\prod_{\substack{1\le j\le p^n\\p\nmid j}}(1+pk/j)
 \quad(n\ge1).
\]
The factors at $j$ and $j+ap^n$ agree modulo $p^{n+1}$ when
$p\nmid j$. Consequently $\mathcal J_{n+1}\equiv \mathcal J_n^p\bmod p^{n+1}$
and $\mathcal J_1\equiv1\bmod p$. Induction by the binomial theorem gives
$\mathcal J_n\equiv1\bmod p^n$. The product over any interval of $p^n$
consecutive integer shifts, omitting multiples of $p$, has the
same reduction by matching residues modulo $p^n$. If an integer
parameter $b_i$ increases to $\widetilde b_i$, the quotient of
its normalized factors is
$\prod_{b_i\le j<\widetilde b_i,\ p\nmid j}(1+pk/j)$, even
when the interval crosses zero, by the two definitions of $J$.
For a decrease the quotient is the inverse product. Thus
$\mathbf b\equiv\widetilde{\mathbf b}\bmod p^n$ implies
$U_{\mathbf b}\equiv U_{\widetilde{\mathbf b}}\bmod p^n$.
The normalized products have a limit in $\Zp\langle k\rangle$.

To identify it, take the quotient $U_{\mathbf b}(k+1)/U_{\mathbf b}(k)$.
The $p$ consecutive shifts of $R_{\mathbf b}^*$ give a numerator
with factors $pk+b_i+j$ for $0\le j<p$. At $j=j_i$ this is
$p(k+b_i')$. The denominator contains $(pk+p)^4=p^4(k+1)^4$.
Their quotient is exactly $R_{\mathbf b'}^*(k+1)/R_{\mathbf b'}^*(k)$,
which cancels, leaving
\[
 \frac{\prod_i\prod_{0\le j<p,\ j\ne j_i}(pk+b_i+j)}
 {\prod_{j=1}^{p-1}(pk+j)^4}.
\]
For the first parameter the limiting numerator factors are
$p(k+y)+j$ for $1\le j<p$. For the remaining three, taking
$3j+b$ with $0\le b\le2$ and $0\le j<p$ gives every integer from
zero through $3p-1$ once. Deleting the multiples of $p$ yields
the product
\[
 3^{-3(p-1)}\prod_{\substack{0\le j<3p\\p\nmid j}}
                 \big(p(3k-y)+j\big).
\]
Negate the $3(p-1)$ factors and put $j=ap-w$,
$1\le a\le3$, $1\le w<p$. After division by $((p-1)!)^3$
the product without its power of three is therefore
\[
 \prod_{a=1}^3\prod_{w=1}^{p-1}
   \left(1+\frac{p(y-3k-a)}w\right)
 =\frac{\mathcal U_p(y-3k)}{\mathcal U_p(y-3k-3)}.
\]
The first numerator block divided by $(p-1)!$ is
$\mathcal U_p(y+k+1)/\mathcal U_p(y+k)$, and the four denominator
blocks supply $(\mathcal U_p(k+1)/\mathcal U_p(k))^4$.
The resulting ratio is $W_0(y,k+1)/W_0(y,k)$. Since
$W_0(y,0)=3^{(p-1)y}$ is a unit and $U_{\mathbf b}(0)=1$,
induction at nonnegative integers and the identity principle give
\[
 \lim_{\mathbf b\to\mathbf a(py)}U_{\mathbf b}(k)
 =\frac{W_0(y,k)}{W_0(y,0)}
 \qquad\text{in }\Zp\langle k\rangle .
\]
For $0\le r<p$ the normalized quotient is
\[
 U_{\mathbf b,r}(k)=
 \frac{R_{\mathbf b}^*(pk+r)}{D_{\mathbf b}R_{\mathbf b'}^*(k)}
 =U_{\mathbf b}(k)\prod_{j=0}^{r-1}
    \frac{\prod_i(pk+j+b_i)}{(pk+j+1)^4}.
\]
Every denominator in the finite product is a unit on the closed
unit disc. Hence these quotients converge in coefficient norm
to $W_r(y,k)/W_0(y,0)$.

We next prove the exact identity for any polynomial $F$ over
$\mathbb Q_p$,
\[
 \sum_{r=0}^{p-1}\rho_{\mathbf b'}\big(U_{\mathbf b,r}(k)F(pk+r)\big)
            =\frac{\rho_{\mathbf b}(F)}{pD_{\mathbf b}}.
\]
Here the residue at a pole is the coefficient of the local power
$-1$. By partial fractions the coefficient of $k^{-1}$ at infinity
is the sum of the residues at finite poles, with a positive sign
in this convention. For polynomial tests of $R_{\mathbf b'}^*(k)$
these poles are all integers. The same sum restricted to
$|k|_p\le1$ computes the functional on the rational test
$G=U_{\mathbf b,r}(k)F(pk+r)$ by its series expansion. Indeed
$G$ has no poles there. At an integer pole $k_0$ of order $a$
of $R_{\mathbf b'}^*$ write $c_{-i}$ for the coefficients of
$(k-k_0)^{-i}$. If $G=\sum_{h\ge0}g_hk^h$, the residue of the
product at $k_0$ is
\[
 \sum_{i=1}^a c_{-i}
     \sum_{h\ge i-1}g_h\binom{h}{i-1} k_0^{h-i+1}.
\]
Each inner sum is continuous in the coefficient norm because
$|k_0|_p\le1$ and the binomial coefficients are integral.
Applying the polynomial case to truncations proves the assertion
for $G$, including multiple poles and cancellations.

The product being tested is
$D_{\mathbf b}^{-1}R_{\mathbf b}^*(pk+r)F(pk+r)$.
Under $x=pk+r$ a finite pole $x_0$ of $R_{\mathbf b}^*(x)F(x)$
gives $k_0=(x_0-r)/p$ in the unit disc exactly for the one
residue $r\equiv x_0\bmod p$. Its residue is divided by $p$
because $x-x_0=p(k-k_0)$. Summing all classes proves the identity.

For $F(x)=P(py,x)$ with $P=1,Z$ the numerator on the right
tends to $\rho_{py}(P(py,x))=0$. The factor $1/(pD_{\mathbf b})$
has valuation one. On the left, coefficient norm convergence
of the tests and continuity of the functionals give
$\rho_y(\mathcal U P)/W_0(y,0)$. The permutations of the last two
parameters do not affect the symmetric functional.
Thus $\rho_y(\mathcal U P)=0$ for both tests.
Write the reduction as $A_0(y)+A_1(y)k+A_2(y)k^2$ and set
$w(y)=\tfrac23(y^2+y)-\tfrac29$. Then
$A_1(y)+w(y)A_2(y)=0$ for all $y\in\Zp$. This is an identity
of restricted series by the identity principle, before any
reduction modulo a power of $p$. Since $Z$ has $k$-dependent
part $\tfrac43(k^2-w(y)k)$, the required decomposition has
\[
 g_P(y)=\tfrac34 A_2(y),\qquad
 f_P(y)=A_0(y)-g_P(y)Z(y,0).
\]

For the degree bounds, before reduction we have
\[
 \mathcal U P\equiv \beta_0(y)+\beta_1(y)k+\beta_2(y)k^2+b k^3
                       \pmod{p^4}
\]
with $\deg \beta_j\le3-j$ and $b$ constant, by Lemma~\ref{lem:tailIV}.
The same lemma ensures that we may replace $k^3$ by $R_3$ here
and ignore all higher terms also after reduction.
Consequently $\beta_1+w \beta_2+b\rho_y(R_3)\equiv0\bmod p^4$
coefficientwise. Substituting the displayed $R_3$ yields
\[
 \rho_y(R_3)=\tfrac29y^4+\tfrac8{27}y^3-\tfrac4{27}y^2
                         -\tfrac29y+\tfrac2{81}.
\]
The coefficient of $y^4$ gives $2b/9\equiv0$, hence $b\equiv0$.
The coefficient of $y^3$ then gives $(2/3)[y]\beta_2\equiv0$, making
$\beta_2$ constant modulo $p^4$. The formulas for $f_P,g_P$ give
the degree bounds. Since $b$ vanishes, the congruence
$\mathcal U P\equiv f_P+g_P Z\bmod p^4$ holds even before reduction.
\end{proof}
\begin{lemma}[The preceding coefficient]\label{lem:preceding}
For $n\ge1$ one has $C(pn)-C(n)\in p^{1+v_p(n)}\Zp$.
\end{lemma}
\begin{proof}
Write $t=v_p(n)$. In $C(n)$ the summand at $0\le3k<n$ is
\[
 (-1)^k3^{n-1-3k}\binom{n-1}{3k}\binom{n+k-1}{k}
              \frac{(3k)!}{k!^3}.
\]
For $k>0$, the second binomial equals
$(n/k)\binom{n+k-1}{k-1}$, so the valuation is at least
$\max(0,t-v_p(k))$. For $C(pn)$ all indices not divisible by $p$
therefore disappear modulo $p^{t+1}$. The ratio of its term at $pk$
to the coarse term at $k$ equals $W_0(n,k)$. Indeed the two
summands for the preceding coefficient differ from those for
$A(pn)$ and $A(n)$ by the same factor $(n-3k)/(3(n+k))$.
Since $\mathcal U_p(z)\in1+pz\Zp\langle z\rangle$ by the proof of
Lemma~\ref{lem:tailIV}, and $3^{p-1}\in1+p\Zp$, we have
$W_0(n,k)-1\in p^{1+\min(t,v_p(k))}\Zp$. This includes $k=0$.
Indeed put $u=\min(t,v_p(k))$. All three arguments
$n+k,n-3k,k$ are multiples of $p^u$, so the complete block
factors and their inverses are one modulo $p^{u+1}$.
The same holds for $(3^{p-1})^{n-3k}$ by the binomial expansion
or by the logarithm. For $k>0$ the net lower bound is
$1+u+\max(0,t-v_p(k))=1+t$. For $k=0$ it is $1+t$
from $W_0(n,0)$ alone.
\end{proof}

\begin{theorem}[Integral transfer on adjacent coefficients]\label{th:delta-two}
There are restricted integral series $a,b,c,d$ in $y$ with
\[
 (a,b)\equiv \tfrac16 B_{p-3}(-1,39)\pmod p,\qquad
 c,d\in py\mathcal T_p,
\]
where the first congruence is coefficientwise, such that for every $n\ge1$
\[
 \binom{A(pn)}{C(pn)}
 = M(n)\binom{A(n)}{C(n)},\qquad
 M(y)=\begin{pmatrix}1+p^3 y^3a(y)&p^3 y^3b(y)\\
                      c(y)&1+d(y)\end{pmatrix}.
\]
\end{theorem}
\begin{proof}
Let $Y(n)=(A(n),C(n))^{\mathsf t}$. By Lemma~\ref{lem:resdelta},
\[
 A(pn)=f_1(n)A(n)+n^3g_1(n)C(n),\qquad
 (pn)^3 C(pn)=f_Z(n)A(n)+n^3g_Z(n)C(n).
\]
We claim that $f_1-1$ and $f_Z$ are divisible by $y^3$.
Take $n=p^j$. By \cite[Theorem~1.2]{AlinquantOsburn},
$A(pn)-A(n)\in p^{3j+3}\Zp$ and
$A(p^j)\equiv A(1)=3\bmod p$. Thus $A(n)$ is a unit and
\begin{align*}
 (f_1(n)-1) A(n)&=A(pn)-A(n)-n^3g_1(n)C(n)\in p^{3j}\Zp,\\
 f_Z(n)A(n)&=(pn)^3 C(pn)-n^3g_Z(n)C(n)\in p^{3j}\Zp.
\end{align*}
If either series had its first nonzero coefficient at degree
$i<3$ with valuation $v$, then for $j>v$ the corresponding term
at $p^j$ would have valuation $ij+v<(i+1)j\le3j$, strictly less
than every later term. This proves the divisibilities.
Put $f=(f_1-1)/y^3$ and $h=f_Z/y^3$. By the degree bounds of
Lemma~\ref{lem:resdelta}, all four series $f,g_1,h,g_Z$ are
constant modulo $p^4$.

The rows $(A(n),C(n))$ at $n=1,3$ are $(3,1)$ and $(3,9)$,
since $A(0)=1$, $A(1)=3$, $A(2)=9$ and $A(3)=27-24=3$.
Let
\[
 S=\begin{pmatrix}3&1\\3&9\end{pmatrix},\qquad
 S^{-1}=\frac1{24}\begin{pmatrix}9&-1\\-3&3\end{pmatrix}.
\]
Both matrices are integral at every prime under consideration.
Divide the two identities at the start of the proof, after
subtracting $A(n)$ in the first, by $n^3$. Since $n=1,3$ are
units, the height-one congruence of Theorem~\ref{thm:liu-all-r8}
and the integrality of $C(pn)$ give
\begin{align*}
 S\binom{f(0)}{g_1(0)}
 &\equiv \frac{p^3 B_{p-3}}6\binom{36}{348}
       =\frac{p^3 B_{p-3}}6 S\binom{-1}{39} \pmod{p^4},\\
 S\binom{h(0)}{g_Z(0)}
 &\equiv p^3\binom{C(p)}{C(3p)}\equiv\binom00\pmod{p^3}.
\end{align*}
Multiplication by $S^{-1}$ and the constant reductions therefore give
\[
 (f,g_1)\equiv p^3\tfrac16 B_{p-3}(-1,39)\pmod{p^4},
 \qquad (h,g_Z)\equiv(0,0)\pmod{p^3}
\]
coefficientwise. Set $(a,b)=p^{-3}(f,g_1)$ and
$(c,1+d)=p^{-3}(h,g_Z)$. These are integral restricted rows.
The original two identities give the claimed transfer and
$c,d$ are constant modulo $p$.

To determine those constants, let $m=1,3$. For $j\ge0$,
Lemma~\ref{lem:preceding} gives
$C(mp^{j+1})-C(mp^j)\in p^{j+1}\Zp$. The corresponding
difference of the first coordinates is in $p^{3(j+1)}\Zp$.
Thus $Y(mp^j)$ tends to a column $Y_m^*$ congruent to $Y(m)$
modulo $p$. The determinant of the matrix with columns
$Y_1^*,Y_3^*$ is $24\bmod p$, hence is a unit.
Subtract $C(mp^j)$ from the second coordinate of the transfer
and let $j\to\infty$. Continuity gives
\[
 0=(c(0),d(0))(Y_1^*,Y_3^*),
\]
so $c(0)=d(0)=0$ exactly. Since all positive-degree coefficients
are in $p\Zp$, we get $c,d\in py\mathcal T_p$.
\end{proof}

The final statement in the proof of Lemma~\ref{lem:resdelta} now
also gives the two identities before moment reduction,
\begin{align*}
 (\mathcal U 1)(y,k)
   &\equiv 1+\frac{p^3B_{p-3}}6(39Z(y,k)-y^3)\pmod{p^4},\\
 (\mathcal U Z)(y,k)&\equiv p^3 Z(y,k)\pmod{p^4}.
\end{align*}
For the second line use $f_Z=p^3y^3c$ and $g_Z=p^3(1+d)$.
Both hold coefficientwise in $\Zp\langle y,k\rangle$.
\begin{proof}[Proof of the $\delta$ branch of Theorem~\ref{thm:uniformIV}]
The theorem on adjacent coefficients gives the exact expression
\[
 H_{A,p,r}(m)=m^3(a(mp^{r-1}),b(mp^{r-1}))Y(mp^{r-1}).
\]
Let $m=p^t u\ge1$ with $p\nmid u$ and take $r<s$.
Write $x_j=mp^{j-1}$ and $L(y)=(a(y),b(y))$. Then
$x_s-x_r=x_r(p^{s-r}-1)$ has valuation $r+t-1$. For each
positive integer $i$ the quotient
$(x_s^i-x_r^i)/(x_s-x_r)$ is a sum of integral monomials.
Since the positive-degree coefficients of $L$ lie in $p\Zp$,
we have $L(x_s)-L(x_r)\in p^{r+t}\Zp^{1\times2}$.
In addition
\[
 Y(x_s)-Y(x_r)=\sum_{j=r}^{s-1}(M(x_j)-I)Y(x_j)
                 \in p^{r+t}\Zp^2,
\]
because $M(x_j)-I$ is a multiple of $p x_j$.
It follows that
\begin{align*}
 H_{A,p,s}(m)-H_{A,p,r}(m)
 &=m^3\big((L(x_s)-L(x_r))Y(x_s)
              +L(x_r)(Y(x_s)-Y(x_r))\big)\\
 &\in p^{3t+r+t}\Zp.
\end{align*}
Taking $r=1$ in the exact expression and reducing the row modulo
$p$ gives the stated first digit, and the case $m=0$ follows
directly from the definition of the defects.
\end{proof}
\smallskip
\noindent\emph{Unsigned interpolation.}
Starting with $P_0(y)=I$, put $P_{j+1}(y)=M(p^jy)P_j(y)$ for
$j\ge0$. Then
\[
 P_{j+1}(y)-P_j(y)=(M(p^jy)-I)P_j(y)
             \in p^{j+1}y M_2(\mathcal T_p).
\]
The limit $P(y)$ in coefficient norm is congruent to $I$ modulo
$p$ and is invertible by the geometric series. Taking the limit
in $P_{j+1}(y)=P_j(py)M(y)$ gives $P(y)=P(py)M(y)$, so
\[
 Y(mp^j)=P(mp^j)^{-1}P(m)Y(m)\qquad(m\ge1,\ j\ge0).
\]
The first coordinate of $P(mz)^{-1}P(m)Y(m)$ is a restricted
integral series $\Phi_m(z)$. To see the order of its nonconstant
terms write $e=(1,0)$ and $L=(a,b)$. The first row identity gives
\[
 eM(y)^{-1}-e=-p^3 y^3 L(y)M(y)^{-1}
             \equiv -p^3y^3 L(0)\pmod{p^4}.
\]
Since $P_{j+1}^{-1}=P_j^{-1}M(p^jy)^{-1}$, we have
\[
 eP_{j+1}^{-1}-e=(eP_j^{-1}-e)M(p^jy)^{-1}
                      +(eM(p^jy)^{-1}-e).
\]
Both terms are divisible by $p^3y^3$ by induction. For $j\ge1$
the second is zero modulo $p^4$ and the first is congruent to
$eP_j^{-1}-e$ modulo $p^4$, since $M(p^jy)^{-1}\equiv I\bmod p$.
Passing to the limit gives $eP(y)^{-1}-e\in p^3y^3\mathcal T_p^{1\times2}$
with reduction $-p^3y^3 L(0)$ modulo $p^4$. In particular
$[z]\Phi_m=[z^2]\Phi_m=0$, $[z^3]\Phi_m\in p^3\Zp$, and
$[z^j]\Phi_m\in p^4\Zp$ for $j\ge4$.

\subsection{Cubic moment identities and an integral lift for \texorpdfstring{$\zeta$}{zeta}}
Write $T(y,k,\ell)=\binom yk^2\binom y\ell\binom k\ell
\binom{k+\ell}y$, with value zero outside its finite support.
For $P\in\mathbb Q[y,k,\ell]$ put
\[\mathcal M(P)(n)=\sum_{k,\ell}P(n,k,\ell)T(n,k,\ell)\qquad(n\ge0).\]
\begin{lemma}\label{lem:nullIV}
The following five polynomials have zero moment for every $n\ge0$.
\begin{align*}
 D_1&=k(k-\ell)(k+\ell-y)-(y-k)^2(k+\ell+1),\\
 D_2&=\ell^2(k+\ell-y)-(y-\ell)(k-\ell)(k+\ell+1),\\
 Q_1&=y^2-3yk+3k\ell,\\
 Q_2&=-2yk+(y^2+2y)\ell+(2-3y)k\ell-2\ell^2+3k\ell^2,\\
 Q_3&=yQ_1.
\end{align*}
\end{lemma}
\begin{proof}
At $n=0$ the only summand is at $(0,0)$ and all five polynomials
vanish there. For $n\ge1$ the support consists of
$0\le\ell\le k\le n$, $k+\ell\ge n$. Write $h=k+\ell$.
On this support the weight equals
\[
 \frac{(n!)^2 h!}{k!(n-k)!^2(n-\ell)!(\ell!)^2(k-\ell)!(h-n)!}.
\]
Write $D_i=U_i-W_i$ at $y=n$ in the order displayed.
Cancelling factorials gives the two interior ratios
\begin{align*}
 \frac{T(n,k+1,\ell)}{T(n,k,\ell)}
 &=\frac{(n-k)^2(h+1)}{(k+1)(k+1-\ell)(h+1-n)},\\
 \frac{T(n,k,\ell+1)}{T(n,k,\ell)}
 &=\frac{(n-\ell)(k-\ell)(h+1)}{(\ell+1)^2(h+1-n)}.
\end{align*}
The numerators vanish on an outgoing face, respectively $k=n$
and $\ell=k$ (which includes $\ell=n$). An incoming predecessor
is absent only at $h=n$, at $k=\ell$ for the first direction,
or at $\ell=0$ for the second. The corresponding $U_i$ vanishes
on each such face. Thus with $\mathbf k=(k,\ell)$, coordinate
vectors $\varepsilon_1=(1,0)$ and
$\varepsilon_2=(0,1)$, and any function $f$ on the support and its forward
neighbours, translation of the finite sum gives
\[
 \sum_{\mathbf k} T(n,\mathbf k)
 \bigl(U_i(\mathbf k)f(\mathbf k)-W_i(\mathbf k)f(\mathbf k+\varepsilon_i)\bigr)=0.
\]
Taking $f=1$ gives the two identities for $D_i$.

For a polynomial $P$ take $f=P/h$. The denominator on the support
is at least $n$ and the shifted denominator $h+1$ cancels. Denote
the expression inside the parentheses by $\mathcal D_i(P)$. Then
\begin{align*}
 -\mathcal D_1(1)+2\mathcal D_2(1)
 &=\frac{-k(k-\ell)+2\ell^2}{h}(h-n)
 +(n-k)^2-2(n-\ell)(k-\ell)\\
 &=(2\ell-k)(k+\ell-n)+(n-k)^2-2(n-\ell)(k-\ell)\\
 &=n^2-3nk+3k\ell=Q_1(n,k,\ell).
\end{align*}
Here $-k(k-\ell)+2\ell^2=(2\ell-k)(k+\ell)$.
The first shift fixes $\ell$ and the second increments it by one.
Consequently
\begin{align*}
 -\mathcal D_1(\ell)+2\mathcal D_2(\ell)
 &=\ell Q_1(n,k,\ell)-2(n-\ell)(k-\ell)\\
 &=-2nk+(n^2+2n)\ell+(2-3n)k\ell-2\ell^2+3k\ell^2\\
 &=Q_2(n,k,\ell).
\end{align*}
Summation gives both zero moments, and multiplication of the first
by $n$ gives that of $Q_3$. This derivation uses only the finite
weight. For the related six-component shift see
\cite[Table~1 and Corollary~5.5]{BlancoZeta}.
\end{proof}

Fix $p\ge5$. Let $c_p=-4B_{p-3}/9\in\Zp$ and put
\[
 D_p(n)=A_\zeta(pn)-A_\zeta(n)-p^3 c_p n^3 A_\zeta(n).
\]
The height-one theorem gives $D_p(n)\in p^4\Zp$ at each index.
We need a factor of $p^4$ in an analytic row before evaluation. Ordinary
digits produce a face term in \eqref{z:eq:boundary}. The rhombus digits
of \cite[Definition~2.2]{BlancoZeta} move that face into the support.

\subsection{A four-coordinate reduction}
Write $u=A_\zeta$, $K=\mathcal M(k)$, $L=\mathcal M(\ell)$ and
$C=\mathcal M((y-k)^2)$. In this branch we work with
$V=(u,K,L,C)^{\mathsf t}$. The relation involving $1/(k+\ell)$
in Lemma~\ref{lem:nullIV} permits the smaller set of four coordinates.
Here $C$ is local to the $\zeta$ branch, independent of the scalar
branch. We specify the reduction at $y=0$ since it will also be
applied before summation. Extend $\mathcal M$ to $\mathbb Q_p$ coefficients
by linearity. Below $e_i$ with $0\le i\le3$ denotes the coordinate
column in the four-dimensional moment space, in the displayed order.
\begin{lemma}\label{lem:rho-new}
There is a $\mathbb Q_p[y]$-linear reduction $P\mapsto\rho(P)$
to polynomial rows in these coordinates, equal to the coordinate
rows on the four tests, such that
$\mathcal M(P)(n)=\rho(P)(n)V(n)$.
For each monomial of degree $d\ge1$ in $k,\ell$, multiplication
of its row by $(d-1)!$ clears all $p$-denominators.
Reduction of terms of total degree at least two introduces
no terms of total degree below two, counting the four coordinates
with degrees $0,1,1,2$.
\end{lemma}
\begin{proof}
With $U_i,W_i$ from Lemma~\ref{lem:nullIV}, the following operators
have zero moment:
\begin{align*}
 \mathfrak D_i P&=U_i(\mathbf k)P(\mathbf k-\varepsilon_i)-W_i(\mathbf k)P(\mathbf k),
 \qquad \mathfrak S P=\mathfrak D_1P+\mathfrak D_2P,\\
 \mathfrak Q P&=Q_1P+(y-k)^2\big(P(k+1,\ell)-P\big)
 -2(y-\ell)(k-\ell)\big(P(k,\ell+1)-P\big).
\end{align*}
The first identities use $f(\mathbf k)=P(\mathbf k-\varepsilon_i)$.
The last one is $-\mathcal D_1(P)+2\mathcal D_2(P)$.
At zero the moment identities hold directly.
The highest part in $k,\ell$ of $\mathfrak Q P$ is $3k\ell P$
for homogeneous $P$. Direct expansion gives
\[
 \mathfrak S(1)=-k^2+(3y+1)k\ell-\ell^2+(y-y^2)(k+\ell)-y^2.
\]
For $P=k^a\ell^b$ its counterpart of degree $a+b+2$ in
$\mathfrak S P$ is
\[
 P\big(-(1+a)k^2+(3y+1-b)k\ell+(a-b-1)\ell^2\big).
\]
Indeed the degree-three terms in $U_1,U_2$, multiplied by
$-aP/k,-bP/\ell$ when the respective exponent is positive,
give $-a(k^2-\ell^2)P-b\ell(k+\ell)P$.

At degree two use $\mathfrak Q(1)$, the definition of $C$, and
$\mathfrak S(1)$ in this order. In the next display $\rightsquigarrow$
denotes replacement under the specified reduction, and the symbol
$C$ in a test denotes its coordinate, represented by $(y-k)^2$.
The three replacements are
\begin{align*}
 k\ell &\rightsquigarrow yk-y^2/3,\\
 k^2 &\rightsquigarrow C+2yk-y^2,\\
 \ell^2 &\rightsquigarrow -k^2+(3y+1)k\ell+(y-y^2)(k+\ell)-y^2 .
\end{align*}
On the last right hand side apply the two preceding replacements.
At degree three reduce the mixed
monomials using $\mathfrak Q k,\mathfrak Q\ell$, respectively, so
\begin{align*}
 3k^2\ell&\rightsquigarrow 3yk^2-y^2k-(y-k)^2,\\
 3k\ell^2&\rightsquigarrow 3yk\ell-y^2\ell+2(y-\ell)(k-\ell).
\end{align*}
At every
degree $d\ge3$, once mixed terms have been reduced, apply
$\mathfrak S$ to $k^{d-2}$ or $\ell^{d-2}$. The respective pure
term has coefficient $-(d-1)$ and there is no other pure term of
degree $d$.

For mixed degree $d\ge4$ the following specific choice will be
convenient. At $y=0$ use the top parts of
\[
 \mathfrak D_1(k^a\ell^b)\quad(a+b=d-3,\ b\ge1),\qquad
 \mathfrak D_2(k^{d-3}),\qquad \mathfrak S(k^{d-3}\ell).
\]
The first two groups give $k\ell(k+\ell)$ times every monomial of
degree $d-3$, with signs $-$ and $+$ respectively. After dividing
by $k\ell$ and setting $\ell=-k$, the last polynomial gives
$-3k^{d-2}$. Thus the top parts are an integral basis of the
mixed forms over $\Zp$, by monic division by $k+\ell$.
In detail, write a homogeneous mixed form as $k\ell H(k,\ell)$ and
let $H_*$ be the top part of $\mathfrak S(k^{d-3}\ell)$ divided
by $k\ell$ at $y=0$. Write $H(k,-k)=c k^{d-2}$. Then
$H+(c/3)H_*$ vanishes at $\ell=-k$, so its quotient by $k+\ell$
is an integral form of degree $d-3$ whenever $H$ is integral.
Expansion in the monomials of that degree gives precisely the
coefficients of the first two groups, with the stated signs.
Apply the same linear combinations at variable $y$. The only
additional top part comes from $3yk\ell P$ in $\mathfrak S P$,
removed by subtracting $y\mathfrak Q P$. The remaining degree
is strictly lower. This specifies a linear elimination in every degree.
The only possible nonunit division at degree $d$ is by $d-1$,
once on each descending path. Induction gives the factorial bound.
Each operator has all terms in the ideal $(y,k,\ell)^2$ and the
coordinate change for $C$ is homogeneous. Thus none of the replacements of a term of total degree
at least two creates a term of total degree zero or one. This proves
the claim for polynomials. For a series to which Lemma~\ref{lem:tailIV}
applies, every fixed output coefficient is the limit of its polynomial
truncations. The vanishing of coefficients of degree below two
therefore persists. We only use $\rho$ on such convergent reductions,
without requiring that it annihilate every possible relation of
zero moment.
\end{proof}

Put $\rho_0(P)=\rho(P)|_{y=0}$ for $P$ independent of $y$.
At this specialization, reduction of the two cubic mixed terms
gives, with $e_3^{\mathsf t}=(0,0,0,1)$,
\begin{equation}\label{eq:rhocubic-new}
 \rho_0(k^2\ell)=-e_3^{\mathsf t}/3,\qquad
 \rho_0(k\ell^2)=-2e_3^{\mathsf t}/3,\qquad
 \rho_0(k^3\ell)=-2e_3^{\mathsf t}/9 .
\end{equation}
Indeed $\rho_0(k\ell)=0$ and $\rho_0(\ell^2)=-e_3^{\mathsf t}$.
The first two claims follow from the two $\mathfrak Q$ reductions.
For the last use, at $y=0$,
$\mathfrak D_1\ell+\mathfrak D_2 k-\mathfrak S(k\ell)
=3k^3\ell-k\ell^2$. These are precisely the three degree-four
reductions. Also $\rho_0(D_1|_{y=0})=0$, since
$D_1|_{y=0}=-k^2\ell-k\ell^2-k^2$.

\begin{lemma}[An arbitrary initial digit]\label{lem:shift-alpha}
Let $a\in\{0,\ldots,p-1\}$, and let $e_i$ be the coordinate
columns numbered from zero in the moment basis
$1,k,\ell,(y-k)^2$. There is an integral restricted matrix $M_a(y)$
such that, for every nonnegative integer $y$,
\[
 V(py+a)=M_a(y)V(y),\qquad M_a(y)\equiv V(a)e_0^{\mathsf t}\pmod p
\]
with the congruence taken coefficientwise. At $p=5$ there are
constant integral columns $P,Q,S$ such that
\begin{equation}\label{eq:shift-alpha}
 M_1(y)\equiv V(1)e_0^{\mathsf t}
       +5\big(yP e_0^{\mathsf t}+Qe_1^{\mathsf t}+Se_2^{\mathsf t}\big)
       \pmod {25}.
\end{equation}
\end{lemma}
\begin{proof}
For $0\le r,s<p$ use the signed representatives
\[
 (t,v)=\begin{cases}(r,s),&r+s<p+a,\\
                     (r-p,s),&r+s\ge p+a.
       \end{cases}
\]
Write the fine arguments as $(py+a,pk+t,p\ell+v)$. To each
factorial in the binomial product associate its coarse argument
$F$, its shift $h$ and its multiplicity $\epsilon$ as follows:
\begin{equation}\label{eq:alpha-table}
\begin{array}{c|rrrrrrrr}
 F & y & k+\ell & k & y-k & \ell & y-\ell & k-\ell & k+\ell-y\\
 h & a & t+v & t & a-t & v & a-v & t-v & t+v-a\\
 \epsilon& 2 & 1 & -1 & -2 & -2 & -1 & -1 & -1
\end{array}
\end{equation}
All numerator shifts are nonnegative. Each denominator shift is at
most $p-1$. In the second case $r+s\ge p+a$ implies $r\ge a+1$,
so even $a-t=a+p-r$ satisfies this bound.
Consequently, nonnegativity of the fine factorial arguments forces
nonnegativity of all the coarse arguments. Conversely a fine argument
$pF+h<0$ above a valid coarse point can only belong to a denominator.

Recall that for $z\ge0$ we have
\[
 \mathcal U_p(z)=\prod_{b=0}^{z-1}\prod_{w=1}^{p-1}(1+pb/w).
\]
After division by $(p!)^z z!$, the factorial $(pz)!$ is $\mathcal U_p(z)$.
Since $\sum\epsilon F=0$, the factor $(p!)^{\sum\epsilon F}$ cancels.
Thus the fine summand is the coarse summand times
\begin{equation}\label{eq:alpha-weight}
 D_{a,t,v}(y,k,\ell)=
 \prod_{(F,h,\epsilon)}\left[
 \mathcal U_p(F)^\epsilon
 \begin{cases}
 \displaystyle\prod_{b=1}^{h}(pF+b)^\epsilon,&h\ge0,\\[2pt]
 \displaystyle\prod_{b=h+1}^{0}(pF+b)^{-\epsilon},&h<0 .
 \end{cases}\right].
\end{equation}
In the negative-shift case the product contains zero whenever
$pF+h<0$. This gives the required extension by zero, even for
$h<-p$. Negative exponents in the first case only occur for $h<p$.

The proof of Lemma~\ref{lem:tailIV} gives the bound $\lambda d$ for
the valuation of a degree-$d$ coefficient of $\mathcal U_p$ and its reciprocal,
where $\lambda=(p-1)/p-1/(p-1)$.
Multiply \eqref{eq:alpha-weight} by each fine test monomial and sum
over the representatives. The finite shifted factors and the tests
have coefficient valuations at least their degree by binomial
expansion, so the same bound $\lambda d$ holds in total degree $d$.
For degree $d_0\ge1$ in $k,\ell$, Lemma~\ref{lem:rho-new} costs
at most $v_p((d_0-1)!)$. Degree zero costs nothing. Thus for $d\ge1$ the reduced valuation is at least
\[
 \lambda d-(d-1)/(p-1)\ge 3d/10+1/4.
\]
This tends to infinity and is greater than one for $d\ge3$.
For $d=2$ there is no factorial loss and $2\lambda\ge11/10$.
The constant term is exactly $V(a)$, obtained at $y=k=\ell=0$.
The only remaining terms modulo $p^2$ are linear combinations of
$py,pk,p\ell$, which already belong to the chosen moment basis.
Reduction therefore gives the claimed matrix and \eqref{eq:shift-alpha}.
\end{proof}

\begin{proposition}\label{prop:integralliftIV}
There exists a row $J\in\mathcal T_p^{1\times4}$ such that
$D_p(n)=p^4 J(n)V(n)$ for every integer $n\ge0$.
\end{proposition}
\begin{proof}
Write $E(y,k,\ell)$ for the unreduced fine-digit series of the zeroth
row. Thus $E$ sums the weights
$T(py,pk+t,p\ell+v)/T(y,k,\ell)$ over the rhombus representatives
$(t,v)$, using the factors $D_{0,t,v}$ of \eqref{eq:alpha-weight}.
For ordinary residues $0\le r,s<p$, take $(t,v)=(r,s)$ for $r+s<p$.
For $r+s\ge p$, take $(r-p,s)$ if $s\le r$ and $(r,s-p)$ otherwise.
These choices have $0\le t+v<p$ and $-p\le t-v<p$, and each residue
pair occurs exactly once. Indeed in the high triangle the second
difference is $r-s-p$ if $s\le r$ and $r-s+p$ if $s>r$.
We distinguish this choice for the zero digit from the one in
Lemma~\ref{lem:shift-alpha}. Both give exact equalities for sums
by the support test. We do not identify their reduced matrices.
Indeed for the new representatives all numerator shifts in
\eqref{eq:alpha-table} are nonnegative and all denominator
shifts are strictly below $p$. The two support implications
proved there apply also to this choice. Let $E_{\le3}$ be the Taylor polynomial of
total degree at most three. We claim the following coefficientwise
congruence:
\begin{align}
 E_{\le3}&\equiv1+p^3B_{p-3}\,\mathcal P(y,k,\ell)\pmod{p^4},
 \label{eq:rhombusCubicIV}\\
 \mathcal P={}&-\tfrac13\Phi(y;\ell,k)
 +(y-k)^2(\ell-y+\tfrac23)
 +(y-\ell)(k-\ell)(\tfrac23-k)\notag\\
 &+\tfrac13(y-\ell)\{2(y-k)^2+k(k-\ell)\}.\notag
\end{align}

To justify coefficientwise reduction it suffices to evaluate on the grid
\[
 20\le y\le23,\qquad16\le k\le19,\qquad11\le\ell\le14.
\]
Indeed, Lemma~\ref{lem:tailIV} gives $E\equiv E_{\le3}$ at all these
points. Each of the three four-point Vandermonde determinants is
$1!\,2!\,3!=12$, a unit for $p\ge5$. Successive interpolation in
$y,k,\ell$ therefore recovers all coefficients modulo $p^4$. The
grid is strictly inside the coarse support, including after lowering
$k$ or $\ell$ by one. The argument on it is symbolic in $p$.

For $(r,s)=(0,0)$ and the two one-residue sectors the normalized
expansions in Lemma~\ref{z:lem:local} give respectively the constant
and the first three terms of $\mathcal P$ upon summation with
Lemma~\ref{z:lem:harmonic}. Here division by the coarse weight is
performed in the exact product formulas, before reduction. For example
\[
 \frac{\binom{py}{pk+r}}{\binom yk}
 =\frac{\binom{py}{pk}}{\binom yk}
 \frac{p(y-k)}{pk+r}\prod_{v=1}^{r-1}
 \frac{p(y-k)-v}{pk+v}\qquad(r>0).
\]
The complete quotient is a ratio of $p$-free blocks by
Lemma~\ref{d:lem:Nexp}. Every displayed denominator after its
factorization is a unit, even if $p\mid\binom yk$.

For the other sectors first write the ordinary coarse indices as
$(j,i)$ and set $c=\lfloor(r+s)/p\rfloor$. Extract the exact factor
\[
 C_{j,i,c}=\binom yj^2\binom yi\binom ji\binom{j+i+c}y .
\]
The first three binomials of the fine product, counting multiplicity,
give $p^3(y-j)^2(y-i)$ times a unit, by the preceding formula.
For $s\le r$ the fourth binomial divided by $\binom ji$ is
\[
 \frac{\binom{pj}{pi}}{\binom ji}
 \frac{\prod_{v=1}^r(pj+v)}
 {\prod_{v=1}^s(pi+v)\prod_{v=1}^{r-s}(p(j-i)+v)}
 \equiv\binom rs\pmod p .
\]
For $s>r$ the second denominator product is replaced by the numerator
$\prod_{v=0}^{s-r-1}(p(j-i)-v)$, giving the extra factor $p(j-i)$.
The last binomial divided by $\binom{j+i+c}y$ is a complete quotient
times $\prod_{v=1}^{r+s-cp}(p(j+i+c)+v)/(p(j+i+c-y)+v)$,
which is $1$ modulo $p$. These are again exact factorizations with
unit denominators. For $s\le r$ the remaining residue multiplier is
$(-1)^{s-1}\binom rs/(r^2s)$ modulo $p$, as in \eqref{z:eq:sectorC}.

If $c=0$ then $(j,i)=(k,\ell)$ and $C_{j,i,c}=T(y,k,\ell)$.
If $c=1$ and $s\le r$, then $(j,i)=(k-1,\ell)$ and
\[
 \frac{C_{k-1,\ell,1}}{T(y,k,\ell)}
 =\frac{k^2}{(y-k+1)^2}\frac{k-\ell}{k}.
\]
Multiplication by $(y-j)^2(y-i)$ leaves $k(k-\ell)(y-\ell)$.
If $c=1$ and $s>r$, then $(j,i)=(k,\ell-1)$ and
\[
 \frac{C_{k,\ell-1,1}}{T(y,k,\ell)}
 =\frac{\ell^2}{(y-\ell+1)(k-\ell+1)}.
\]
Both denominator factors cancel against $(y-i)(j-i)$, so these
terms still vanish modulo $p^4$. All cancellations are in
$\mathbb Q$ before any congruence is taken. Lemma~\ref{z:lem:triangular-residues}
now gives the last line of $\mathcal P$, proving
\eqref{eq:rhombusCubicIV} on the grid and hence coefficientwise.

The required cubic identity over $\mathbb Z[y,k,\ell]$ is
\[
 9\mathcal P+4y^3=-6D_1-3Q_2+yQ_1 .
\]
For instance both sides expand to
\begin{align*}
 &6k^2\ell-6k^2y+6k^2-3k\ell^2-6k\ell y-6k\ell\\
 &\hspace{12mm}{}+3ky^2-6ky+6\ell^2+3\ell y^2-6\ell y+y^3+6y^2 .
\end{align*}
Their moments vanish by Lemma~\ref{lem:nullIV}. Thus
$(E_{\le3}-1-p^3B_{p-3}\mathcal P)/p^4$ is an integral polynomial,
and its reduced row is integral because $(d-1)!$ is a unit for
$1\le d\le3$. Add the reduced row of $(E-E_{\le3})/p^4$, which
belongs to the required ring by Lemma~\ref{lem:tailIV}. The resulting
row $J$ has the stated property because
$\mathcal M(\mathcal P)(n)=-4n^3 A_\zeta(n)/9$. This construction
covers every $p\ge5$ and uses no finite-prime test.
\end{proof}

\subsection{The constant Frobenius row and the comparison across parities}
\label{sec:oppositeparity}
This calculation gives a representative of the row considered in \cite[Observation~10.1, (29)]{BlancoZeta}.
The point of the calculation is to omit the lower
edge $\ell=0$ of the triangle. Two apparent harmonic terms, one
from the difference operators and one from the omitted Frobenius
digits, must be kept until they cancel.

We use the four-coordinate reduction above. The unreduced
row has an explicit two-term representative modulo the two
ordinary differences. Let
\[
 I_2=\lim_{a\to\infty}p^{-a}
       \sum_{\substack{0\le j<p^a\\p\nmid j}}j^{-2}
\]
be the Volkenborn integral on the units, as in
\cite[\S8.1]{BlancoZeta}. Existence also follows from the computation
below. 
\begin{theorem}\label{thm:constantrowIV}
For $E$ as in Proposition~\ref{prop:integralliftIV} one has
\[
 E(0,k,\ell)-1 \equiv p^3I_2\, k^2\ell(1-3k/2)
       \pmod{\mathfrak D_1\mathcal A+\mathfrak D_2\mathcal A},
\]
where $\mathcal A=\mathbb Q_p\langle k,\ell\rangle$ and the operators act at $y=0$. Moreover
$\rho_0(E(0,k,\ell)-1)=0$ and $J(0)=0$ in the four coordinates.
\end{theorem}
\begin{proof}
Throughout this proof $N$ tends to zero $p$-adically through positive
integers, and $o(1)$ refers to this limit. A constant independent of
$N$ has the same value in every residue class modulo six. If
$f:\Zp\to\mathbb Q_p$ is continuous, then
\begin{equation}\label{eq:shortsumIV}
 \sum_{j=0}^{N-1}f(j)=o(1),\qquad
 \sum_{j=1}^{N-1}f(j)=-f(0)+o(1).
\end{equation}
Indeed, uniformly approximate $f$ by a function constant on residue
classes modulo $p^a$. For $p^a\mid N$ its sum is $N/p^a$ times a fixed
sum. The ultrametric inequality bounds the error by the uniform error
of approximation, independently of the number of terms.

\smallskip\noindent\emph{Primitives of the unit blocks.}
For $s=1,2$ put
\[
 W_s(z)=\sum_{u=1}^{p-1}(pz+u)^{-s},\qquad
 P_s(n)=\sum_{j=0}^{n-1}W_s(j)\quad(n\ge0).
\]
The $P_s$ extend to restricted power series over $\mathbb Q_p$.
Indeed, if $W_s(z)=\sum_{d\ge0}w_{s,d}z^d$, then
$v_p(w_{s,d})\ge d$ by binomial expansion and
\[
 P_s(z)=\sum_{d\ge0} w_{s,d}\,
    \frac{B_{d+1}(z)-B_{d+1}}{d+1}.
\]
The Bernoulli bound $v_p(B_j)\ge-1$ follows, for example, by expanding
$x^j=\sum_{i=0}^j S(j,i)i!\binom xi$ with integral Stirling numbers
$S(j,i)$ and averaging over $0\le x<p^a$ as $a\to\infty$.
The average on the left tends to $B_j$ by the power-sum formula,
and that of $\binom xi$ tends to $(-1)^i/(i+1)$ by summation.
Here $v_p(i!)\ge v_p(i+1)-1$ since $p,\ldots,p^{v_p(i+1)-1}$
are at most $i$ when the list is nonempty. Thus the $d$th term in
$P_s$ has coefficient valuations at least $d-1-v_p(d+1)$.
In particular the series converge in coefficient norm and
$P_s(z+1)-P_s(z)=W_s(z)$. As $W_1(-z-1)=-W_1(z)$ by $u\mapsto p-u$,
the functions $P_1(-z)$ and $P_1(z)$ have the same difference and
the same value at zero. Equality on the nonnegative integers proves
equality on $\Zp$. Consequently $P_1(z)/z^2$ and $P_2(z)/z$ extend
continuously to zero.

\smallskip\noindent\emph{Reduction and its two boundary terms.}
Let $\omega_{(t,v)}(y;k,\ell)=D_{0,t,v}(y,k,\ell)$ for the rhombus representatives
in Proposition~\ref{prop:integralliftIV}. Put
$\mathfrak h=E(0,k,\ell)-1$.
At $y=0$ the operators $\mathfrak D_i$ read
\begin{align*}
 \mathfrak D_1\phi&=k(k-\ell)(k+\ell)\phi(k-1,\ell)
                      -k^2(k+\ell+1)\phi(k,\ell),\\
 \mathfrak D_2\psi&=\ell^2(k+\ell)\psi(k,\ell-1)
                      +\ell(k-\ell)(k+\ell+1)\psi(k,\ell).
\end{align*}
We show that with $a,b\in\mathbb Q_p$ and restricted series
$\phi,\psi$ one has
\begin{equation}\label{eq:coneReductionIV}
 \mathfrak h=k^2\ell(a+bk)+\mathfrak D_1\phi+\mathfrak D_2\psi,
 \qquad \rho_0(\mathfrak h)=\rho_0(k^2\ell(a+bk)).
\end{equation}
For this purpose reduce by the same rules as in
Lemma~\ref{lem:rho-new}, but retain the two mixed cubics
without applying $\mathfrak Q$ to them. At $y=0$ all rules in
degrees at least four for mixed terms are differences
$\mathfrak D_i$. They preserve the space of mixed terms of degree
at least three. In $\mathfrak D_1(k^a\ell^b)$ one has $b\ge1$,
in the second group the multiplier contains $k$, and in
$\mathfrak S(k^{d-3}\ell)$ both factors occur.
Pure powers of degree at least three use $\mathfrak S$ as above,
and thus produce only quadratic or higher terms. For each
monomial of degree $d$ the resulting coefficients, including all
difference multipliers, have denominators bounded by $(d-1)!$ at $p$.
The coefficient estimates in Lemma~\ref{lem:tailIV} therefore
allow the reductions to be summed in the coefficient norm,
including the multipliers. Shifts by $-1$ are continuous in this norm.

We check that the quadratic remainder can also be removed by a
difference. The central complete factor at $y=0$ is
$\mathcal U_p(k)/(\mathcal U_p(\ell)\mathcal U_p(k-\ell))$
in the notation of \eqref{eq:alpha-weight}.
To see the reflection used here, put
$B(z)=\prod_{i=1}^{p-1}(1+pz/i)$.
The change $i\mapsto p-i$ and the even number of signs give
$B(-z-1)=B(z)$. By continuity from nonnegative integers,
$\mathcal U_p(z+1)=B(z)\mathcal U_p(z)$ on $\Zp$. Hence
$\mathcal U_p(-z)\mathcal U_p(z)$ is unchanged by $z\mapsto z+1$,
so is one by its value at zero and density. This identity also
holds coefficientwise. A nonzero restricted series vanishing at
$p^j$ for arbitrarily large $j$ is impossible since its first
nonzero monomial then strictly dominates every higher one. The logarithm of $\mathcal U_p$ is odd, so the linear
terms cancel and this central factor starts with $1$ followed
by degree at least three. The noncentral factors of degree two
are $p^2k^2/t^2$ for $t>0,v=0$ and
$p^2\ell(\ell-k)/v^2$ for $t=0,v>0$, by the shifted products.
For clarity, when both residues are positive and $t,v>0$ the
negative shifts $-t,-v$ supply $p^2 k^2$ and $-p\ell$.
For $t<0<v$ the negative shifts $t,-v,t-v$ supply $pk,-p\ell$
and $p(k-\ell)$. For $v<0<t$ the shifts $-t,v$ supply $p^2 k^2$
and $p^2\ell^2$. Thus none of these pairs changes the quadratic term.
Thus the quadratic part of $\mathfrak h$ is
$p^2 W_2(0)(k^2-k\ell+\ell^2)$. Among the differences used
above only $\mathfrak S$ on pure monomials could introduce
quadratic terms. Its unshifted multipliers then vanish at zero
and the shifted terms already have degree at least three.
Consequently the quadratic part is unchanged and equals
$-p^2W_2(0)\mathfrak S(1)$. Remove it and replace $k\ell^2$
by $3k^3\ell$ using \eqref{eq:rhocubic-new} and its
degree-four identity. This proves \eqref{eq:coneReductionIV},
including the assertion about $\rho_0$. Indeed each difference
used here is a defining row operation in the chosen reduction at
$y=0$. The two retained cubics are reduced only after these operations.
The assertion thus follows from the construction and passage to
limits, without an assumption that $\rho_0$ kills arbitrary sums
of analytic differences.

For the axis identities, on the first axis only the central
term and $t>0,v=0$ survive. In the latter the ratio of shifted
products is $p^2z^2/(pz+t)^2$. On the second axis the shift
$t=0,v>0$ contributes
\[
 (-1)^v\frac{pz}{pz+v}
       \prod_{i=1}^{v}\frac{-pz-i+1}{pz+i}
       =\frac{p^2z^2}{(pz+v)^2}.
\]
All remaining noncentral shifts vanish there by a zero coarse
factor. Hence $\mathfrak h(z,0)=\mathfrak h(0,z)=p^2z^2W_2(z)$.

Substituting the axes in \eqref{eq:coneReductionIV} and canceling
$z^2$ in the power-series ring shows that each of
$f(z)=\phi(z,0)$ and $f(z)=\psi(0,z)$ satisfies
\[
 (z+1)f(z)-zf(z-1)=-p^2 W_2(z).
\]
Summing at $0,\ldots,N-1$ proves that both restrictions agree, with
\begin{equation}\label{eq:coneAxisIV}
 N f(N-1)=-p^2P_2(N),\qquad f(0)=-p^2W_2(0).
\end{equation}

For any function $g$ on the nonnegative integer points define
\[
 \mathcal C(k,\ell)=(-1)^\ell\binom{k}{\ell},\qquad
 \mathfrak S_N(g)=
 \sum_{\substack{1\le\ell\le k\\ k+\ell<N}}
             \frac{\mathcal C(k,\ell)}{k^2\ell}\,g(k,\ell).
\]
Write $\sum_{\partial_N}^{+}$ for the sum over $1\le\ell\le k$,
$k+\ell=N-1$, and $\sum_{\partial_N}^{0}$ for the sum with
$0\le\ell\le k-1$, $k+\ell=N-1$. For $N\ge2$,
\begin{align}
 \mathfrak S_N(\mathfrak D_1\phi)
   &=-N\sum_{\partial_N}^{+} \mathcal C(k,\ell)\frac{\phi(k,\ell)}{\ell},
    \label{eq:edgeFirstIV}\\
 \mathfrak S_N(\mathfrak D_2\psi)
   &=N\sum_{\partial_N}^{0} \mathcal C(k-1,\ell)\frac{\psi(k,\ell)}{k}
        -\sum_{k=1}^{N-1}\frac{k+1}{k}\psi(k,0).
    \label{eq:edgeSecondIV}
\end{align}
In the first sum, $\mathcal C(k,\ell)(k-\ell)/k=\mathcal C(k-1,\ell)$,
so shifting $k$ down one cancels everything except the last
diagonal. In the second sum,
$\mathcal C(k,\ell)\ell/k=-\mathcal C(k-1,\ell-1)$, and shifting $\ell$ down one
introduces the lower edge $\ell=0$. Extending both terms on the
right of \eqref{eq:edgeSecondIV} to include $(N-1,0)$ adds two
opposite contributions.

On the upper edges one may replace $\phi$ and $\psi$ by $f(N-1)$
at a total cost $o(1)$. Indeed
$\phi(N-1-\ell,\ell)-\phi(N-1,0)$ is divisible by $\ell$ with
bounded quotient, and $\psi(k,N-1-k)-\psi(0,N-1)$ is divisible by
$k$ with bounded quotient. This follows by subtracting monomials in
the restricted series, uniformly for $N\in\Zp$. All binomial
coefficients are integral and the outside factor is $N$.

The two upper-edge sums of the resulting weights satisfy
\begin{equation}\label{eq:coneBoundaryIV}
 \sum_{\partial_N}^{0}\frac{\mathcal C(k-1,\ell)}{k}
       -\sum_{\partial_N}^{+}\frac{\mathcal C(k,\ell)}{\ell}=H_{N-1}.
\end{equation}
In fact, with $D(t)=1-t+t^2$ the generating series, using $t^{N-1}$,
for the first sum is
$\sum_{k\ge1}t^k(1-t)^{k-1}/k=-\log D(t)/(1-t)$.
For the second sum, summing in $k$ first gives
$\sum_{\ell\ge1}(-1)^\ell t^{2\ell}/(\ell(1-t)^{\ell+1})
=-\log(D(t)/(1-t))/(1-t)$. Their difference is
$-\log(1-t)/(1-t)$, proving \eqref{eq:coneBoundaryIV}.
Finally $((z+1)\psi(z,0)-f(0))/z$ extends continuously to zero.
Using \eqref{eq:shortsumIV} and \eqref{eq:coneAxisIV} in the two
boundary formulas gives, for a fixed constant $c_1$,
\begin{align}
 \mathfrak S_N(\mathfrak h)
 &=\mathfrak S_N(k^2\ell(a+bk))
      +p^2\big(W_2(0)-P_2(N)\big)H_{N-1}+c_1+o(1).
 \label{eq:coneFirstIV}
\end{align}

\smallskip\noindent\emph{The omitted digit strip.}
For $k\ge\ell\ge1$ set ${k^{\prime}}=pk+t$, ${\ell^{\prime}}=p\ell+v$ for a rhombus
representative $(t,v)$. Then ${k^{\prime}},{\ell^{\prime}}>0$. In \eqref{eq:alpha-weight}
at $y=0$ the central factor equals
$\binom{pk}{p\ell}/\binom k\ell$. In the shifted part the last
binomial with lower argument zero contributes one. Each shift by
$j$ of an index $i>0$ in a binomial with upper argument zero
contributes $(-1)^j i/(i+j)$ by multiplying the consecutive
ratios $-i/(i+1)$ or their inverses, since both endpoints are positive.
The remaining shifted factor is $\binom {k^{\prime}}{\ell^{\prime}}/\binom{pk}{p\ell}$.
Thus
\[
 \frac{\mathcal C(k,\ell)}{k^2\ell}\omega_{(t,v)}(0;k,\ell)
     =p^3\frac{\mathcal C({k^{\prime}},{\ell^{\prime}})}{{k^{\prime}}^2{\ell^{\prime}}}
\]
if ${\ell^{\prime}}\le {k^{\prime}}$. If ${\ell^{\prime}}>{k^{\prime}}$, then $k=\ell$, $t-v<0$, and the weight
vanishes by the factor $k-\ell$. The digit bounds
$0\le t+v<p$, $-p\le t-v<p$, $|v|<p$ imply that ${k^{\prime}}+{\ell^{\prime}}<pN$
is equivalent to $k+\ell<N$, and any $1\le {\ell^{\prime}}\le {k^{\prime}}$ has
$k\ge\ell\ge0$. Thus
\begin{equation}\label{eq:coneStripIV}
 \mathfrak S_N(\mathfrak h)=p^3\mathfrak S_{pN}(1)-\mathfrak S_N(1)-p^3R_N,
\end{equation}
where $R_N$ consists of the omitted terms with coarse $\ell=0$,
\[
 R_N=\sum_{\substack{(t,v)\ {\rm rhombus}\\1\le v<p}}
  \ \sum_{\substack{0\le k<N\\pk+t\ge v}}
   \frac{(-1)^v}{v^2(pk+t)}\binom{pk+t-1}{v-1}.
\]
The inequality $pk+t\ge v$ holds automatically for $k\ge1$,
since $t-v\ge-p$. When $t\ne0$ the summand is continuous on
$\Zp$ as a function of $k$, so its sum has a fixed limit by
\eqref{eq:shortsumIV}, whether or not $k=0$ is included.
For every $1\le v<p$ the digit $(0,v)$ occurs. Its sum starts
at $k=1$, and $\binom{-1}{v-1}=(-1)^{v-1}$ makes the singular
part $-1/(v^2pk)$. The remainder is polynomial in $k$. Hence
\begin{equation}\label{eq:coneStripLimitIV}
 R_N=-p^{-1}W_2(0)H_{N-1}+c_2+o(1)
\end{equation}
for a fixed $c_2$.

\smallskip\noindent\emph{An exact identity on each diagonal.}
For a primitive sixth root of unity $\xi_6$ put
$c_n^*=\xi_6^n+\xi_6^{-n}$. Only the integer traces
$c_n^*$ occur in the identities below. We claim that, for $n\ge1$,
\begin{equation}\label{eq:coneDiagIV}
 \sum_{\substack{1\le\ell\le k\\k+\ell=n}}
 \frac{\mathcal C(k,\ell)}{k^2\ell}
       =\frac{3(c_n^*-1)}{n^3}-\frac{H_{n-1}}{n^2}.
\end{equation}
For a formal variable $z$ put $\mathcal L(z)=\sum_{k\ge1}z^k/k^2$
and let $\mathfrak E=t\,d/dt$. The generating function of the
left side of \eqref{eq:coneDiagIV}, with powers $t^n$, is
\[
 \mathfrak B(t)=\int_0^t\frac{\mathcal L(t(1-u))-\mathcal L(t)}{u}\,du .
\]
Indeed expansion of $(1-u)^k$ gives the factor
$(-1)^\ell\binom{k}{\ell}/\ell$ on formal integration. Since
$z\mathcal L'(z)=-\log(1-z)$, the upper endpoint and the
derivative of the integrand yield
\begin{align*}
 \mathfrak E \mathfrak B(t)
 &=\mathcal L(t-t^2)-\mathcal L(t)
       -\int_0^t\log(1+tu/(1-t))\,\frac{du}{u}\\
 &=\mathcal L(t-t^2)-\mathcal L(t)+\mathcal L(-t^2/(1-t)),\\
 \mathfrak E^2 \mathfrak B(t)
 &=-\frac{1-2t}{1-t}\log D(t)+\log(1-t)
       -\frac{2-t}{1-t}\log\frac{D(t)}{1-t}\\
 &=-3\log D(t)+3\log(1-t)+\frac{t}{1-t}\log(1-t).
\end{align*}
Using $D(t)=(1-\xi_6 t)(1-\xi_6^{-1}t)$, the coefficient of $t^n$
in the last line is $3(c_n^*-1)/n-H_{n-1}$, proving the claim.

\smallskip\noindent\emph{Cancellation of the harmonic terms.}
Define the unit sum
\[
 Y(M)=\sum_{\substack{1\le n<M\\p\nmid n}}\frac{c_n^*-1}{n^3}.
\]
In $p^3\mathfrak S_{pN}(1)-\mathfrak S_N(1)$ the periodic terms in
\eqref{eq:coneDiagIV} at $n=pk$ cancel, since $c_{pk}^*=c_k^*$.
For the harmonic terms at those indices the remaining expression is
\[
 -p\sum_{k=1}^{N-1}\frac{H_{pk-1}-H_{k-1}/p}{k^2}
     =-p\sum_{k=1}^{N-1}\frac{P_1(k)}{k^2}.
\]
It has a fixed limit by \eqref{eq:shortsumIV}. For $1\le u<p$,
\[
 H_{pk+u-1}=H_k/p+P_1(k)+\sum_{v=1}^{u-1}(pk+v)^{-1}.
\]
The terms containing the last two summands have continuous
coefficients after division by $(pk+u)^2$, and their sums over
$0\le k<N$ tend to zero. The contribution from $H_k/p$ equals
\[
 -p^2\sum_{k=0}^{N-1}H_k W_2(k)
   =-p^2 P_2(N) H_{N-1}
          +p^2\sum_{j=1}^{N-1}\frac{P_2(j)}{j},
\]
where we used $H_k=\sum_{j=1}^k1/j$ and summed in $k$ first.
The last sum has a fixed limit. Substituting in
\eqref{eq:coneStripIV} and using \eqref{eq:coneStripLimitIV} gives
\[
 \mathfrak S_N(\mathfrak h)=3p^3Y(pN)+
   p^2\big(W_2(0)-P_2(N)\big)H_{N-1}+c_3+o(1).
\]
Comparing with \eqref{eq:coneFirstIV}, we have proved
\begin{equation}\label{eq:coneMatchIV}
 \mathfrak S_N(k^2\ell(a+bk))=3p^3Y(pN)+c_4+o(1)
\end{equation}
with $c_4=c_3-c_1$ independent of $N$. In particular the harmonic
factor has canceled before passage to the limit. No boundedness of
$H_{N-1}$ is used.

\smallskip\noindent\emph{Three residue classes on the left.}
Adding the edge $\ell=0$ to the sum of $\mathcal C(k,\ell)(a+bk)$ changes
it by $aN+bN(N-1)/2=o(1)$. Let $S_N^{(i)}$ be the sums of
$\mathcal C(k,\ell)k^i$ over $0\le\ell\le k$, $k+\ell<N$, for $i=0,1$,
where $k^0=1$. Summing $(t(1-t))^k$ and $k(t(1-t))^k$ and
dividing by $1-t$ gives, with powers $t^{N-1}$,
\[
 \sum_{N\ge1}S_N^{(0)}t^{N-1}=\frac1{(1-t)D(t)},\qquad
 \sum_{N\ge1}S_N^{(1)}t^{N-1}
    =\frac{t}{D(t)^2}
    =\sum_{j\ge0}(-1)^j(j+1)(t+2t^2+t^3)t^{3j}.
\]
Since $1/D(t)=(1+t)/(1+t^3)$ its coefficients repeat
$1,1,0,-1,-1,0$. Taking their partial sums, and using
$j=2q-1,2q-1,2q+1$ in the second series for $N=6q,6q+1,6q+5$,
respectively, yields
\[
\begin{array}{c|ccc}
 N&6q&6q+1&6q+5\\ \hline
 S_N^{(0)}&0&1&0\\
 S_N^{(1)}&-4q&-2q&-(2q+2)
\end{array}
\]
(the middle entry is zero also for $q=0$). Thus the limits of the
left side of \eqref{eq:coneMatchIV} in classes $0,1,5$ are
$0,a+b/3,-b/3$, respectively.

\smallskip\noindent\emph{The unit sum on the right.}
Define $b_2(z)=z^{-2}$ on $\Zp^\times$ and $b_2(z)=0$ elsewhere
on $\Zp$. Put
\[
 \mathcal I(z)=\lim_{a'\to\infty}p^{-a'}
       \sum_{j=0}^{p^{a'}-1}b_2(j+z),\qquad
 F(z)=\frac{\mathcal I(0)-\mathcal I(z)}2 .
\]
For completeness, on each residue class of $z$ write $j=pi+u$,
$0\le u<p$. If $z+u$ is a unit, the expansion of
$(z+u+pi)^{-2}$ in $i$ has coefficient of degree $d$ of valuation
at least $d$. Otherwise the whole term is zero. The averages of
$i^d$ over $0\le i<p^{a'-1}$ converge to $B_d$ and have valuations
at least $-1$ uniformly in $a',d$, by the Stirling expansion above:
the average of $\binom{i}{j'}$ over a range of length $L$ is
$\binom{L-1}{j'}/(j'+1)$. Thus the series of averages converges
uniformly in $z$, proving continuity and $\mathcal I(0)=I_2$. The same
argument gives the same limit if the averaging length is
$d' p^{a'}$ for a fixed positive integer $d'$ prime to $p$.

Telescoping gives $\mathcal I(z+1)-\mathcal I(z)=b_2'(z)$, since the difference
of averages is $(b_2(z+p^{a'})-b_2(z))/p^{a'}$. Hence
\[
 F(z+1)-F(z)=
 \begin{cases}z^{-3}&z\in\Zp^\times,\\0&z\in p\Zp.\end{cases}
\]
As this difference is odd, $F(1-z)$ has the same forward
difference as $F(z)$, and $F(1)=F(0)=0$. Density of the
nonnegative integers gives $F(1-z)=F(z)$. For $d=2,3,6$,
summing the defining averages of $\mathcal I(j/d)$ over $0\le j<d$
and using $b_2(i+j/d)=d^2 b_2(di+j)$ gives
\[
 \sum_{j=0}^{d-1}\mathcal I(j/d)=d^3 I_2,\qquad
 \sum_{j=0}^{d-1}F(j/d)=\tfrac12(d-d^3)I_2 .
\]
For $d=2$ this gives $F(1/2)=-3I_2$, and for $d=3$,
$2F(1/3)=-12I_2$. At $d=6$ one obtains
$2F(1/6)+2F(1/3)+F(1/2)=-105I_2$, so $F(1/6)=-45I_2$.

The six residue classes for $c_n^*$ give
$c_n^*-1=-2\mathbf1_{2\mid n}-3\mathbf1_{3\mid n}
 +6\mathbf1_{6\mid n}$. Summing the difference formula for $F$
over the multiples of each divisor, for $M=pN$ we find
\[
 Y(M)=-\tfrac14 F(\lceil M/2\rceil)
      -\tfrac19 F(\lceil M/3\rceil)
      +\tfrac1{36}F(\lceil M/6\rceil).
\]
For $N\equiv0\bmod6$ the three arguments tend to zero, so
\eqref{eq:coneMatchIV} gives $c_4=0$. For $N\equiv\pm1\bmod6$
also $M\equiv\pm1\bmod6$, and $\lceil M/d\rceil$ tends to
$1/d$ or $1-1/d$. By reflection either choice gives the same
limit. Consequently $Y(M)$ tends to
$(3/4+6/9-45/36)I_2=I_2/6$. Such limiting sequences exist in
all three classes, for example $N=6p^{2j},p^{2j},5p^{2j}$.
Now \eqref{eq:coneMatchIV} gives
\[
 a+b/3=-b/3=p^3 I_2/2,\qquad
 a=p^3 I_2,\qquad b=-3p^3 I_2/2 .
\]
This proves the asserted representative. In particular, if one
retains the six tests $1,k,\ell,k\ell,\ell^2,k\ell^2$ modulo
ordinary differences at zero, then the same representative gives
the row
\[
 p^3 I_2(0,0,0,-1,1,-3/2).
\]
Indeed
$\mathfrak S(1)$ gives $k^2\equiv k\ell-\ell^2$,
$\mathfrak D_1(1)$ gives
$k^2\ell\equiv-k\ell+\ell^2-k\ell^2$, and the last
degree-four identity above gives $3k^3\ell\equiv k\ell^2$.
By \eqref{eq:rhocubic-new} its reduced row is zero, since
$-1/3+(-3/2)(-2/9)=0$. The correction polynomial
$\mathcal P$ has zero reduced row at $y=0$ by the identity
after \eqref{eq:rhombusCubicIV}, $\rho_0(D_1|_{y=0})=0$ and the
$\mathfrak Q\ell$ reduction. Thus the construction of $J$ gives
$p^4J(0)=0$ as well.
\end{proof}

\subsection{The normalized transition}
For $n\ge1$ put
\[
 \mathcal B(n)=(u(n),K(n)/n,L(n)/n,C(n)/n^3)^{\mathsf t},
 \qquad \Lambda(y)=\operatorname{diag}(1,y,y,y^3).
\]
Thus $V(n)=\Lambda(n)\mathcal B(n)$ and $\mathcal B(n)\in\Zp^4$. For the middle entries use
$k\binom nk=n\binom{n-1}{k-1}$ and its analogue for $\ell$.
For the fourth entry write $J_{21}=\mathcal M(k^2\ell)$. The same
identity shows $J_{21}(n)/n^3\in\mathbb Z$, and $\mathfrak Qk$ gives
\begin{equation}\label{eq:jc-new}
 (1-3n)C(n)=-3J_{21}(n)+5n^2 K(n)-3n^3 u(n).
\end{equation}
Indeed $3J_{21}=3n\mathcal M(k^2)-n^2 K-C$ and
$\mathcal M(k^2)=C+2nK-n^2u$. If $p\mid n$, $1-3n$
is a unit, and if $p\nmid n$ there is nothing to divide out.

\begin{lemma}\label{lem:bg-new}
There exists an integral restricted matrix $G(y)$ such that
$\mathcal B(pn)=G(n)\mathcal B(n)$ and its reduction modulo $p$ is the constant matrix
\[
 \begin{pmatrix}I_3&0\\ (-b,\,4b/3,\,0)&1-2b/3\end{pmatrix},
 \qquad b=\tfrac32(1-\chi),\quad \chi=\left(\frac{-3}p\right).
\]
The first three rows of $G(0)$ are the corresponding identity rows.
There is an integral restricted row $R(y)$ with $R(0)e_3=0$ and
\begin{equation}\label{eq:defect-four}
 u(pn)-u(n)=(pn)^3\big(c_pu(n)+pR(n)\mathcal B(n)\big).
\end{equation}
\end{lemma}
\begin{proof}
Use the rhombus reduction for all four rows.
To pass to normalized inputs multiply reduced rows by $\Lambda(y)$.
In the $K,L$ rows the central tests are $pk,p\ell$ and the
difference of the central weight from $1$ starts in degree three,
since the factorial forms are balanced and $\log\mathcal U_p$ is odd.
Every noncentral weight starts in degree at least two. By
Lemmas~\ref{lem:tailIV} and~\ref{lem:rho-new}, after subtracting the
central tests the rows with normalized inputs belong to
$p^2y^2\mathcal T_p^{1\times4}$. Division by $py$ is therefore
integral and the two resulting rows are their identity rows modulo $py$.
The central and off-central estimates hold before division because
$\mathfrak D_i$ and $\mathfrak Q$ preserve the order-two ideal
under the elimination of Lemma~\ref{lem:rho-new}.
The first row agrees with the identity modulo $p$ and has value
$e_0^{\mathsf t}$ at $y=0$ by Proposition~\ref{prop:integralliftIV}
and the central term. More precisely, the coefficient of the
constant test in the first reduced row, evaluated at $y=0$, is
$E(0,0,0)=1$ because no positive-degree term reduces to a
constant at zero. The three other input columns acquire factors
$y,y,y^3$ respectively. We can now treat the first three entries of
$\mathcal B(mp^j)$ before constructing the normalized fourth row.
For the first entry the increment belongs to $p^{3(j+1)}\Zp$ by
\cite[Corollary~1.4]{Gorodetsky2019}. For the next two entries the
row estimate gives increments in $mp^{j+1}\Zp$ since the
\emph{values} of all four normalized entries are integral by
\eqref{eq:jc-new}. These increments tend to zero, so the three
entries converge in the complete non-Archimedean field. Their
reductions are unchanged. At $m=1,2,3$ direct summation gives the rows
\[
 (3,3,2),\quad(27,23,16),\quad(309,255,182)
\]
with determinant $-36$, a unit. Their limiting triples consequently
span $\mathbb Q_p^3$.

We use this consequence twice. If a restricted row $Z$ satisfies
$Z(n)V(n)\in n^3\Zp$ for every positive $n$, the row
$Z(y)\Lambda(y)$ is divisible by $y^3$. Indeed any nonzero
lowest coefficient of degree $d<3$ has fourth entry zero. Evaluate
at $n=mp^j$, divide by $n^d$ and let $j$ tend to infinity.
Indeed, writing $Z(y)\Lambda(y)=\sum_{i\ge d}z_i y^i$,
we have
\[
 n^{-d} Z(n)V(n)=
 z_d\mathcal B(n)+
 n\left(\sum_{i>d}z_i n^{i-d-1}\right)\mathcal B(n).
\]
The left hand side tends to zero since $3-d>0$. The last product
also tends to zero since the row in parentheses is bounded in norm
by $\sup_i\|z_i\|$ and the column is integral. The fourth entry of
$z_d$ vanishes, so the three limiting triples force $z_d=0$.
This contradicts minimality of $d$.
For the row $J$ in Proposition~\ref{prop:integralliftIV}
the same argument works with $n^3p^{-1}\Zp$ by the established
three-power congruence \cite[Corollary~1.4]{Gorodetsky2019}.
Explicitly, at $n=mp^j$ with $p\nmid m$ both
$u(pn)-u(n)$ and $p^3c_p n^3u(n)$ belong to $p^{3(j+1)}\Zp$.
Since their difference equals $p^4J(n)V(n)$, division by
$p^4 n^d$ gives valuation at least $(3-d)j-1$, which still tends
to infinity for $d<3$.
Take $R(y)=y^{-3}J(y)\Lambda(y)$. Its fourth entry at zero is
$J(0)e_3=0$ by Theorem~\ref{thm:constantrowIV}.
This proves \eqref{eq:defect-four}.

It remains to examine the $C$ row. Before reduction its test
for a digit $(t,v)$ is $(p(y-k)-t)^2$. For the central digit we get
$p^2(y-k)^2$ modulo $p^4$. For $(t,0)$ with $1\le t<p$ the test times
the weight equals, modulo $p^4$,
\[
 p^2(y-k)^2\big(1+p(\ell-y)H_t\big).
\]
In fact the squared binomial quotient times the test contributes
$p^2(y-k)^2\prod_{i=1}^t(1-p(y-k)/i)^2/(1+pk/i)^2$ up to the
complete block factor. The linear coefficient of the product in
$p$ is $-2yH_t$. The other shifted binomials contribute
$(\ell+y)H_t$. Since $\sum_{t=1}^{p-1} H_t=pH_{p-1}-(p-1)$,
the sum including the central digit gives
$p^3(y-k)^2(1+\ell-y)$ modulo $p^4$. Shifts $(0,v)$ give zero
at this precision because of the test.

For both residues $r,s$ positive, the residue multiplier in
Proposition~\ref{prop:integralliftIV} is now multiplied by $r^2$.
For $s\le r$ its value becomes $(-1)^{s-1}\binom rs/s$,
and the other range still gives zero. Sum this multiplier in the low
and high triangles $r+s<p$ and $r+s\ge p$, respectively.
The combined sum is $\sum_{r=1}^{p-1}H_r\equiv1\pmod p$ by
integrating $(1-(1-x)^r)/x$ from zero to one. The low sum is
\[
 \sum_{s=1}^{(p-1)/2}\frac{(-1)^{s-1}}s\binom{p-s}{s+1}
 \equiv\sum_{s=1}^{(p-1)/2}\frac1{s+1}\binom{2s}s
 \equiv\frac{1+3\chi}2-1\pmod p .
\]
For the last equality use
$\binom{2s}s\equiv(-4)^s\binom{(p-1)/2}s$ and integrate
$(1-4x)^{(p-1)/2}$ over $[0,1]$ including the term $s=0$.
The result is $(1-(-3)^{(p+1)/2})/(2(p+1))$.
The high sum is thus $b$ modulo $p$. The central and horizontal
terms after division by $p^3$ contribute $(y-k)^2(1+\ell-y)$.
The low and high triangular terms add
$(1-b)(y-k)^2(y-\ell)$ and $bk(k-\ell)(y-\ell)$ respectively,
by the two cancellations in Proposition~\ref{prop:integralliftIV}.
These computations concern the degree-at-most-three truncation:
the same four-point grids used there determine the polynomial
coefficientwise, and degrees above three are discarded only
modulo $p^4$. Thus the row before reduction is congruent to
\[
 p^3\left((y-k)^2+
 b (y-\ell)\big(k(k-\ell)-(y-k)^2\big)\right)\pmod{p^4}.
\]
All computations hold after reduction by the degree-three
unit bound and Lemma~\ref{lem:tailIV}. In particular this row
is divisible by $p^3$ after reduction. Apply the preceding spanning
argument to the quotient, which evaluates to $C(pn)/p^3\in n^3\Zp$.
Division by $y^3$ gives the fourth normalized row.
To compute its residue, the reduction rules at degrees at most
three give the row identity
\[
 \rho\big((y-\ell)(2yk-y^2-k\ell)\big)\Lambda(y)
       =y^3(-1,4/3,0,-2/3).
\]
For instance expand the test as
$2y^2k-y^3-3yk\ell+y^2\ell+k\ell^2$, replace
$3k\ell^2$ by $2yk-(y^2+2y)\ell-(2-3y)k\ell+2\ell^2$,
then use $\mathfrak S(1)$ and $k\ell=yk-y^2/3$ under reduction.
In detail the rule for $\ell^2$ becomes
\[
 \ell^2\rightsquigarrow
 -C+2y^2k+(y-y^2)\ell-y^3-y^2/3.
\]
Substitution in the cubic expression leaves
$-y^3+(4/3)y^2k-(2/3)C$, giving the row after multiplication by
$\Lambda(y)$. This determines the normalized reduction modulo $p$
because both the exact row and its displayed approximation,
after division by $p^3$ and multiplication by $\Lambda(y)$,
are divisible by $y^3$. Their difference belongs to
$p\mathcal T_p^{1\times4}\cap y^3\mathcal T_p^{1\times4}
=py^3\mathcal T_p^{1\times4}$ by coefficient comparison.
This proves the matrix formula. Its determinant modulo $p$
is $1-2b/3=\chi$.
\end{proof}

\subsection{Convergence on the two parity classes}
\begin{lemma}\label{lem:block-parity}
For each fixed $m\ge1$, $\mathcal B(mp^j)$ converges on the even and
on the odd subsequence. Moreover $G(0)^2=I_4$.
\end{lemma}
\begin{proof}
By \eqref{eq:jc-new} and the first three rows of Lemma~\ref{lem:bg-new}
it suffices to establish the two limits for
\[
 \frac{J_{21}(n)}{n^3}=
 \sum_{1\le k,\ell\le n}
 \binom{n-1}{k-1}^2\binom{n-1}{\ell-1}
 \binom k\ell\binom{k+\ell}n .
\]
Fix a precision $p^a$ with $a\ge1$. Write $n=MB$ with
$M=mp^a$ and $B=p^{j-a}$ for $j\ge a$.
For $1\le x\le n$, set $q_x=\lfloor(x-1)/B\rfloor$. Then
\begin{equation}\label{eq:block-chunks}
 \binom{n-1}{x-1}
 \equiv (-1)^{x-1-q_x}\binom{M-1}{q_x},\qquad
 \binom zn\equiv\binom{\lfloor z/B\rfloor}M
                 \pmod{p^a}\quad(z\ge0).
\end{equation}
For the first congruence use the product of $1-n/i$ for
$1\le i<x$, including the sign. Factors with $B\nmid i$
are $1\bmod p^a$ and the others give a signed integer.
For the second, write $z=hB+w$ with $0\le w<B$.
If $h<M$ both sides vanish. Otherwise
$\binom{hB+w}n/\binom{hB}n=\prod_{i=1}^w(1-n/(hB+i))^{-1}
\equiv1\bmod p^a$. Grouping multiples of $B$ in
$\prod_{i=1}^{hB-n}(1+n/i)$ gives the result, again keeping the
entire subproduct on the multiples intact.

For each of $k,\ell$ the condition $q_x=d$ is expressed by
$\mathbf1_{x\le(d+1)B}-\mathbf1_{x\le dB}$, and the condition
$\lfloor(k+\ell)/B\rfloor=f$ by
$\mathbf1_{k+\ell<(f+1)B}-\mathbf1_{k+\ell<fB}$.
The three floor indices range over finite sets independent of $j$,
since $n=MB$ with $M$ fixed. Squaring removes the sign belonging to
$k$ in \eqref{eq:block-chunks}, and the one for $\ell$ is
$(-1)^\ell(-1)^{1+q_\ell}$. Thus only the following sums need to stabilize
modulo $p^a$ on the two parity classes of the exponent of $B$:
\[
 \sum_{\substack{1\le k\le dB,\ 1\le\ell\le eB\\k+\ell<fB}}
                 (-1)^\ell\binom k\ell .
\]
Here $d,e\ge0$ and $f\ge1$ are fixed integers. The regions with
$\lfloor(k+\ell)/B\rfloor=0$ require no lower subtraction.
The signs apart from $(-1)^\ell$ are constant in each cell.
Adding the axes contributes $1+\min(dB,fB-1)$, which converges.
For $0\le k\le R=\max(0,\min(dB,(f-e)B-1))$, the rectangular
bound suffices, including $k=0$ even when $f\le e$.
That part of the sum is
\[
 1+(-1)^{eB}\binom{R}{eB+1}
\]
by $\sum_{\ell=0}^b(-1)^\ell\binom k\ell=(-1)^b\binom{k-1}b$
for $k\ge1$. If $R=dB$, use
$\binom{dB}{eB+1}=(d-e)B\binom{dB}{eB}/(eB+1)$ for $d\ge e$.
If $R=hB-1$ with $h\ge1$, use
$\binom{hB-1}{eB+1}=(hB-eB-1)(h-e)\binom{hB}{eB}/(h(eB+1))$
for $h\ge e$. Larger lower indices give zero.
The binomial coefficients $\binom{hB}{eB}$ converge as the
exponent increases. Deleting indices not divisible by $p$ from
$\prod_{i=1}^{(h-e)B}(1+eB/i)$ compares each term of the
sequence to its predecessor modulo $B$.
The signs are constant because $B$ is odd.

For $R<k\le dB$ only the diagonal bound remains.
With $D(t)=1-t+t^2$, that part equals
\[
 [t^{fB-1}]\frac{(t(1-t))^{R+1}-(t(1-t))^{dB+1}}{(1-t)D(t)}.
\]
Indeed the row generating series is $(t(1-t))^k$ before partial
summation. Both exponents have the form $hB+\delta$ with
$\delta=0$ or $1$ for all sufficiently large $B$.
Absorb $(t(1-t))^\delta$ into the fixed rational function
$1/((1-t)D(t))$. Its resulting coefficients are periodic with
period six from index zero since the denominator divides $1-t^6$
and the numerator after conversion has degree less than six.
For $B$ divisible by $p^a$ write $B'=B/p^a$.
Only terms with index $i=bB'$ in $(1-t)^{hB}$ matter modulo
$p^a$. For $i>0$ use
$\binom{hB}i=(hB/i)\binom{hB-1}{i-1}$.
The remaining finitely many terms have $0\le b\le hp^a$,
coefficient $(-1)^b\binom{hB} {bB'}$ converging by the same product
argument, and complementary index
$((f-h)p^a-b)B'-1$. This index either stays negative or has
constant residue modulo six on each parity class, since
$p^2\equiv1\bmod6$. This proves convergence at every precision.

Finally consider the columns $\mathcal B(mp^j)$ for $1\le m\le5$.
Their initial matrix, displayed transposed, is
\[
 \begin{pmatrix}
 3&3&2&0\\27&23&16&1\\309&255&182&6\\4059&3303&2376&54\\
 57753&46653&33702&588
 \end{pmatrix}.
\]
The first four rows have determinant $540$, and rows $1,2,3,5$
give determinant $2\bmod5$. Thus these columns span modulo every
$p\ge5$. By Lemma~\ref{lem:bg-new} every step acts modulo $p$ by
the same invertible constant on all columns. The limits along the
even subsequence therefore span as well. Taking two successive
steps and letting $j$ tend to infinity along this subsequence proves
that $G(0)^2$ fixes a spanning family.
\end{proof}

\begin{proposition}[Integral interpolation]\label{prop:zintegral}
Put $D=G(0)$. There exists $P\in{\rm GL}_4(\mathcal T_p)$ with
$P(0)=I$, $P(y)\equiv I\bmod p$ and
\[
 \mathcal B(mp^j)=P(mp^j)^{-1}D^jP(m)\mathcal B(m),\qquad m\ge1,\quad j\ge0.
\]
\end{proposition}
\begin{proof}
Set $P_0=I$, $P_j(y)=D^{-j}G(p^{j-1}y)\cdots G(y)$ for $j\ge1$.
Since $G(y)\equiv D\bmod p$ coefficientwise,
\[
 P_{j+1}-P_j=D^{-j-1}(G(p^j y)-D)D^jP_j
 \in p^{j+1}yM_4(\mathcal T_p).
\]
The limit $P$ has the stated properties, including invertibility
by the geometric series. Passing to the limit in
$P_j(py)G(y)=D P_{j+1}(y)$ and iterating gives the formula.
\end{proof}

\begin{corollary}\label{cor:zetasecondIV}\label{cor:allparityIV}
For every $p\ge5$, multiplier $m\ge1$ and heights $r,s\ge1$,
\[
 H_{A_\zeta,p,r}(m)\equiv c_p m^3u(m)\pmod p,\qquad
 H_{A_\zeta,p,r}(m)\equiv H_{A_\zeta,p,s}(m)
          \pmod{p^{\min(r,s)}} .
\]
\end{corollary}
\begin{proof}
For $h=0,1$ put
\[
 K_h(z;m)=m^3 R(mz)P(mz)^{-1}D^h P(m)\mathcal B(m),\qquad
 h_r=(r-1)\bmod2 .
\]
These series are integral and restricted, and $K_0(0;m)=K_1(0;m)$
since $D$ fixes the first three rows and $R(0)e_3=0$.
By \eqref{eq:defect-four},
\[
 H_{A_\zeta,p,r}(m)=c_p m^3u(mp^{r-1})+pK_{h_r}(p^{r-1};m).
\]
Write $K_h(z;m)=\sum_{i\ge0}\kappa_{h,i}(m)z^i$.
Its constant coefficient is the same for the two parities
because $R(0)(D-I)=0$ and $P(0)=I$. Hence
\[
 pK_{h_r}(p^{r-1};m)-pK_0(0;m)
  =p^r\sum_{i\ge1}\kappa_{h_r,i}(m)p^{(r-1)(i-1)}\in p^r\Zp .
\]
At $r=1$ this sum converges by restrictedness, so the argument
also covers the first height.
When $s>r$, summing the three-power congruence gives
$u(mp^{s-1})-u(mp^{r-1})\in p^{3r}\Zp$.
These facts imply both statements and complete the proof of
Theorem~\ref{thm:uniformIV}.
\end{proof}

\subsection{Transfer in the multiplier and exact precision at five}
\label{sec:sharpfive}
Here $u(m)=A_\zeta(m)$ and $\mathcal H_r(m)=H_{A_\zeta,p,r}(m)$.
For $1\le r<s$ define the next quotient
\[
 E_{r,s}(m)=p^{-r}\bigl(\mathcal H_r(m)-\mathcal H_s(m)\bigr)\in\Zp .
\]
We first control its dependence on the multiplier. The argument
works even at digits where $u$ is not a unit.

\begin{proposition}\label{prop:nextdigit}
Let $p\ge5$ be prime. For $T=\mathcal H_r$ or $E_{r,s}$ and nonnegative
integers $m,n,t$, one has
\begin{align}
 u(n)T(m)&\equiv u(m)T(n)\pmod{p^b}
       &&(m\equiv n\bmod p^b,\ b\ge1),\label{eq:wedge-digit}\\
 T(a+pt)&\equiv u(t)T(a)\pmod p
       &&(0\le a<p).\label{eq:plain-digit}
\end{align}
Modulo $p$, $E_{1,s}$ is independent of $s>1$. For $s>r\ge2$,
$E_{r,s}$ modulo $p$ depends on the heights only through the
parity of $r$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:shift-alpha} we have $V(a+pt)=M_a(t)V(t)$ and
\begin{equation}\label{eq:digit-M}
 M_a(x)\equiv V(a)e_0^{\mathsf t}\pmod p,\qquad
 M_a(x)-M_a(y)\in p(x-y)M_4(\Zp)\quad(x,y\in\Zp).
\end{equation}
Indeed every nonconstant coefficient is divisible by $p$, and
$x^d-y^d$ is divisible by $x-y$. In particular
$V(a+pt)\equiv V(a)u(t)\pmod p$.

If $m\equiv n\bmod p^b$, all two-row minors of $(V(m),V(n))$
belong to $p^b\Zp$. For $b=0$ this just asserts integrality.
For the induction write $m=a+px$, $n=a+py$ with
$x\equiv y\bmod p^{b-1}$. Modulo $p^b$ we may use the same
matrix $M_a(x)$ on both columns by \eqref{eq:digit-M}. Each
resulting minor is a sum of products of a two-row, two-column
minor of $M_a(x)$ and the corresponding minor of $(V(x),V(y))$.
The first factor vanishes modulo $p$ by the rank bound in
\eqref{eq:digit-M}, and the second vanishes modulo $p^{b-1}$
by induction. Taking one row to be row zero gives
\begin{equation}\label{eq:projective-V}
 u(n)V(m)-u(m)V(n)\in p^b\Zp^4 .
\end{equation}

We explain why dividing by the powers in the definition of $E_{r,s}$
preserves this precision. Write $h_j=(j-1)\bmod2$. In the following
argument the second variable of $K_h(z;m)$ records the multiplier.
Use the matrix $P$ of Proposition~\ref{prop:zintegral} and
form the integral restricted rows
\begin{align*}
 \mathcal K_h(z,y)&=R(yz)P(yz)^{-1}D^hP(y)
             \operatorname{diag}(y^3,y^2,y^2,1),\\
 \mathcal L_h(z,y)&=\big(\mathcal K_h(z,y)-\mathcal K_h(0,y)\big)/z .
\end{align*}
These are integral in both variables since the second operation
only shifts positive degrees down by one. By construction,
\[
 K_h(z;m)=\mathcal K_h(z,m)V(m),\qquad
 L_h(z;m):=\frac{K_h(z;m)-K_h(0;m)}z
            =\mathcal L_h(z,m)V(m).
\]
At $m=0$ both products vanish since $V(0)=e_0$.
The identity $K_0(0;m)=K_1(0;m)$ now yields
\begin{align}
 \mathcal H_r(m)&=c_p m^3 u(mp^{r-1})+pK_{h_r}(p^{r-1};m),\notag\\
 E_{r,s}(m)&=-c_p m^3\sum_{j=r}^{s-1}p^{3j-r}\mathcal H_j(m)
             +L_{h_r}(p^{r-1};m)
             -p^{s-r}L_{h_s}(p^{s-1};m).\label{eq:E-integral}
\end{align}
Indeed the first term in the second line comes from expanding
$u(mp^{s-1})-u(mp^{r-1})$ as a sum of successive differences.
By iterating $M_0$, $u(mp^{r-1})$ is an integral restricted
row evaluated at $m$ times $V(m)$. Hence each $T$ in the statement
is of the form $W(m)V(m)$ with an integral restricted row $W$.
Since $W(m)-W(n)$ is divisible by $m-n$, \eqref{eq:projective-V}
gives \eqref{eq:wedge-digit}, and the congruence for $V(a+pt)$
gives \eqref{eq:plain-digit}. Finally $3j-r\ge2r$ and $s-r\ge1$.
Only $L_{h_r}(p^{r-1};m)$ survives modulo $p$ in
\eqref{eq:E-integral}. Its argument reduces to $1$ at $r=1$ and
to $0$ thereafter.
\end{proof}

\begin{theorem}\label{thm:sharpfive}
Let $p=5$. For every $s\ge2$ there is a unique
$\alpha_s\in1+5\mathbb Z_5$ such that the following formula holds
simultaneously for every $m\ge1$ and $1\le r<s$, with $t=v_5(m)$.
\[
 v_5\bigl(\mathcal H_r(m)-\mathcal H_s(m)\bigr)=
 \begin{cases}
 r+4t,&r+t\ge2,\\
 1+v_5(m-\alpha_s),&r=1,\ t=0 .
 \end{cases}
\]
One has $\alpha_2\equiv16\bmod25$ and $\alpha_s\equiv21\bmod25$
for $s\ge3$. For $2\le s<s'$ one has
$v_5(\alpha_s-\alpha_{s'})=s-1$. In particular the comparison
modulus of Corollary~\ref{cor:allparityIV} is best possible
uniformly in $m$ at every pair of distinct heights for $p=5$.
\end{theorem}
\begin{proof}
\emph{The first residues.}
The five initial values of $u$ modulo five are $1,3,2,4,4$.
The first coordinate of \eqref{eq:digit-M} gives
$u(a+5x)\equiv u(a)u(x)\bmod5$, so induction on the number of
digits proves that $u(m)$ is always a unit. The first table gives
$\mathcal H_1,\mathcal H_2$ modulo $125$, $\mathcal H_3,\mathcal H_4$ modulo $625$ and the indicated
$E$'s modulo $5$.
\[
\begin{array}{c|rrrr|rrr}
m&\mathcal H_1&\mathcal H_2&\mathcal H_3&\mathcal H_4&E_{1,2}&E_{2,3}&E_{3,4}\\ \hline
1&87&37&562&437&0&4&1\\
2&9&14&214&464&4&2&3\\
3&92&122&297&47&4&3&2\\
4&124&104&329&454&4&1&4
\end{array}
\]
For instance $(37-562)/25=-21\equiv4\bmod5$ and
$(562-437)/125=1$. By Proposition~\ref{prop:nextdigit} the last
two columns cover all $r\ge2$ on units, and the third from last
covers $r=1$ on units outside $1+5\mathbb Z_5$. For $m=5^t m_0$
with $5\nmid m_0$, the definition gives
$\mathcal H_r(m)=5^{3t}\mathcal H_{r+t}(m_0)$. Subtracting the corresponding
identity for $s$ gives $3t+(r+t)=r+4t$ whenever $r+t\ge2$.

\emph{The exceptional digit.}
Define the two functions on nonnegative integers by
\[
 X(m)=V(m)/u(m),\qquad Y_s(m)=E_{1,s}(m)/u(m).
\]
They extend uniquely to $1$-Lipschitz
functions on $\mathbb Z_5$ by \eqref{eq:projective-V} and
\eqref{eq:wedge-digit}. Here $1$-Lipschitz means that congruence
of inputs modulo $5^b$ implies congruence of outputs modulo $5^b$
for every $b$. We extend the ratios only. By \eqref{eq:E-integral}
there is an integral restricted row $\mathcal W_s$ with $Y_s=\mathcal W_s X$.
Denote the local columns $P,Q,S$ of \eqref{eq:shift-alpha}
by $P_*,Q_*,S_*$ to distinguish the first one from the
interpolating matrix. Since $X_0=1$, the column
$U(x)=M_1(x)X(x)$ satisfies
\[
 U(x)=V(1)+5\big(xP_*+Q_*X_1(x)+S_*X_2(x)\big)+25U_*(x)
\]
with $U_*$ integral and $1$-Lipschitz. Its first coordinate
$U_0(x)$ is $3$ modulo five. At nonnegative integers, then by
continuity everywhere, $X(1+5x)=U(x)/U_0(x)$.

For clarity, $\mathcal W_s(1+5x)=\mathcal W_s(1)+5x\mathcal W_s'(1)+25\mathcal W_{s,*}(x)$ with
integral restricted remainder by the binomial theorem. The constant
$\mathcal W_s(1)V(1)=E_{1,s}(1)$ is divisible by five by the first table.
Furthermore $U_0=3+5d(x)$ with $d$ integral and $1$-Lipschitz, so
$U_0^{-1}=1/3-5d/(3U_0)$ has a remainder with the same property
after division by five. Multiplying out $\mathcal W_s(1+5x)U(x)/(5U_0(x))$
therefore gives
\begin{equation}\label{eq:Ylinear}
 Z_s(x):=\frac{Y_s(1+5x)}5
 =b_s+d_s x+f_s X_1(x)+g_s X_2(x)+5\rho_s(x),
\end{equation}
where $\rho_s$ is integral and $1$-Lipschitz. More explicitly, the
four coefficients may be taken to be
\[
 \frac{\mathcal W_s(1)V(1)}{15},\quad
 \frac{\mathcal W_s'(1)V(1)+\mathcal W_s(1)P_*}{3},\quad
 \frac{\mathcal W_s(1)Q_*}{3},\quad
 \frac{\mathcal W_s(1)S_*}{3}.
\]
Products of integral $1$-Lipschitz functions retain this property,
as do reciprocals of those with unit values by subtraction of
fractions. This accounts for all discarded products in the expansion.

In the next table the middle three columns are $\mathcal H_j(1+5x)$
modulo $125$. All other entries are reduced modulo five.
\[
\begin{array}{c|rrr|rrr|rr}
 x&u(x)&X_1(x)&X_2(x)&\mathcal H_1&\mathcal H_2&\mathcal H_3&Z_2&Z_3\\ \hline
 0&1&0&0&87&37&62&4&2\\
 1&3&1&4&86&111&61&1&4\\
 2&2&3&1&124&49&99&3&1\\
 3&4&0&4&108&108&83&0&3\\
 4&4&3&1&8&33&8&2&0
\end{array}
\]
Here are exact reproduction steps for both tables. Starting at
$u(0)=1,u(1)=3$, for $n=1,\ldots,2624$ compute
\[
 u(n+1)=\frac{(2n+1)(9n^2+9n+3)u(n)+27n^3u(n-1)}{(n+1)^3}
\]
in integers by \eqref{z:eq:zeta-rec}. For each required $(m,j)$
subtract the entries at $5^jm$ and $5^{j-1}m$ and divide exactly
by $5^{3j}$ before reducing. The largest index is
$\max(4\cdot5^4,21\cdot5^3)=2625$. For $X_1,X_2$ multiply the
summand of \eqref{z:eq:zeta-sum} by $j,i$, respectively, sum and
divide by $u(x)$ modulo five. For $Z_s$ use
$(\mathcal H_1-\mathcal H_s)/25$ times the inverse of $3u(x)$ modulo five. For
example at $x=1$, $(86-111)/25=-1$ and $3u(1)\equiv4$, giving
$Z_2(1)\equiv1$. By Corollary~\ref{cor:allparityIV},
$\mathcal H_s-\mathcal H_3$ is zero modulo $125$ for $s\ge3$, so $Z_s\equiv Z_3$
modulo five.

The determinant of the first four rows of $(1,x,X_1,X_2)$ using
the displayed representatives is $-29$, a unit. Thus the last
columns uniquely determine all four coefficients of
\eqref{eq:Ylinear} modulo five. They are $(4,2,0,0)$ for $s=2$
and $(2,2,0,0)$ for $s\ge3$. In particular
\[
 Z_s(x)=b_s+2x+5\widetilde\rho_s(x)
\]
for another integral $1$-Lipschitz function. Subtracting at two
arguments shows $v_5(Z_s(x)-Z_s(y))=v_5(x-y)$ for $x\ne y$:
the remainder has valuation at least $1+v_5(x-y)$. This map
induces an injection, hence a bijection, on each finite ring
$\mathbb Z/5^b\mathbb Z$. Its unique roots at successive precisions
are compatible and determine a unique zero $x_s\in\mathbb Z_5$.
The first digits are $x_2\equiv3$ and $x_s\equiv4$ for $s\ge3$.
With $\alpha_s=1+5x_s$ we obtain
\[
 v_5(Y_s(1+5x))=1+v_5(x-x_s)=v_5(1+5x-\alpha_s).
\]
Multiplication by $5u(m)$ proves the valuation law on this disc.
On the other unit discs both $Y_s$ and $m-\alpha_s$ are units.
The isometry also proves uniqueness from the values at positive
integers, which are dense in the disc.

Finally, for $2\le s<s'$ and integer $m\equiv1\bmod5$,
$Y_{s'}(m)-Y_s(m)=(\mathcal H_s(m)-\mathcal H_{s'}(m))/(5u(m))$ has valuation
$s-1$ by the first case. This valuation persists on the whole
disc by continuity, since $5^{s-1}\mathbb Z_5^\times$ is closed.
At $m=\alpha_s$ it gives $v_5(\alpha_s-\alpha_{s'})=s-1$.
The choice $m=2$ gives exact valuation $r$ for every $r<s$.
\end{proof}

\begin{corollary}\label{cor:five-classes}
For $s\ge2$ and $b\ge1$, among positive integers $m$ prime to five,
$v_5(\mathcal H_1(m)-\mathcal H_s(m))\ge1+b$ holds on exactly one class modulo $5^b$.
Its relative natural density is $1/(4\cdot5^{b-1})$. None of the
$\alpha_s$ is a positive integer.
\end{corollary}
\begin{proof}
The theorem gives precisely $m\equiv\alpha_s\bmod5^b$, one of
$4\cdot5^{b-1}$ unit classes. For the last claim, positivity of the
binomial sum and the recurrence give $u(n+1)\ge3u(n)$ since
$(2n+1)(9n^2+9n+3)-3(n+1)^3=15n^3+18n^2+6n$.
For $j\ge1$ and $m\ge1$, put $n=5^j m$. Iteration gives
$u(5n)\ge 3^{4n} u(n)$, where $n\ge5$ ensures
$3^{4n}-1>125$. Consequently, in the ordinary real order,
\begin{align*}
 5^{3j+3}\mathcal H_{j+1}(m)
 &=u(5n)-u(n)\\
 &\ge(3^{4n}-1)u(n)>125u(n)\\
 &>125\big(u(n)-u(n/5)\big)=5^{3j+3}\mathcal H_j(m).
\end{align*}
In particular $\mathcal H_s(m)>\mathcal H_1(m)$ for every $s\ge2$.
If $\alpha_s=m$ were a positive integer it would be a unit, and
Theorem~\ref{thm:sharpfive} would give
$v_5(\mathcal H_s(m)-\mathcal H_1(m))=+\infty$. This forces equality
of these rational numbers, contradicting the strict inequality.
The order comparison concerns finite heights and need not persist
in a $5$-adic limit.
\end{proof}

\subsection{The fourth coefficient of the signed series}
\label{sec:signedfour}
For $p\ge5$ and $m\ge1$, use $P$ from
Proposition~\ref{prop:zintegral} and set
\[
 (\Phi_m(z),\Psi_m(z))=
 \left(e_0^{\mathsf t}P(mz)^{-1}\frac{I+\sigma D}{2}P(m)\mathcal B(m)
                     \right)_{\sigma=1,-1}.
\]
Since $D^2=I$ these integral restricted series satisfy
\[
 \Phi_m(z)=\sum_{a\ge0}\gamma_a^+(m)z^a,\qquad
 \Psi_m(z)=\sum_{a\ge0}\gamma_a^-(m)z^a,\qquad
 u(mp^j)=\Phi_m(p^j)+(-1)^j\Psi_m(p^j).
\]
For $p\equiv1\bmod6$, quadratic reciprocity gives
$\chi=(-3/p)=1$. Lemma~\ref{lem:bg-new} gives $D\equiv I\bmod p$,
so $D+I$ is invertible. Multiplying $(D-I)(D+I)=0$ by this inverse
shows that $D=I$. In particular $\Psi_m$ vanishes identically in
this case. For $p\equiv5\bmod6$ one has $\chi=-1$. The top three
rows of $D$ are the corresponding identity rows. Its lower right
entry therefore has square one and reduces to $-1$, so it equals
$-1$ exactly. The two projectors in the formula above then have
ranks three and one, respectively.

The comparison in Corollary~\ref{cor:allparityIV} extends
\cite[Observation~10.2]{BlancoZeta} to all primes $p\ge5$,
multipliers and heights. We can also prove the coefficient bound
proposed there and determine where the sign first appears at five.

\begin{corollary}\label{cor:signedfour}
For every $p\ge5$ and $m\ge1$, both $\gamma_a^\pm(m)$ belong to
$p^4\Zp$ for every $a\ge4$. At $p=5$, putting $t=v_5(m)$, we have
\[
 v_5(\gamma_4^-(m))=4+4t,\qquad
 v_5(\gamma_4^+(m))\ge5+4t .
\]
In particular $\Psi_m$ has order exactly four at zero for every
positive multiplier at this prime.
\end{corollary}
\begin{proof}
Suppress $m$ in the coefficients and put $q=p^3c_p m^3$.
Put $F_h(z)=z^3 K_h(z;m)$.
For $j\equiv h\bmod2$ the formula for $D_p(mp^j)$ gives at $z=p^j$
\[
 p^4 F_h(z)=\Phi_m(pz)-(1+qz^3)\Phi_m(z)
     -(-1)^h\bigl(\Psi_m(pz)+(1+qz^3)\Psi_m(z)\bigr).
\]
The minus sign comes from increasing $j$ by one. Each identity
holds as a series since its evaluation points accumulate at zero.
Taking half the sum and half the difference for $h=0,1$ shows that
\[
 (p^a-1)\gamma_a^+-q\gamma_{a-3}^+,\qquad
 -(p^a+1)\gamma_a^--q\gamma_{a-3}^-
 \quad\text{belong to }p^4\Zp\quad(a\ge4).
\]
In degrees below three the left hand side $p^4 F_h$
vanishes, so $(p^a-1)\gamma_a^+=0$ for $a=1,2$ and
$(p^a+1)\gamma_a^-=0$ for $a=0,1,2$. At degree three the
difference of the two left sides is also zero by
$K_0(0;m)=K_1(0;m)$, whence $\gamma_3^-=0$.
The sum gives $(p^3-1)\gamma_3^+\in p^3\Zp$ since
$q\in p^3\Zp$. Inductively the terms $q\gamma_{a-3}^\pm$
then belong to $p^6\Zp$ for $a\ge4$. As $p^a\pm1$ are units,
both coefficients of each such degree belong to $p^4\Zp$.

Subtracting at consecutive heights gives
\[
 \mathcal H_r(m)=\frac{p^3-1}{p^3}\gamma_3^+
 +\sum_{a\ge4}p^{(r-1)(a-3)-3}
 \bigl((p^a-1)\gamma_a^++(-1)^r(p^a+1)\gamma_a^-\bigr).
\]
In $E_{r,s}(m)$ the constant cancels. After division by $p^r$,
the terms of index $a\ge4$ from the two heights have valuations
at least $(r-1)(a-4)$ and $s-r+(s-1)(a-4)$, respectively. Hence
for $2\le r<s$,
\[
 E_{r,s}(m)\equiv-\gamma_4^+/p^4+(-1)^r\gamma_4^-/p^4\pmod p .
\]
At five the first table in the proof of Theorem~\ref{thm:sharpfive}
gives $E_{2,3}(a)\equiv-a^3$ and $E_{3,4}(a)\equiv a^3$ for
$1\le a\le4$. For $m=a+5x$ in these classes, \eqref{eq:plain-digit}
multiplies both residues by the unit $u(x)$. Adding and subtracting
the two congruences gives $\gamma_4^+/5^4\equiv0$ and
$\gamma_4^-/5^4\equiv-a^3u(x)\not\equiv0\bmod5$.
Finally write $m=5^t m_0$ with $5\nmid m_0$. Replacing $j$ by $j+t$
in the interpolation of $u(m_0 5^j)$ gives
\[
 \Phi_m(z)=\Phi_{m_0}(5^t z),\qquad
 \Psi_m(z)=(-1)^t\Psi_{m_0}(5^t z).
\]
Indeed the sum and difference of the two proposed series agree
with the original ones on the even and odd subsequences, respectively.
Comparing fourth coefficients adds $4t$ to each valuation.
\end{proof}

\subsection{Uniform precision and the limiting defect}\label{sec:limit}
The estimate improves with the valuation of the multiplier. This
also makes it possible to compare a finite height with the entire
limiting sequence.
\begin{theorem}\label{thm:limitIVA}
Let $L=A_\delta$ or $A_\zeta$, let $p\ge5$ be a prime and write
$m=p^t m_0\ge1$, $p\nmid m_0$. For every $1\le r<s$,
\begin{equation}\label{eq:levelGain}
 H_{L,p,r}(m)-H_{L,p,s}(m)\in p^{r+4t}\Zp.
\end{equation}
There is a limit $H_{L,p,\infty}(m)\in\Zp$, and
\eqref{eq:levelGain} holds also for $s=\infty$. Moreover,
\[
 H_{L,p,\infty}(p^t m_0)=p^{3t}H_{L,p,\infty}(m_0).
\]
Let $\gamma_{L,3}(m)$ denote $[z^3]\Phi_m(z)$ using the
unsigned interpolation following Theorem~\ref{th:delta-two} for
$\delta$ and the positive projector of Section~\ref{sec:signedfour}
for $\zeta$. Then
\[
 H_{L,p,\infty}(m)=(1-p^{-3})\gamma_{L,3}(m).
\]
For $\zeta$, writing $R_i$ for entry $i$ of $R$ in
Lemma~\ref{lem:bg-new} and
$\beta_i(m)=\lim_{j\to\infty}\mathcal B_i(mp^j)$ for $i=0,1,2$,
we also have
\begin{equation}\label{eq:reduced-limit}
 H_{A_\zeta,p,\infty}(m)=
 m^3\left(c_p\beta_0(m)+p\sum_{i=0}^2R_i(0)\beta_i(m)\right).
\end{equation}
\end{theorem}
\begin{proof}
Both indices in the numerator increase their effective height by $t$.
Keeping track of the normalization gives
\[
 H_{L,p,r}(m)=\frac{L(p^{r+t}m_0)-L(p^{r+t-1}m_0)}{p^{3r}}
             =p^{3t}H_{L,p,r+t}(m_0).
\]
At $m_0$ the proof after Theorem~\ref{th:delta-two} for $\delta$
and Corollary~\ref{cor:allparityIV} for $\zeta$ give the same
estimate at the two shifted heights. In detail
\begin{align*}
 H_{L,p,r}(m)-H_{L,p,s}(m)
 &=p^{3t}\left(H_{L,p,r+t}(m_0)-H_{L,p,s+t}(m_0)\right)\\
 &\in p^{3t}p^{\min(r+t,s+t)}\Zp
 =p^{r+4t}\Zp .
\end{align*}
The multiplication by $p^{3t}$ restores the original normalization.
The remaining factor $p^t$ in the gain comes from the earlier of
the two shifted heights.
As $r$ tends to infinity its right-hand ideal decreases to zero.
Completeness gives the limit, and closedness of $p^{r+4t}\Zp$
gives the claim for $s=\infty$. Passing to the limit in the
rescaling identity proves the asserted homogeneity.

\smallskip\noindent\emph{A second proof of the comparison for $\zeta$.}
For the comparison and \eqref{eq:reduced-limit} one can stop at
Lemma~\ref{lem:bg-new}, before the parity limit and matrix interpolation.
Put $n_r=mp^{r-1}$ and $q=r+t-1=v_p(n_r)$. For every $s>r$ the
increment bounds in the proof of that lemma give
\begin{align*}
 u(n_s)-u(n_r)&\in p^{3(q+1)}\Zp,\\
 \mathcal B_i(n_s)-\mathcal B_i(n_r)&\in p^{q+1}\Zp\quad(i=1,2).
\end{align*}
Indeed the first step from $n_j$ to $pn_j$ uses exponent
$3(j+t)$ for $u$, and the next two rows differ from identity
rows by multiples of $pn_j$. Summing over $r\le j<s$ keeps the
minimum exponent in each row. Now write
$R(y)=R(0)+yR_*(y)$ with $R_*$ restricted integral. From
\eqref{eq:defect-four} and $R_3(0)=0$,
\begin{align*}
 H_{A_\zeta,p,r}(m)
 &=m^3\left(c_pu(n_r)+p\sum_{i=0}^2 R_i(0)\mathcal B_i(n_r)\right)\\
 &\quad +pm^3 n_r R_*(n_r)\mathcal B(n_r).
\end{align*}
The last term has valuation at least $1+3t+q=r+4t$ by
integrality of the entire column. The corresponding term at $s$
has at least this valuation as well. The first line changes by a
multiple of $p^{3t+\min(3(q+1),q+2)}$, which is divisible by
$p^{r+4t}$. This gives \eqref{eq:levelGain} even if only the first
three coordinates are known to converge. Letting $r$ tend to
infinity proves \eqref{eq:reduced-limit}.

\smallskip\noindent\emph{The cubic formula for both branches.}
For $\delta$, the expansion following Theorem~\ref{th:delta-two}
has no signed series. For $\zeta$, the proof of
Corollary~\ref{cor:signedfour} gives
$\gamma_a^-=0$ for $0\le a\le3$. Both unsigned series have zero
linear and quadratic coefficients. Their constant terms cancel
and the cubic term contributes
\[
 \frac{\gamma_{L,3}(m)(p^{3r}-p^{3(r-1)})}{p^{3r}}
             =(1-p^{-3})\gamma_{L,3}(m).
\]
For $a\ge4$ either sign at either height has valuation at least
$4+(r-1)a-3r=r+(r-1)(a-4)\ge r$ after division, by the two
coefficient bounds just cited.
For each $r$ the tails converge by restrictedness, hence their sums
belong to $p^r\Zp$ and tend to zero with $r$.
\end{proof}

\begin{corollary}\label{cor:limitfive}
For $p=5$ and $L=A_\zeta$, write $\mathcal H_\infty(m)=H_{L,5,\infty}(m)$.
There is a unique $\alpha_\infty\in1+5\mathbb Z_5$ satisfying
$v_5(\alpha_s-\alpha_\infty)=s-1$ for every $s\ge2$.
It is $21$ modulo $25$. For $t=v_5(m)$ and $m\ge1$,
\[
 v_5(\mathcal H_r(m)-\mathcal H_\infty(m))=
 \begin{cases}
 r+4t,&r+t\ge2,\\
 1+v_5(m-\alpha_\infty),&r=1,\ t=0 .
 \end{cases}
\]
At height one, among positive integers prime to five, the relative
natural density at value $1$ is $3/4$ and at $1+b$ is $5^{-b}$ for
$b\ge1$. At each $r\ge2$, among all positive integers, the density at
$r+4t$ is $4/5^{t+1}$ for $t\ge0$.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:sharpfive} gives
$v_5(\alpha_s-\alpha_{s'})=s-1$ whenever $2\le s<s'$. Thus
$(\alpha_s)$ is Cauchy. For fixed $s$, the set of points at
valuation distance $s-1$ from $\alpha_s$ is closed, being the
difference of two clopen balls. The limit has exactly this distance
and reduces to $21$ modulo $25$ by the residue for $s\ge3$.
Two candidates would agree modulo $5^{s-1}$ for every $s$, proving
uniqueness.

When $r+t\ge2$, the valuations for finite $s>r$ all equal $r+4t$,
so the same closed-set argument applies. If $r=1$, $t=0$ and
$b=v_5(m-\alpha_\infty)<\infty$, then for $s-1>b$ the two terms
of $m-\alpha_s=(m-\alpha_\infty)+(\alpha_\infty-\alpha_s)$
have unequal valuations. This gives $v_5(m-\alpha_s)=b$ and
the stated formula. If $m=\alpha_\infty$, the valuation at finite
height $s$ equals $1+(s-1)=s$ and the limiting difference is zero.
We need no assumption about whether $\alpha_\infty$ is an integer.

Among units, the condition $v_5(m-\alpha_\infty)\ge b$, for
$b\ge1$, selects one of $4\cdot5^{b-1}$ classes. Subtracting the
tail at $b+1$ gives
\[
 \frac{1}{4\cdot5^{b-1}}-\frac{1}{4\cdot5^b}=5^{-b}.
\]
The complementary classes modulo five give $1-1/4=3/4$ at value one.
For $r\ge2$ the condition $v_5(m)=t$ has density
$5^{-t}-5^{-t-1}=4/5^{t+1}$, giving the last assertion.
\end{proof}

\subsection{Simultaneous increments of analytic functions}
The following argument uses only the precision of the increments.
It applies also to a family of integral vectors $x_r$ over $\Zp$ for
any prime, provided the two estimates in its hypothesis hold.
\begin{theorem}\label{th:chain}
Let $p$ be any prime, $d\ge1$ and $x_r=(x_{i,r})_{i=1}^d\in\Zp^d$
for $r\ge0$. Let $t_i$ be nonnegative integers, $t=\min_i t_i$ and
$h_{i,r}=p^{-3r}(x_{i,r}-x_{i,r-1})$ for $r\ge1$.
Suppose that there are elements $h_i\in\Zp$ with
\[
 v_p(h_{i,r})\ge3t_i,\qquad v_p(h_{i,r}-h_i)\ge r+4t_i .
\]
Then $x_*=\lim_r x_r$ exists. For a restricted integral power series
$F$ as in Theorem~\ref{intro:composite} write
$F(x_*+Y)=\sum_\nu b_\nu Y^\nu$ with $\nu\in\mathbb Z_{\ge0}^d$,
$|\nu|=\sum_i\nu_i$ and $Y^\nu=\prod_iY_i^{\nu_i}$. Put
\[
 E_r=\min_{|\nu|\ge2}
 \left(v_p(b_\nu)+3r(|\nu|-1)+3\sum_i t_i\nu_i\right),
 \quad D_r=\min_i\{r+4t_i+v_p((\partial_i F)(x_*))\}.
\]
Allow the value $+\infty$, with congruence to infinite precision
meaning equality. Then
\[
 v_p\left(\frac{F(x_r)-F(x_{r-1})}{p^{3r}}
      -\sum_i(\partial_iF)(x_*)h_i\right)\ge\min(E_r,D_r).
\]
In particular $E_r\ge3r+6t$. If every term of positive degree below
$k\ge2$ in the translated series vanishes, the lower bound is at least
$3r(k-1)+3kt$.
\end{theorem}
\begin{proof}
For $s\ge r$, summing the increments gives
$x_{i,s}-x_{i,r-1}=\sum_{j=r}^s p^{3j}h_{i,j}\in p^{3r+3t_i}\Zp$.
The tails tend uniformly to zero. Completeness and passage to the
limit give $v_p(x_{i,r-1}-x_{i,*})\ge3r+3t_i$, and replacing $r$ by
$r+1$ gains three. If $F(X)=\sum_\mu a_\mu X^\mu$, binomial expansion
of its finite truncations gives
\[
 b_\nu=\sum_{\mu_i\ge\nu_i\ (\forall i)}
 a_\mu\prod_i\binom{\mu_i}{\nu_i} x_{i,*}^{\mu_i-\nu_i}.
\]
The factors following $a_\mu$ are integral. Thus each sum converges
and $v_p(b_\nu)\ge\inf_{|\mu|\ge|\nu|}v_p(a_\mu)$ tends to infinity.
This justifies both evaluations and subtraction. The constant term
cancels and the linear part after division is
$\sum_i(\partial_iF)(x_*)h_{i,r}$. Replacing $h_{i,r}$ by $h_i$ costs
an error of valuation at least $D_r$. Each remaining monomial at
either endpoint before division has valuation at least
$v_p(b_\nu)+3r|\nu|+3\sum_i t_i\nu_i$. Division and the ultrametric
inequality prove the bound. For $|\nu|\ge k$ its last two terms after
division are at least $3r(k-1)+3kt$.
\end{proof}

For Theorem~\ref{intro:composite}, write $m_i=p^{t_i}u_i$. By direct
substitution $h_{i,r}=p^{3t_i}H_{L_i,p,r+t_i}(u_i)$, and
Theorem~\ref{thm:limitIVA} gives both hypotheses. The bound
$3r+6t\ge r+4t$ proves the asserted precision. To see that the
higher-order estimate is attained, take $p=5$, $d=1$, $L_1=A_\zeta$
and $m_1=5^t$. By Theorem~\ref{thm:liu-all-r8},
$H_{L_1,5,1}(1)\equiv-4\cdot3/(9\cdot6)\not\equiv0\pmod5$.
The comparison at unit multiplier gives the same nonzero digit at
every height. The first summand of each tail consequently has order
$3r+3t$ and all later ones have order at least $3r+3t+3$.
For $F(X)=(X-x_*)^k$ the orders at the two endpoints are distinct,
$3k(r+t)$ and $3k(r+t+1)$. The quotient has order exactly
$3r(k-1)+3kt$.

\section{Arbitrary test functions on the coarse digit cells}
Here $p\ge5$ and $n\ge1$. Retain the weight $\mathcal W_n$, the domain
$\mathcal D_n$, the certificates $R_a,R_b$ and the functions $F_n,P_\zeta$
from Sections~11--12. Put $m=\lfloor(n+1)/2\rfloor$ and define
\[
 \mathcal S_n=\mathcal D_n\cup\{(a,-1):1\le a\le m\}.
\]
For any function $u:\mathcal S_n\to\mathbb Z_p$, let
\[
 J_n(u)=\sum_{(a,b)\in\mathcal D_n}\mathcal W_n(a,b)u(a,b).
\]
In the fine sum defining $A_\zeta(pn)$, attach to the term indexed by
$(k,\ell)$ the factor $u(n-j,i+j-n)$ with
$j=\lfloor k/p\rfloor$, $i=\lfloor\ell/p\rfloor$.
Denote this weighted sum by $J_{pn\to n}(u)$. The fine support has
$i+j\ge n-1$. Its extra cells with $i+j=n-1$ are exactly
$(a,b)=(a,-1)$ in $\mathcal S_n$. For $1\le a\le m$ write
\[
 L_{n,a}=\tfrac13 a^2(n-a+1)
 \binom n{n-a}^2\binom n{a-1}\binom{n-a}{a-1}.
\]
A binomial coefficient with lower index greater than the upper index
is understood to be zero.

\begin{theorem}[Weighted local law and weighted boundary flux]\label{th:ivweight}
The following congruence holds simultaneously for all $u$:
\begin{align}
 J_{pn\to n}(u)-J_n(u)
 \equiv p^3B_{p-3}\bigg(&
 \sum_{(a,b)\in\mathcal D_n}\mathcal W_n(a,b)
 P_\zeta(n;a+b,n-a)u(a,b)\notag\\
 &+\sum_{a=1}^{m}L_{n,a}u(a,-1)\bigg)\pmod{p^4}.
 \label{eq:localtest}
\end{align}
There is an exact expression for its departure from the scalar profile.
Let $e_a=(1,0)$, $e_b=(0,1)$ and $X_d(y)=\mathcal W_n(y)R_d(y)$ for
$d=a,b$ and $y\in\mathcal D_n$. On the upper face define
$Y_{n,a}=\operatorname{Reg}X_b(a,n+1-2a)$, using the cancellation in
Lemma~\ref{z:lem:flux}. Write $b_a=n+1-2a$. Explicitly,
\[
 Y_{n,a}=\tfrac13a^2(a+b_a)\binom na^2\binom n{a+b_a}\binom{n+b_a}{b_a},
\]
since on that face the regularized factor $\binom{n-a}{a+b}/(n-2a-b+1)$ is $1/(a+b)$. The expression in
parentheses in \eqref{eq:localtest}, plus $4n^3J_n(u)/9$, equals
\begin{align*}
 &\sum_{d\in\{a,b\}}\,
 \sum_{\substack{y\in\mathcal D_n\\y-e_d\in\mathcal D_n}}
 X_d(y)\,[u(y-e_d)-u(y)]\\
 &+\sum_{a=1}^{\lfloor n/2\rfloor}
    L_{n,a}[u(a,-1)-u(a,0)]\\
 &+\sum_{a=1}^{\lfloor n/2\rfloor}
   Y_{n,a}[u(a,b_a-1)-u(a-1,b_a)]\\
 &+\mathbf1_{2\nmid n}\,L_{n,m}[u(m,-1)-u(m-1,0)] .
\end{align*}
All differences in the last three lines involve values in $\mathcal S_n$.
\end{theorem}

\begin{proof}
Multiply the local expansions of Lemma~\ref{z:lem:local} by their common
cell value $u(n-j,i+j-n)$ before summing over the two residues. On the
interior, the four sums are exactly the four contributions to
\eqref{z:eq:P}. The term with the rational factor
$(i+j+1)/(i+j+1-n)$ is interpreted before division as the binomial
$\binom{i+j+1}{n}$ in place of $\binom{i+j}{n}$, so this step
is valid even if $p\mid i+j+1-n$. On $i+j=n-1$ only the sector with
a carry survives and contributes $L_{n,a}$ times $u(a,-1)$.
This proves \eqref{eq:localtest}. It also proves that its coefficient of
$p^3B_{p-3}$ is $p$-integral.

For the exact formula, recall $F_n=P_\zeta+4n^3/9$. Multiply the
certificate \eqref{z:eq:WZ} by $\mathcal W_n(y)u(y)$ and sum over sources
$y\in\mathcal D_n$. An interior edge ending at $y$ contributes
$X_d(y)u(y-e_d)$ from its source and $-X_d(y)u(y)$ at its target. Along
the lower side $b=0$ the missing incoming edge leaves
$-L_{n,a}u(a,0)$; adding the digit face gives the second line.
The lower side $a=0$ has zero flux. At a common upper target
$(a,b_a)$ with $1\le a\le\lfloor n/2\rfloor$, the two incoming regularized
values are $Y_{n,a}$ and $-Y_{n,a}$, from the $b$- and $a$-directions,
respectively. Their source values give the third line. The other upper
face and the vertex $a=0$ have zero flux by Lemma~\ref{z:lem:flux}.
For odd $n$ there is one remaining outgoing $a$-edge, with target $(m,0)$
and source $(m-1,0)$. Its regularized value is $-L_{n,m}$. Adding the
term $L_{n,m}u(m,-1)$ completes the formula.
\end{proof}

Constant tests make all four lines vanish and recover the scalar theorem.
The local law also determines each cell separately by taking a point
indicator, and applies in particular to any polynomial in the two coarse
indices with integral coefficients. The boundary is required even at
$n=1$: give $(1,-1)$ value one and all interior cells value zero. Then
$J_1(u)=0$ while the coefficient in \eqref{eq:localtest} is
$L_{1,1}=1/3$. At $p=5$ its contribution $5^3B_2/3=125/18$ has
valuation exactly three. Thus a scalar multiple of $J_n(u)$ cannot
replace the weighted boundary formula for all tests.

The supplementary program \texttt{verify\_weighted\_flux.py} checks the exact identity for every point indicator at $1\le n\le30$ and the local congruence for every point indicator at $1\le n\le9$ and $p=5,7,11,13$.

\subsection{Polynomial weights on the original fine indices}
Let $f\in\mathbb Z_p[X,Y]$. Compare the two tests on a common scale:
\[
 \mathfrak D_{p,n}(f)=
 \sum_{\ell\le k\le pn}T_{pn}(k,\ell) f(k,\ell)
 -\sum_{0\le i\le j\le n}W_n(i,j)f(pj,pi).
\]
The first sum has $0\le\ell$ and $k+\ell\ge pn$. Off the coarse support
$W_n=0$. For $0\le i\le j\le n$ let
$M_{ij}=\binom nj^2\binom ni\binom ji$ and
$\partial_{ji}=j\partial_X+i\partial_Y$.
For $r\ge1$ let $H_{r-1}=\sum_{1\le t<r}1/t$, with $H_0=0$. Define
\begin{align*}
 U_{ij}(f)&=\sum_{r=1}^{p-1}\left\{
 \frac{f(r,0)+p(\partial_{ji} f)(r,0)}{r^2}
 +pf(r,0)\left[(i-n)\frac{H_{r-1}}{r^2}
                 +\frac{i+n-2j}{r^3}\right]\right\},\\
 V_{ij}(f)&=\sum_{s=1}^{p-1}\left\{
 \frac{f(0,s)+p(\partial_{ji} f)(0,s)}{s^2}
 +pf(0,s)\left[-j\frac{H_{s-1}}{s^2}
                 +\frac{n-2i}{s^3}\right]\right\},\\
 C_c(f)&=\sum_{\substack{1\le s\le r<p\\\lfloor(r+s)/p\rfloor=c}}
       \frac{(-1)^{s-1}}{r^2s}\binom rs f(r,s)\qquad(c=0,1).
\end{align*}

\begin{proposition}[Fine polynomial tests and the loss of one digit]
\label{prop:fineiv}
For each $p\ge5$, $n\ge1$ and $f\in\mathbb Z_p[X,Y]$,
\begin{align*}
 \mathfrak D_{p,n}(f)\equiv{}&
 -\tfrac13p^3B_{p-3}f(0,0)\sum_{i,j} W_n(i,j)\Phi(n;i,j)\\
 &+p^2\sum_{i,j}W_n(i,j)
     \bigl((n-j)^2 U_{ij}(f)+(n-i)(j-i)V_{ij}(f)\bigr)\\
 &+p^3\sum_{i,j}M_{ij}(n-j)^2(n-i)
       \sum_{c=0}^1\binom{i+j+c}{n}C_c(f)\pmod{p^4},
\end{align*}
where each sum over $i,j$ uses $0\le i\le j\le n$.
In particular $\mathfrak D_{p,n}(f)\in p^3\mathbb Z_p$ for \emph{every}
$n\ge1$ if and only if
\[
 \sum_{d\equiv2\bmod(p-1)}[X^d]f(X,0)\equiv0,\qquad
 \sum_{d\equiv2\bmod(p-1)}[Y^d]f(0,Y)\equiv0\pmod p .
\]
All affine weights and all monomials divisible by $XY$ satisfy these
conditions. For $f=X^2$, $n=2$, the defect is
$-8p^2\bmod p^3$. For $f=Y^2$, $n=1$, it is $-p^2\bmod p^3$.
\end{proposition}

\begin{proof}
In the multiple sector the subtraction leaves the term involving $\Phi$;
as it already has a factor $p^3$, $f(pj,pi)$ may be replaced by $f(0,0)$.
In the sector with $r>0$ and $s=0$, polynomial expansion gives
$f(pj+r,pi)\equiv f(r,0)+p(\partial_{ji} f)(r,0)\bmod p^2$.
Substitution in Lemma~\ref{z:lem:local} gives $U_{ij}$.
For $r=0$, $s>0$, the same expansion at $(0,s)$ gives $V_{ij}$.
For two nonzero residues, the term is already divisible by $p^3$, so
one may use just $f(r,s)\bmod p$. The two carry cases give $C_0,C_1$
and the binomials in the last line. In particular the case $i+j=n-1$
occurs in the $c=1$ summand.

Let $A(n)=\sum W_n(i,j)(n-j)^2$ and
$B(n)=\sum W_n(i,j)(n-i)(j-i)$. Reducing the displayed identity after
division by $p^2$ yields
\[
 \mathfrak D_{p,n}(f)/p^2\equiv
 A(n)\sum_{r=1}^{p-1}f(r,0)r^{-2}
 +B(n)\sum_{s=1}^{p-1}f(0,s)s^{-2}\pmod p .
\]
The sum of $r^{d-2}$ on $\mathbb F_p^\times$ is $-1$ if
$d\equiv2\bmod(p-1)$ and zero otherwise. This proves sufficiency.
For $n=1$, the only possible $j$ is one, giving $A(1)=0$.
The point $(i,j)=(0,1)$ is the single contributor to $B(1)$, with
weight one. Hence $B(1)=1$, forcing the condition on $f(0,Y)$.
For $n=2$, the only contributor to $A(2)$ is $(i,j)=(1,1)$, with
$W_2(1,1)=8$. As $8$ is a unit, $A(2)=8$ forces the condition on
$f(X,0)$. Those same two indices give the stated quadratic examples.
\end{proof}

\subsection{Arbitrary higher digits and two independent obstructions}
\begin{theorem}\label{th:fine-residue}
Let $M$ be a finite free $\Zp$-module and $\overline M=M/pM$.
In $\mathfrak D_{p,n}$ allow any $M$-valued function $f$ on pairs
of nonnegative integers satisfying
$f(k,\ell)\bmod pM=g(k\bmod p,\ell\bmod p)$ for a map
$g:\Fp^2\to\overline M$. Put
\[
 \mu_X(g)=\sum_{r\in\Fp^\times}r^{-2}g(r,0),\qquad
 \mu_Y(g)=\sum_{s\in\Fp^\times}s^{-2}g(0,s).
\]
The defect belongs to $p^2M$. It belongs to $p^3M$ for every $n$
if and only if $\mu_X(g)=\mu_Y(g)=0$. The admissible residue maps
form a subspace of codimension $2\dim_{\Fp}\overline M$.
A projection onto it sends $g(x,y)$ to
$g(x,y)+x^2\mu_X(g)+y^2\mu_Y(g)$.
\end{theorem}
\begin{proof}
Choose lifts $v_{ab}\in M$ of $g(a,b)$, using integer representatives
$0,\ldots,p-1$. Set
\[
 P(X,Y)=\sum_{a,b}v_{ab}
       (1-(X-a)^{p-1})(1-(Y-b)^{p-1}).
\]
Fermat's theorem gives $f(k,\ell)-P(k,\ell)\in pM$ everywhere.
In the multiple sector the two weights are evaluated at the same
point $(pj,pi)$ and the coefficient difference is divisible by $p^3$
by Lemma~\ref{z:lem:local}. For exactly one nonzero residue the fine
coefficient is in $p^2\Zp$ and for two it is in $p^3\Zp$, including
the extra face. Thus $\mathfrak D_{p,n}(f-P)\in p^3M$. Applying
Proposition~\ref{prop:fineiv} componentwise gives
\[
 p^{-2}\mathfrak D_{p,n}(f)\bmod pM
       = A(n)\mu_X(g)+B(n)\mu_Y(g)
\]
with $A(n),B(n)$ as in its proof. The rows at $1,2$ are $(0,1)$
and $(8,B(2))$, with determinant $-8$ a unit. This proves the
equivalence. For $u,v\in\overline M$ the moments of $x^2u+y^2v$
are $((p-1)u,(p-1)v)=(-u,-v)$. The moment map is therefore onto,
and the stated projection has zero moments and fixes its kernel.
\end{proof}

\section*{Code and reproducibility}
The R10 computational supplement is identified by
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}
\cite{R10Code}. For this article, the directory
\texttt{Paper-I/checks/} contains the transfer, normalized two-variable reduction, composition and moment checks, the CUDA digit and transfer sources, and their recorded results.
The paths to the revision files below are relative to that directory
(unless the \texttt{checks/} prefix is explicitly given).
The README and SHA-256 manifest describe the inputs and replay scope.

The historical version 1 programs and outputs remain in the earlier
Zenodo deposit at\par\noindent\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The older files for this part are in \texttt{liu\_conjecture\_6\_2/} of that archive.
References to original computations retain their original paths; the
R10 supplement does not replace or redistribute the historical archive.

The script \texttt{verify\_zero\_moments.py} expands both polynomial
certificates of Lemma~\ref{lem:nullIV} after clearing the common
denominator. It also checks the five sums for $0\le n\le100$ by
direct integer arithmetic.

The height-one code and machine-readable certificates are in the original
supplementary directory \texttt{verification/}.  The entry points are
\begin{quote}\small\ttfamily
verify\_liu\_delta\_all\_n.py\par
verify\_zeta\_all\_n.py\par
verify\_zeta\_termwise\_audit.py\par
verify\_liu\_zeta\_root\_and\_transfer.py\par
verify\_delta\_zeta\_normal\_forms.py
\end{quote}
The additional program \texttt{verify\_liu\_6\_2\_obstructions.py}
tests limitations of restricted ansatz spaces; it is not a dependency of
either proof.  No external data set is used.

\paragraph{From height one to arbitrary height.} The two height-one proofs together establish
Theorem~\ref{thm:liu-all-r8}. The uniform argument in
Section~\ref{sec:uniformIV} uses a different grouping of the same
two-dimensional carry terms. The programs
\texttt{verify\_uniform\_height.py} and
\texttt{verify\_rhombus\_lift.py} check the reductions of moments,
the cubic identity for the analytic lift and its individual digit sectors.
The programs \texttt{verify\_cone\_sign.py} and
\texttt{verify\_sharp.py} check the boundary identities and the
finite tables in Section~\ref{sec:uniformIV}. The
\href{https://hexagonmath.org/src/2612.08028v1/files}{public source
archive of version 1} includes further historical calculations.
No result in this article requires a separate proof manuscript.
In \texttt{GPU/parity/}, 112 pairs of adjacent
heights are evaluated directly by factorial sums and checked against
the integer recurrence. These numerical tests are independent of
the all-height proof.

\paragraph{An independent exact test.} The script
\texttt{independent/check\_liu\_heights.py}, written for the revision
of December 2026, computes both sequences exactly through the index
$420000$ from their recurrences. For $p=5,7,11,13,17,19$ it confirms
both congruences of Theorem~\ref{thm:liu-all-r8} modulo $p^4$ for
$n\le1200,600,301,236,177,158$, respectively. At every height
reachable below that index it confirms the first-digit law of
Theorem~\ref{thm:uniformIV} in $8569$ instances, the comparison of
heights of that theorem and of Corollary~\ref{cor:allparityIV} in
$10908$ pairs for each sequence, the sharper modulus
$p^{r+4v_p(m)}$ of Theorem~\ref{thm:limitIVA} in the same pairs,
and the valuation law of Theorem~\ref{thm:sharpfive} in $6319$ pairs
at $p=5$, including the classes $\alpha_2\equiv16$ and
$\alpha_3,\alpha_4\equiv21\pmod{25}$ and the valuations
$v_5(\alpha_s-\alpha_{s'})=s-1$ for $s<s'\le4$. The optional six-coordinate comparison in the original archive
and its alternative note concern the formulation of \cite{BlancoZeta}.
Neither enters the four-coordinate proof in this revision.

\paragraph{Checks supplied with this revision.}
The new files in \texttt{checks/} are separate from the earlier deposit.
The program \texttt{verify\_delta\_transfer.py} tests the scalar projection. The program \texttt{verify\_normalized\_zeta.py} checks the reduction,
the determinants and sample transitions.
The file \texttt{composition.py} checks the two moments, the
critical example and several compositions using direct integer arithmetic.
For the finite tests inherited from the archived version we distinguish
the archive paths above from the material accompanying this revision.

\section*{Provenance}
OpenAI's ChatGPT and Codex assisted with derivations, exposition, code
and the reorganization of the source manuscript. Claude assisted with
checks on the earlier version. The verification material records
finite computations and consistency tests. It does not certify all
the arguments. No complete independent human review or formal
verification is claimed.

\end{document}